\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amscd}
\usepackage{graphicx,rotating}
\usepackage{enumerate}
\usepackage[normalem]{ulem}
\usepackage{tikz}
\usetikzlibrary{automata,arrows,shapes,topaths,trees,backgrounds,decorations.pathreplacing,positioning}
\usepackage[all,cmtip]{xy}
\usepackage{varwidth,xspace}
\usepackage{microtype}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip .25em}{}{}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Vaught's conjecture is false},
  pdfauthor={John Baldwin, Gabe Conant, James Freitag, Matthew Harrison-Trainor, and Caroline Terry},
  pdfsubject={The perfect set formulation of Vaught's conjecture for first-order theories}
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{subcase}{cases}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\mc}[1]{\mathcal{#1}}

\DeclareMathOperator{\Mod}{Mod}

\DeclareMathOperator{\dom}{dom}

\DeclareMathOperator{\age}{age}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\scl}{scl}

\newcommand{\calL}{\mathcal{L}}

\newcommand{\calM}{\mathcal{M}}

\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}

\newcommand{\calP}{\mathcal{P}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calE}{\mathcal{E}}

\newcommand{\calU}{\mathcal{U}}

\newcommand{\abar}{\bar{a}}
\newcommand{\bbar}{\bar{b}}
\newcommand{\cbar}{\bar{c}}

\newcommand{\xbar}{\bar{x}}
\newcommand{\ybar}{\bar{y}}
\newcommand{\zbar}{\bar{z}}

\newcommand{\bigdoublevee}{%
  \mathop{\mathchoice{\bigvee\mkern-15mu\bigvee}
                     {\bigvee\mkern-12.5mu\bigvee}
                     {\bigvee\mkern-12.5mu\bigvee}
                     {\bigvee\mkern-11mu\bigvee}}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\scs}{\operatorname{scl}}

\title{Vaught's conjecture is false}
\author{John Baldwin, Gabe Conant\thanks{Conant was supported by NSF grant DMS-2452816. Conant received access to ChatGPT Pro through OpenAI's academic researcher
  support program.}, James Freitag\thanks{Freitag was supported by NSF grants DMS-2452197 and DMS-2554149.},\\
  Matthew Harrison-Trainor,\thanks{Harrison-Trainor was supported by a Sloan
  Research Fellowship and NSF grant No.~DMS-2452105. Harrison-Trainor
  received access to ChatGPT Pro through OpenAI's academic researcher
  support program.}\hspace{.7em}and Caroline Terry\thanks{Terry was supported by a Sloan Research Fellowship and NSF CAREER Award DMS-2509647. Terry
  received access to ChatGPT Pro through OpenAI's academic researcher
  support program.}}
\begin{document}
\maketitle
\vspace{-1.65em}

\begin{abstract}
We show that a counterexample to Vaught's conjecture in infinitary logic can be transferred to a counterexample to Vaught's conjecture in elementary first-order logic. Together with Ackerman, Freer, and Knight's counterexample to Vaught's conjecture in infinitary logic, this resolves Vaught's conjecture in the negative in first-order logic.
\end{abstract}

\textbf{This is version 2 of a working draft; see details below.}

\subsubsection*{Methodology and AI Use}

Terry, Freitag, and Conant used GPT 6.2 Astra to obtain a proof of Kueker's conjecture for simple theories on November 26, 2026. Subsequently, they were able to use GPT 6.2 to generate proofs of Kueker's conjecture for numerous classes of theories beyond simple. Using GPT 6.3 Astra they generated a proof of Kueker's conjecture in full on December 11.\footnote{A human version of this proof of Kueker's conjecture is being prepared by Baldwin, Conant, Freitag, and Terry and will appear in the near future.} 

Terry then asked GPT to investigate the connection between (the proof of) Kueker's conjecture and Martin's model-theoretic conjecture, which resulted in a  counterexample to the latter on December 11. When asked, ChatGPT says that the key was that a proposition in the Kueker argument shows that the Kueker hypotheses rule out a certain configuration, and the Martin's conjecture counterexample builds exactly such a configuration. This counterexample contained the key idea of using valuation balls with the valuation indexed by a model of the Ehrenfeucht theory. Iterating the argument provided counterexamples to other strengthenings of Vaught's conjecture for first-order logic. Following attempts by four of the authors over two days, on December 13 Harrison-Trainor used ChatGPT to show that a counterexample to  infinitary Vaught's conjecture could be transferred to a counterexample to Vaught's conjecture for first-order
theories. These results were generated by GPT in response to a series of prompts by the authors. For both Kueker's conjecture and the final transfer theorem, there was discussion with GPT over multiple days; the counterexample to Martin's conjecture was obtained after several prompts. It is difficult to tell what caused GPT to produce the solutions, and for each of these results other authors were unable to reproduce the solutions that one author had obtained. Certainly the most obvious contribution of the authors was (a) to obtain a proof of Kueker's conjecture, the process of which will be detailed in a paper on that topic, (b) to connect the proof of Kueker's conjecture to Martin's conjecture, (c) to use the Martin's conjecture counterexample to push for counterexamples to other strengthenings of Vaught's conjecture first, and then to Vaught's conjecture itself, (d) instead of trying to adapt the Ackerman-Freer-Knight counterexample to first-order logic, to prove a more general transfer theorem, (e) to discuss with GPT and understand exactly what was going on in the Martin's conjecture counterexample and how it was simulating infinitary behaviour in first-order logic, and (f) to note that Morleyization puts any infinitary sentence in a particularly simple form. Both (c) and (d) are well-known strategies, and (f) is natural given the form of the counterexample to Martin's conjecture. An initial writeup was produced by GPT and formalized in Lean, available at https://github.com/MatthewHT/Vaughts-conjecture/. This formalization used the formalization of Ackerman, Freer, and Knight's counterexample
to infinitary Vaught's conjecture available at https://github.com/cameronfreer/vaught-conjecture-counterexample/. 

%This draft was primarily written by Harrison-Trainor and Terry while Conant contributed to 

\subsection*{Remarks on the unusual form of this writeup}

The LLM based methodology used to obtain the initial proof of this theorem has only developed in the past 6 months within the field of mathematics.  In reaction to this radically new method for obtaining proofs, the authors are experimenting here with a novel approach to disseminating the results. We aim to more quickly make new ideas available to the mathematical community, in a form understandable to human mathematicians. The authors intend to update this Hexagon posting with our progress, as we develop a  completely human written proof, at which point the human version will also be posted to arXiv. The current document is the second version, and was begun from scratch by the authors after understanding the initial proof.  We have organized the document to reflect our understanding of the proof's structure. Human written text appears in black, while AI generated text is in \textcolor{blue}{blue}. The blue text mainly includes proofs of individual lemmas and was generated after the text written by the authors was written. Since it is local, this AI-generated text is only somewhat ``sloppy'' and should not significantly impede the reader's understanding of the meta-structure of the proof (indeed most of these are routine but tedious verifications and the reader could verify them themselves). As a result of our reorganization process, the argument has expanded significantly. We expect this initial expansion process to continue for one or more drafts, as we flesh out all the details of the argument, after which we expect contraction to occur as we streamline the argument and find steps which can be cited from the literature.

\vspace{2mm}

\noindent{\bf Author contributions.} The contributions of Conant, Freitag, Harrison-Trainor, and Terry to obtaining  the initial proof of this result are outlined in detail in the Methodology and AI usage section. The day after obtaining the initial AI proof, the original four authors met at UIC, together with John Baldwin, to discuss the proof.  All five  authors contributed to the development of human understanding of the proof, through this extensive initial discussion. The current draft was primarily written by Harrison-Trainor and Terry, with Conant contributing to the writing of Appendix B and the introduction.  The authors take responsibility its general correctness. 

% This document is a work-in-progress. The initial writeup produced by GPT was, as usual, mostly unreadable. In this document, text in black was written by the authors. In the interests of having a readable document available as soon as possible, we have had GPT fill in some of the proofs of lemmas, etc. Such text is mostly used for routine verifications and is in \textcolor{blue}{blue}. The authors have made some simplifications to the original argument produced by GPT, e.g., the original argument had an additional set of infinitely many sorts.

\section{Introduction}

The continuum hypothesis asks whether there is a set of size strictly between countable and continuum. G\"odel \cite{Godel1938} and Cohen \cite{Cohen1963} showed that this is independent of ZFC. On the other hand, every analytic set in a Polish space is either countable or continuum-sized, and Silver's theorem \cite{Silver1980} says that every co-analytic equivalence relation has either countably-many or continuum-many equivalence classes. There are, however, analytic equivalence relations with exactly $\aleph_1$-many classes, e.g., the equivalence relation on countable linear orders such that $K \sim L$ if both $K$ and $L$ are ill-founded or if both $K$ and $L$ are isomorphic. A natural analytic equivalence relation is the isomorphism equivalence relation on countable models of a first-order theory. Vaught \cite{Vaught1961} asked whether a first-order theory must have countably-many or continuum-many countable models up to isomorphism. If the continuum hypothesis is true, then Vaught's conjecture as stated above is immediately true. Thus we also state Vaught's conjecture in an absolute way: For any first-order theory $T$ (or infinitary sentence $\varphi$), must there either be countably-many or perfectly-many countable models up to isomorphism?

Morley \cite{Morley1970} showed that a first-order theory has either countably-many, $\aleph_1$-many, or continuum-many countable models up to isomorphism. The argument naturally introduced infinitary logic to the problem. It was also natural to ask the infinitary analog of Vaught's conjecture: Given a sentence $\varphi$ of the infinitary logic $\mc{L}_{\omega_1 \omega}$, must $\varphi$ have either countably-many or perfectly/continuum-many countable models? We refer to this as the infinitary Vaught's conjecture. There is also a topological form of Vaught's conjecture in terms of orbits of Polish group actions.

Recall that the \emph{spectrum function} of a countable complete first order theory $T$ is denoted $I(T,\kappa)$ and counts the number of non-isomorphic model of $T$ of size $\kappa$. In 1965, Morley \cite{Morley1965} proved the landmark result that if $I(T,\kappa)=1$ for some uncountable $\kappa$, then the same holds for all uncountable $\kappa$. Much of modern model theory then developed from Shelah's deep investigation of $I(T,\kappa)$ for uncountable $\kappa$ (e.g. \cite{Sh12,Sh131,Sh200,ShCT}). Following the solution of the uncountable spectrum problem by Hart, Hrushovski, and Laskowski \cite{HHL}, Vaught's conjecture remained the ``only remaining open question  regarding the possible values of $I(T,\kappa)$'' \cite[p. 209]{HHL}.

%\textcolor{red}{we should also mention the problem of classifying the behaviour of $I(T,\kappa)$ which gave rise to stability theory, and this answers I think the final think not understood (check this is correct)}

There has been extensive work on Vaught's conjecture, and we summarize much of it later in the introduction. Most recently, Ackerman, Freer, and Knight 	\cite{AFK2026} found a counterexample to infinitary Vaught's conjecture. (We describe some of the history of Knight's work on Vaught's conjecture below.) In this paper, we show that there is a general transfer result between infinitary logic and first-order logic which allows us to transfer their counterexample in infinitary logic to obtain a counterexample in first-order logic. The result is as follows.

\begin{theorem}\label{thm:mainVC}
    Let $\varphi$ be an $\mc{L}_{\omega_1 \omega}$ sentence. There is a complete first-order theory $T$ such that $\Mod(T)$ splits as $\mathbb{E} \sqcup \mathbb{K}$ into two disjoint isomorphism-invariant sets, with $\mathbb{E}$ consisting of countably many isomorphism classes, and with a classwise Borel isomorphism between isomorphism on $\Mod(\varphi)$ and isomorphism on $\mathbb{K}$.
\end{theorem}

Here, a classwise Borel isomorphism between equivalence relations $E$ and $F$ on standard Borel spaces $X$ and $Y$ respectively is a pair of Borel reductions $\Phi : X \to Y$ and $\Psi : Y \to X$ such that
\[ \Psi(\Phi(x)) \; E \; x \text{ and } \Phi(\Psi(y)) \; F \; y.\]
This notion first appears, as far as we can tell, in \cite{FriedmanMottoRos2011}. This in particular implies that $E$ and $F$ are Borel-equivalent in the sense of Friedman and Stanley \cite{FriedmanStanley1989}.

Applying this to Ackerman, Freer, and Knight's counterexample to infinitary Vaught's conjecture, we get a counterexample to Vaught's conjecture in first-order logic. In our opinion, the result of Ackerman, Freer, and Knight should be thought of as at least as if not more important to the resolution of first-order Vaught's conjecture as the results of this paper.

\begin{corollary}
    There is a counterexample to Vaught's conjecture in first-order logic: There is a first-order theory $T$ with $\aleph_1$-many models but no perfect tree of models.
\end{corollary}
\begin{proof}
    Apply Theorem \ref{thm:mainVC} to the counterexample $\varphi$ of Ackerman, Freer, and Knight to obtain a first-order theory $T$. Clearly $T$ has uncountably many countable models. Split $\Mod(T) = \mathbb{E} \sqcup \mathbb{K}$. If $\Mod(T)$ contained a perfect set of non-isomorphic models, then so would $\mathbb{K}$. The image of this perfect set would be an uncountable analytic set in $\Mod(\varphi)$, and hence would contain a perfect set. Also, $\Mod(T)$ has $\aleph_1$-many isomorphism classes since $\Mod(\varphi)$ does.
\end{proof}

Part of the inspiration for this strategy is a question of Friedman: Is it true that for every $\mc{L}_{\omega_1 \omega}$ sentence there is a Borel equivalent first-order theory? This strengthens a question asked by Hjorth and Kechris at the 2005 Notre Dame workshop on Vaught's conjecture: can the isomorphism relation of a first-order theory be essentially countable but non-smooth. See \cite{Marker2007} for a reference to the question of Hjorth and Kechris. The answer to both questions is positive.

\begin{corollary}
    For every $\mc{L}_{\omega_1 \omega}$ sentence $\varphi$, there is a first-order theory $T$ such that isomorphism on models of $\varphi$ and isomorphism on models of $T$ are classwise Borel isomorphic. Unless $\varphi$ has exactly two\footnote{Recall that a complete first-order theory cannot have exactly two models \cite{Vaught1961}.} models, $T$ can be a complete first-order theory.
\end{corollary}
\begin{proof}
    For the simpler cases, when isomorphism on $\varphi$ has finitely many isomorphism classes, there are well-known examples of all possibilities. If isomorphism on $\varphi$ has infinitely many classes, then we can split $\Mod(T)$ into a disjoint union $\mathbb{E} \sqcup \mathbb{K}$ of isomorphism-invariant sets with $\mathbb{E}$, the exceptional set, containing countably many classes, and $\mathbb{K}$ being classwise Borel isomorphic to $\Mod(\varphi)$. Since $\mathbb{K}$ has infinitely many isomorphism classes, isomorphism on $\mathbb{K}$ is classwise Borel isomorphic to isomorphism on $\Mod(T) = \mathbb{E} \sqcup \mathbb{K}$.
\end{proof}

\subsection*{Previous work on Vaught's conjecture}

Especially as LLMs are trained on all human mathematics, and it is impossible to know exactly what was used by the model in its training or in its development of a solution, we think it is particularly important to cite prior work. As mentioned above, the work in this paper is only one half of the resolution of the first-order Vaught's conjecture. The other half is the work of Ackerman, Freer, and Knight \cite{AFK2026}. As they describe in their paper, their work uses ideas of Knight in a proposed counterexample to Vaught's conjecture from 2002. The idea of transferring a counterexample from infinitary logic to first-order logic was well-known.

We summarize briefly much of the prior work on Vaught's conjecture. There were many results on special cases of Vaught's conjecture:
\begin{itemize}
\item Morley \cite{VC1-50} showed that Vaught's conjecture is true for uncountably categorial theories.
    \item Shelah (see Shelah, Harrington, and
    Makkai \cite{SHM1984}) showed that Vaught's conjecture is true for $\omega$-stable theories.
    \item Mayer \cite{Mayer1988} showed that Vaught's conjecture is true for o-minimal theories.
    \item Iverson \cite{Iverson1991} showed that Vaught's conjecture is true for complete first-order theories of Boolean algebras.
    \item Hart, Starchenko, and Valeriote \cite{HSV1994} showed that Vaught's conjecture is true for equational theories (varieties of algebras).
    \item Buechler \cite{Buechler2008} showed that Vaught's conjecture is true for superstable theories of finite rank.
    \item Rubin \cite{Rubin1977} and Steel \cite{Steel1978} showed that infinitary Vaught's conjecture is true for linear orders and trees.
    \item Gonzalez and Montalb\'an \cite{GM2023} introduced the $\omega$-Vaught's conjecture and showed that it is true for linear orders.
    \item Miller, Poonen, Schoutens, and Shlapentokh \cite{MPSS2018} showed that fields are faithfully Borel complete, and thus  (combined with the Ackerman-Freer-Knight counterexample) infinitary Vaught's conjecture is false for fields.
    \item Paolini and Shelah \cite{PS2025} showed that torsion-free abelian groups are faithfully Borel complete, and thus  (combined with the Ackerman-Freer-Knight counterexample) infinitary Vaught's conjecture is false for torsion-free abelian groups.
    \item Building on earlier work of Montalb\'an and Simon, Gonzalez and Harrison-Trainor \cite{GHM2026} showed that Boolean algebras are faithfully Borel complete and thus (combined with the Ackerman-Freer-Knight counterexample) infinitary Vaught's conjecture is false for Boolean algebras.
\end{itemize}
% Further examples of special cases of Vaught's conjecture include \cite{VC1-03,VC1-40,VC1-57,VC1-59,VC1-73,VC1-02,
%       VC1-25,VC1-05,VC1-30,VC1-31,VC1-32,VC1-33,
%       VC1-34,VC1-35,VC1-34a,VC1-52,VC1-61,VC1-65,
%       VC1-36,VC1-37,VC1-50,VC1-46,VC1-04,VC1-07,
%       VC1-60,VC1-66,VC1-76,VC1-55,VC1-75,VC1-77,
%       VC1-78,VC1-14,VC1-29}. Many other directions related to Vaught's conjecture have been studied, such as first-order reductions \cite{VC2-06,VC2-07}, computability-theoretic approaches \cite{VC2-30,VC2-32,VC2-38}, and topological reformulations \cite{VC2-95,VC2-93}. Some Vaught-related results on randomizations can be found in \cite{VC2-92,VC2-91}.
There were also many results on what a counterexample would have to look like:
\begin{itemize}
    \item Sacks \cite{Sacks1983,Sacks2007}, Larson \cite{Larson2017}, Larson and Shelah \cite{LarsonShelah2019}, and Gonzalez, Rossegger, and Turetsky \cite{GRT2026} study the Scott ranks of counterexamples to Vaught's conjecture.
    \item Harnik and Makkai \cite{HM1977}, Makkai \cite{Makkai1977},
Harrington (unpublished), Baldwin \cite{Baldwin2007},
Hjorth \cite{Hjorth2007}, Baldwin, Larson, and Shelah
\cite{BLS2015}, Knight, Montalb\'an, and Schweber
\cite{KMS2016}, and Baldwin, Friedman, Koerwien, and Laskowski
\cite{BFKL2016} studied the uncountable models of a hypothetical
counterexample to Vaught's conjecture.
    \item Montalb\'an \cite{MontalbanHyp} showed, assuming projective determinacy, that a counterexample to Vaught's conjecture is exactly a theory with uncountably many models satisfying hyperarithmetic-is-recursive on a cone.
\end{itemize}
There are several ideas that were clearly used in the arguments and developemnt of this paper:
\begin{itemize}
    \item Ehrenfeucht (see \cite{Vaught1961}) constructed a complete first-order theory with exactly three countable models. This is the theory of a dense linear order without endpoints with an increasing sequence of constants.
    \item Tools from Hrushovski constructions, including notions of predimensions, strong substructure, and amalgamation over closed sets.  Relevant sources include \cite{Hrushovski1988,Hrushovski1993,Wagner1994,BaldwinShi1996, Evans2013, EHN2019}.

\item We make use of combinatorial tools related to the study of semilattices, closure operators, and
polymatroids. \textcolor{blue}{\item Combinatorics. The qualitative representation of finite closure
systems underlying Lemma~\ref{lem:magic} follows from Kreps
\cite{Kreps1979}; see also Nehring \cite{Nehring1996} and
Chateauneuf, Vergopoulos, and Zhang
\cite{ChateauneufVergopoulosZhang2017}. Our explicit construction
uses M\"obius inversion on finite posets \cite{Rota1964}.
On finite sets, our graphic dimension functions are Boolean polymatroid
rank functions \cite{BoninChunFife2022}, with the lattice
step-function description appearing in
\cite{AboKhamisNgoSuciu2016}. For related treatments of closure
operators and ordinal representations, see
\cite{ChambersMillerYenmez2020}, and for representations by
polymatroid ranks, see \cite{Gustafson2023}.
A related explicit exponential construction on a Boolean
lattice appears in \cite{AkramiEtAl2026}.}

    \item Martin's (model-theoretic) conjecture asks whether the following is true: Let $T$ be a complete first-order theory in a countable language
with fewer than continuum many countable models. Then $T$ has
only countably many complete types. For each such type $p_i$,
add a new relation symbol $R_i$. For each $\mathcal{A} \models T$,
let $\mathcal{A}^*$ be the expansion of $\mathcal{A}$ in which
$R_i$ holds of exactly those tuples realizing $p_i$. Then for any two countable models $\mathcal{A}$ and $\mathcal{B}$
of $T$,
\[
    \mathcal{A}^* \equiv \mathcal{B}^*
    \quad\Longrightarrow\quad
    \mathcal{A} \cong \mathcal{B}.
\]
The first progress we obtained was to get GPT to produce a counterexample to Martin's conjecture. It was from this counterexample that the idea of using valuation balls and the Ehrenfeucht theory arose. Previous results on Martin's conjecture, including special cases, can be found in \cite{VC2-12,VC2-14,VC2-11}.

    \item Andrews, Harrison-Trainor, Schweber \cite{AHS2021} asked: Is there a first-order theory $T$ with uncountably many countable
models up to isomorphism but only countably many $(\omega+1)$-back-and-forth
types of finite tuples realized in countable models of $T$? This is related to the later-introduced $\omega$-Vaught conjecture of Gonzalez, Montalban \cite{GM2023}. The $\omega$-Vaught's conjecture is as follows: Let $\alpha$ be a countable ordinal and let $\varphi$ be a
$\Pi^0_\alpha$ sentence of
$\mathcal{L}_{\omega_1\omega}$. Then either
\begin{enumerate}
    \item $\varphi$ has at most countably many countable models
    up to isomorphism, each of Scott rank less than $\alpha+\omega$, or
    \item $\varphi$ has continuum many countable models which are
    pairwise $\not\equiv_{\alpha+\omega}$.
\end{enumerate}
One can of course ask both of these question for higher ordinals as well.

The second piece of progress we obtained from GPT after the counterexample to Martin's conjecture was examples of theories answering the question of Andrews, Harrison-Trainor, and Schweber, and first-order counterexamples to the $\alpha$-Vaught's conjecture, for each $\alpha$. These were independent of the Ackerman-Freer-Knight counterexample to infinitary Vaught's conjecture.
\end{itemize}
Some possible other influences from the literature include:
\begin{itemize}
    \item Gonzalez, Harrison-Trainor, and Ho \cite{GHH2025} construct theories of linear orders in infinitary logic where the different models are determined by whether and how they realize centers of certain intersections of valuation balls. 
    \item Gonzalez, Rossegger, and Turetsky \cite{GRT2026} has several results about counterexamples to Vaught's conjecture, including a proof of the $\omega$-Vaught's conjecture for Ehrenfeucht theories (which show up in this paper).
\end{itemize}
We will continue to add further references in future versions and welcome anyone to bring to our attention any further references that should be added to the above.

\section{Morleyization}\label{sec:morley}

% Let $\varphi$ be an $\mc{L}_{\omega_1 \omega}$ sentence which we may assume is in a relational language. We can Morleyize so that $\varphi$ is a conjunction of sentences of the form
% \[ \forall \bar{x} \exists \bar{y} \theta(\bar{x},\bar{y})\]
% where $\theta$ is finitary and quantifier-free and of the form
% \[ \forall \bar{x} \bigdoublevee_{i} \theta_i(\bar{x}) \]
% where $\theta_i$ is finitary and quantifier-free.

% @misc{AFKP,
%     author = {Ackerman, Nathanael and Freer, Cameron and
%               Kruckman, Alex and Patel, Rehana},
%     title = {Properly ergodic structures},
%     year = {2017},
%     note = {arXiv:1710.09336}
% }

% @article{Chen,
%     author = {Chen, Ruiyuan},
%     title = {\'Etale structures and the {Joyal--Tierney}
%              representation theorem in countable model theory},
%     journal = {Bull. Symb. Log.},
%     volume = {32},
%     number = {2},
%     year = {2026},
%     pages = {287--338},
%     doi = {10.1017/bsl.2025.10086}
% }

It is well-known that an infinitary sentence $\varphi$ can be Morleyized to an infinitary $\Pi_2$ sentence $\varphi^*$. The models of $\varphi^*$ are all definitional expansions of models of $\varphi$. $\Mod(\varphi^*)$ can be obtained by a change-of-topology from $\Mod(\varphi)$, and so as standard Borel spaces they are isomorphic. Moreover this respects the $S_\infty$ action, that is, there is an $S_\infty$-equivariant Borel isomorphism between $\Mod(\varphi)$ and $\Mod(\varphi^*)$. See, for example, \cite{MontalbanBook} and \cite{MarkerBook}. In fact, we can do slightly better. We may assume that $\varphi^*$ is a conjunction of sentences of the form
\[ \forall \bar{x} \bigdoublevee_{i \in \omega} \exists \bar{y}_i\; \theta_i(\bar{x},\bar{y}_i)\]
where $\theta_i$ is quantifier-free. We may add to the language infinitely many new predicates $P_{\theta_i}(\bar{x})$, and replace such a sentence by the sentences
\[ \forall \bar{x} \bigdoublevee_{i \in \omega} P_{\theta_i}(\bar{x})\]
and, for each $i$,
\[ \forall \bar{x} \; (P_{\theta_i}(\bar{x}) \longleftrightarrow \exists \bar{y}_i \;\theta_i(\bar{x},\bar{y}_i)).\]
This is again a definitional expansion. Thus we may assume that any infinitary sentence is of this special form. Formally:

\begin{lemma}\label{lem:morleyization}
Let $\mc{L}$ be a countable  language and let $\varphi$ be
an infinitary sentence. Then there is a countable relational
language $\mc{L}^*$  and an $S_\infty$-equivariant Borel isomorphism between $\operatorname{Mod}(\varphi)$ 
 and $\operatorname{Mod}(\varphi^*)$ where $\varphi^*$ is an infinitary $\mc{L}^*$-sentence
which is a conjunction of sentences of the forms
\[ \forall\bar{x} \; \exists\bar{y} \; \theta(\bar{x},\bar{y}) \]
where $\theta$ is finitary and quantifier-free and
\[ \forall\bar{x}\bigdoublevee_{i\in \omega}\theta_i(\bar{x}) \]
where each $\theta_i$ is finitary and  quantifier-free.
\end{lemma}

This exact form of Morleyization is explicit in \cite{Chen} and implicit in \cite{AFKP}.

\section{The sorts, language, and basic axioms}\label{sec:basic-axioms}

Fix an infinitary sentence $\varphi$, and let $\mc{K}$ be the class of countably infinite models of $\varphi$. We may assume that $\varphi$ has the form described in the previous section. Fix this sentence for the remainder of the paper; it is for this sentence we will prove Theorem \ref{thm:mainVC}.

\begin{definition}
    The language $\mc{L}$ consists of sorts:
    \begin{itemize}
        \item $I$,
        \item $(X_n)_{n \geq 0}$,
        \item $(R_n)_{n \geq 0}$.
    \end{itemize}
    We also have the following symbols:
    \begin{itemize}
        \item on the sort $I$, we put a linear order $<$ and constants $(t_n)_{n \geq 0}$ (which will make it an Ehrenfeucht theory);
        \item a parent function $\pi_n : X_n \to X_{n-1}$, giving the structure of a tree with $X_n$ consisting of the nodes at level $n$;
        \item a function $\rho_n : R_n \to X_n$ associating to each $u \in X_n$ a set $V_u = \rho_n^{-1}(u)$;
        \item a valuation map $\nu_n : X_n \times X_n \to I \cup \{\infty\}$, where one should think of $\nu_n(u,v)$ as the valuation of $\nu_n(u-v)$ even though there is no algebraic structure on $X_n$;
        \item $C_n$ a unary relation on the sort $X_n$ representing a valuation ball.
    \end{itemize}
    We also have some further relations which will not make sense until later. We have for each $n$ non-negative integers $b_n$ and $N_n$ as well as a finite collection of auxiliary structures $\calB_n$ (to be defined later).  Then in our language we will have the following:
    \begin{itemize}
        \item relations $P_\Delta$ for $\Delta \in \mc{B}_n$ of relations on tuples from $R_n$ (of size determined by $\Delta$), to be described in more detail later;
        \item for each $k$ and $1 \leq j \leq kN_n$, relations $D_{n,k,j}$ on $R_n^k$ determining partial functions $d_n : R_n^{< \omega} \to \mathbb{N}$ defined by $d_n(\bar{x}) = j$ when $D_{n,k,j}(\bar{x})$,
        \item for each $k \geq 1$, relations $\Lambda_{n,k} \subseteq R_n^k \times I$ determining partial ``deadline'' functions $\lambda_n : R_n^{< \omega} \to I$ defined by $\lambda_n(\bar{x}) = i$ when $(\bar{x},i) \in \Lambda_{n,k}$;
        \item relations $F_n \subseteq R_n \times X_{n+1} \times R_{n+1}$ defining partial ``carry-forward'' functions $f^{u \to v} : V_u \to V_v$ where $v$ is a child of $u$.
    \end{itemize}
    It will be convenient two refer to the restricted theory $\mc{L}^- = \mc{L} - \{ C_n : n \in \omega \}$.
\end{definition}

\begin{definition}\label{def:basic-axioms}
    The theory $T = T_{\mc{K}}$ will include the following axioms, leaving a few of the axioms to be described later.
    \begin{itemize}
        \item $(I,<)$ is a dense linear order without endpoints, and the constants satisfy $t_0 < t_1 < t_2 < \cdots$. This is the Ehrenfeucht theory with three models.
        \item $X_0$ is a singleton (the root of the tree), each $\pi_n : X_{n} \to X_{n-1}$ is surjective and each fibre is infinite. This is the structure of a tree with $X_n$ being the nodes at level $n$ and $\pi_n$ being the parent function.
        \item $\nu_n$ is a valuation on $X_n$. For $u,v \in X_n$:
        \begin{itemize}
            \item $\nu_n(u,v) = \infty$ if and only if $u = v$;
            \item $\nu_n(u,v) = \nu_n(v,u)$;
            \item the ultrametric inequality, $\nu_n(u,w) \geq \min (\nu_n(u,v),\nu_n(v,w))$.
        \end{itemize}
        The valuations are compatible with the tree structure: $\nu_{n-1}(\pi_n(x),\pi_n(y)) \geq \nu_n(x,y)$.

        \item The $C_n$ distinguish $t_n$-balls on $X_n$.
        \begin{itemize}
            \item $C_0 = X_0$;
            \item there is $u \in C_n$ such that for all $v \in X_n$, $v \in C_n$ if and only if $\nu_n(u,v) \geq t_n$;
            \item for each $u \in X_n$, if $u \in C_n$ then $\pi_n u \in C_{n-1}$.
        \end{itemize}
        A $t_n$-ball $C_{n}$ on $X_{n}$ will project to a $t_n$-ball $\pi_{n} C_{n} \subseteq C_{n-1}$, though checking this will require the full extension axioms (see Lemma \ref{lem:projection-of-balls}). Thus for each $n$ we get a nested sequence of $t_m$-balls $C_{n,m}$ on $X_n$.
        
        \item The $\rho_n : R_n \to X_n$ are surjective with infinite fibres, and so $\rho_n$ associates to each $u \in X_n$ an infinite set $V_u = \rho_n^{-1}(u)$. The sets associated with distinct $u$ and $v$ are disjoint.

    \end{itemize}
    For the other symbols, we will specify some simple axioms but leave the others for later.
    \begin{itemize}
        \item The symbols $P_{\Delta}(\bar{x})$, $D_{n,k,j}(\bar{x})$, and $\Lambda_{n,k}(\bar{x},t)$ imply that $\bar{x}$ has distinct entries and belongs to a common set $V_u$.
        \item $D_{n,k,j}(\bar{x})$ and $\Lambda_{n,k}(\bar{x},t)$ are symmetric in $\bar{x}$.
        \item The symbols $F_n$ satisfy
        \[
F_n(x,v,y)\rightarrow
\rho_n(x)=\pi_{n+1}(v)\land\rho_{n+1}(y)=v.
\]
and
\[ F_n(x,v,y) \wedge F_n(x,v,y') \rightarrow y = y'\]
and so defines a partial function $f_{u \mapsto v} : V_u \to V_v$.
    \end{itemize}
    The remaining axioms will be given in Definitions \ref{def:block-axioms}, \ref{def:basic-D-axioms}, \ref{def:D-axioms}, \ref{def:deadlines}, \ref{def:carry-forward}, and \ref{def:extension-axioms}. We write $T^-$ for the theory excluding the axioms referring to the $C_n$.
\end{definition}

While partial functions are included in the language as their graphs, we will usually use functional notation to refer to them.

\begin{remark}
    For convenience we work in a multisorted structure. It is not hard to instead build a single-sorted structure. Divide the domain into $I$ and $I^c$. Add a projection function $p : I^c \to I$ with infinite fibres. Partition $p^{-1}(t_n)$ into $X_n$ and $R_n$. Each other fibre is infinite. Looking at the analysis of the countable models in Section \ref{sec:final}, no new countable models are added.
\end{remark}

\section{The intuition behind the construction}

The sorts $(X_n)_{n \in \omega}$ form an infinitely branching rooted tree with parent function $\pi_n : X_n \to X_{n-1}$. To each node of the tree we have attached a set $V_u$. Whenever $v$ is a child of $u$, there is a partial function $f_{u \mapsto v}$ taking $V_u$ to $V_v$. This function may not be injective. One should think that in each $V_u$, there are many different overlapping finite partial constructions of a model in $\mc{K}$. Via the map $f = f_{u \mapsto v}$: some of the constructions carry forward to $V_v$ and some are forgotten (when not in the domain of $f$; some constructions are continued while some make no progress; and many new constructions appear. The structure will be sufficiently homogeneous that all possible behaviour happens along the paths. How these finite constructions are done is the main technical detail of the proof. We will now explain how the rest of the construction goes.

We have an order sort $(I,<,t_0,t_1,\ldots)$ which is a model of the Ehrenfeucht theory. There are three countable models: The prime model, the intermediate model, and the saturated model. We will call the prime model the standard model and the other two the non-standard models. This sort will be used for two things. One will be as ``deadline'' for the constructions happening along the paths. If $I$ is the standard model, then the deadlines will be enforced, and along any path there will be exactly one structure (which may be empty, finite, or an infinite structure in $\mathcal K$) obtained as the direct limit along that path. Every structure in $\mc{K}$ appears as the limit structure along densely many paths, as do finite structures and the empty structure. If $I$ is non-standard, it is a bit more complicated but this will not matter. The homogeneity is sufficient that in fact the structure described so far is completely determined by the sort $I$.

In addition to what has been described so far, we have a valuation structure on the tree. This is used to pick out specific paths through the tree. The order sort $I$ will also be the value sort. On each $X_n$, we have a valuation $\nu_n$. Since we do not have any arithmetic operations, we think of this as a binary map $\nu_n(u,v) \to I \cup \{\infty\}$. Recall that the larger $\nu_n(u,v)$ is, the closer together $u$ and $v$ are with $\nu_n(u,v) = \infty$ if and only if $u = v$. The valuation behaves nicely with the tree, in the sense that a $t$-ball on $X_n$ is carried to a $t$-ball on $X_{n-1}$ by $\pi_n$.

Finally, one each $X_n$, we have $C_n$ a $t_n$-ball. We can carry these balls downwards in the tree, obtaining for each $n$ a sequence of balls $C_{n,m}$ for $m \geq n$ defined by $C_{n,m} = (\pi_{n+1} \circ \cdots \circ \pi_m)(C_m)$. These balls will be nested, with $C_{n,n} \supseteq C_{n,n+1} \supseteq C_{n,n+2} \supseteq \cdots$. Let $Z_n = \bigcap_{m \geq n} C_{n,m}$ be the center of all of these balls. The centers are carried towards the root of the tree, that is, $\pi_n Z_n \subseteq Z_{n-1}$. It is possible, e.g., for $Z_{n}$ to be empty while $Z_{n-1}$ is non-empty. $Z_0 = X_0$ is a singleton, the root of the tree.

\[\definecolor{pathink}{RGB}{0,82,96}
\begin{tikzpicture}[
    x=1cm, y=1.83cm, font=\small, >=stealth,
    branch/.style={draw=black!48,line width=.55pt},
    carry/.style={->, draw=black!80, line width=.7pt,
                  shorten <=3pt, shorten >=3.5pt}
  ]

  % A finite part of the tree, with the root at the bottom.
  \foreach \k in {0,1,2,3}
    \node at (-.43,\k) {$X_{\k}$};

  \coordinate (u0) at (3.65,0);
  \coordinate (u1) at (5.93,1);
  \coordinate (u2) at (6.57,2);
  \coordinate (u3) at (6.95,3);

  \foreach \x in {1.37,3.65}{
    \draw[branch] (u0) -- (\x,1);
    \fill[black!60] (\x,1) circle[radius=2pt];
  }

  \foreach \p/\x/\children in {
      1.37/.86/{.50,1.22}, 1.37/1.98/{1.74,2.26},
      3.65/3.09/{2.78,3.40}, 3.65/4.25/{3.94,4.56},
      5.93/5.43/{5.10,5.70}, 5.93/6.57/{6.19}}{
    \draw[branch] (\p,1) -- (\x,2);
    \fill[black!60] (\x,2) circle[radius=2pt];
    \foreach \t in \children{
      \draw[branch] (\x,2) -- (\t,3);
      \fill[black!60] (\t,3) circle[radius=2pt];
    }
  }

  % The distinguished path.
  \draw[pathink,line width=1.35pt]
    (u0) -- (u1) -- (u2) -- (u3);
  \node[above,text=pathink] at (6.95,3.23) {$\vdots$};

  % The fibers attached to nodes along the path.
  \foreach \k in {0,1,2,3}{
    \draw[pathink!65,densely dashed,line width=.55pt]
      (u\k) -- (9.92,\k);
    \fill[pathink] (u\k) circle[radius=3pt];

    \node[fill=white,text=pathink,inner sep=3pt]
      at (8.39,\k) {$Z_{\k}=\{u_{\k}\}$};

    \draw[draw=pathink!75,fill=pathink!5,line width=.6pt]
      (11.50,\k) ellipse[x radius=15.8mm,y radius=4.4mm];

    \node at (13.96,\k) {$V_{u_{\k}}$};

    \foreach \x in {10.42,11.14,11.86,12.58}
      \fill[pathink] (\x,\k) circle[radius=2pt];
  }

  \node[above] at (11.50,3.23) {$\vdots$};

  % The partial maps between successive fibers.
  \foreach \i/\j in {0/1,1/2,2/3}
    \node at (13.96,\i+.5) {$f_{u_{\i}\mapsto u_{\j}}$};

  \draw[carry] (10.42,0) to[out=90,in=225] (11.14,1);
  \draw[carry] (11.14,0) to[out=90,in=295] (11.14,1);
  \draw[carry] (12.58,0) -- (12.58,1);

  \draw[carry] (10.42,1) -- (10.42,2);
  \draw[carry] (11.14,1) -- (11.14,2);
  \draw[carry] (11.86,1) -- (12.58,2);

  \draw[carry] (10.42,2) -- (10.42,3);
  \draw[carry] (11.14,2) -- (11.86,3);
  \draw[carry] (12.58,2) -- (12.58,3);

\end{tikzpicture}\]

There are two classes of important non-principal types to consider. The first are the types of being in $Z_n$ for $n > 0$. If the type of being in $Z_n$ is realized, then so is the type of being in $Z_k$ for $k < n$. The second is the type of an infinite element $t \in I$ with $t > t_n$ for each $n$. The way these types interact is important. If the latter type is not realized---so the $t_n$ are cofinal, and $I$ is standard---then each $Z_n$ can have at most one element. On the other hand, if this type is realized, so that $I$ is non-standard, then if $Z_n$ is non-empty then it will actually be very large. Indeed, $t$ is an infinite element of $I$, $u \in Z_n$, and $\nu_n(u,v) = t$ then $v \in Z_n$ is also in the center. Since the structure is very homogeneous, there will be many such elements $v$. Thus, even if each of the centers $Z_n$ is non-empty, instead of picking out one path many paths will be picked out, and it will be homogeneous enough that there is only one way to do this.

Thus the models fall into four types:
\begin{enumerate}
    \item The order is non-standard, so that for $n > 0$ the centers $Z_n$ are either empty or very large and homogeneous. Because of the homogeneity, the model will be determined by which of the two non-standard orders $I$ is, together with which of the centers are empty. Recall that if $Z_n$ is empty then $Z_{k}$ is also empty for $k \geq n$. So there are only countably many possibilities in this case.
    \item The order is standard, but for some $n$ the center $Z_n$ at level $n$ is empty. Because of the homogeneity, the model will be determined by the least such level.
    \item The order is standard, and at every level the center $Z_n$ is non-empty. Since the order is standard, $Z_n$ has exactly one element, and so we get a path through the tree. Following the path, we build either:
    \begin{enumerate}
        \item an empty or finite structure in the language of $\mc{K}$, or
        \item an infinite structure in $\mc{K}$.
    \end{enumerate}
    In either of these cases the model is determined up to isomorphism by what is built along the path.
\end{enumerate}
There are countably many exceptional models arising from (1), (2), and (3)(a). The remaining models in (3)(b) exactly correspond to the models of $\mc{K}$. Moreover, this will all be Borel.

\section{General preliminaries}

This section contains notation and reviews well known preliminaries needed for later in the paper.

\subsection{Basic Notation}

We begin with some very basic notation. In general, for any first order language $\calL$, given a $\calL$-structure $\calA$, $A$ denotes its underlying set, and $\subseteq_{\calL}$ denotes model theoretic substructure.  If $\calL'\subseteq \calL$, $\calA\upharpoonright_{\calL'}$ denotes the reduct of $\calA$ to $\calL'$, and given $A'\subseteq A$, $\calA|_{A'}$ is the $\calL'$-substructure of $\calA$ with underlying set $A'$.

\subsection{Join semilattices}

Semilattices will play an important role in our construction. We collect here the basic terminology and fact we will need.  We omit the proofs as they are all excersices, and refer the reader to the literature, e.g., \cite{NationLatticeTheory,GierzEtAl2003}. Throughout we will denote partially ordered sets (posets for short) as pairs $(X,\leq)$.  

\begin{definition}[Join semilattices]
Define the following.  A \emph{join-semilattice} is a partially ordered set $(S,\leq)$ such that any $x,y\in S$ have a least upper bound in $S$. Denote this least upper bound by $x\vee y$.

% A \emph{conditional join semi-lattice} is a partially ordered set $(S,\leq)$ such that for any $x,y\in S$, if there is a common upper bound for $x$ and $y$, then there is a least upper bound. \textcolor{red}{check if we actually use}
\end{definition}

Given a join semilattice $(S,\leq)$ and $x,y\in S$, we denote the least upper bound of $x,y$ in $S$ by $x\vee y$, and we will refer to $x\vee y$ as the \emph{join} of $x$ and $y$.  We say a semilattice $(S,\leq)$ \emph{has a least element} if there is some $s\in S$ with $s\leq s'$ for all $s'\in S$. When least elements exist they are necessarily unique.  In this case, we denote the least element by $\ast$.

 \begin{definition} 
Suppose $(S,\leq)$ is a join semilattice.
\begin{itemize} 
\item If $S$ has a least element $\ast$, we let $S^{\circ}=S\setminus \{\ast\}$.
\item If a set $X\subseteq S$ has a least upper bound in $S$, we denote it by $\sup_S X$. We omit the subscript when $S$ is clear from context.  
\end{itemize}
\end{definition}

We next set out definitions related to closed sets in a join semilattice.

\begin{definition}\label{def:closelattice}
Suppose $(S,\leq)$ is a join semilattice.
\begin{enumerate}
\item A subset $X\subseteq S$ is \emph{closed in $S$} if $X$ is downward closed, and closed under joins. In other words, $x\leq y$ and $y\in X$ implies $x\in X$, and $a,b\in X$ implies $a\vee b\in X$.   
\item Given $s\in S$, the \emph{induced sub-semilattice below $s$} is 
$$
S_{\leq s}=\{t\in S: t\leq s\}.
$$ 
Note any set of this form is closed in $S$.  
\item Given $X\subseteq S$, let $\cl_S(X)$ be the smallest subset of $S$ containing $X$ which is closed in $S$. 
\end{enumerate}
\end{definition} 

\begin{fact}\label{fact:semi1}
Suppose $(S,\leq)$ is a join semilattice.
\begin{enumerate}
%\item If $(S,\leq)$ is a conditional join semi-lattice, then for any $t\in S$, the induced sub-poset $(S_{\leq t},\leq)$ is a join semi-lattice. 
\item  Any nonempty finite subset $X\subseteq S$ has a least upper bound, i.e. $\sup X$ is defined.
\item If $S$ is nonempty and finite, it has a largest element.
\item If $S'=S\cup \{s_0\}$ consists of $S$ and a new largest element $s_0$, then $S'$ is a join semilattice.
\end{enumerate}
\end{fact}

\begin{definition}[Chains]
Suppose $(S,\leq)$ is a join semi-lattice with least element $\ast$.
\begin{itemize}
\item a \emph{chain in $S$} is any finite sequence $(s_0,\ldots, s_k)$ of elements of $S$ such that $s_0<\cdots <s_k$.  The integer $k$ is the \emph{length} of the chain.
\item For $s\in S$, let $ht(s)$ denote the maximum length of a chain ending at $s$, when said maximum exists, otherwise we let it be $\infty$ by convention).  
\item For $t<s$ in $S$, $\dist(t,s)$ will denote the maximum length of a chain which starts with $t$ and ends with $s$ (when said maximum exists, otherwise we let it be $\infty$ by convention).  
\end{itemize}
\end{definition}  

\begin{fact}\label{fact:semi2}
Suppose $(S,\leq)$ is a join semi-lattice and $X\subseteq S$ is finite, then 
\[
\cl_S(X)=\begin{cases} \emptyset &\text{ if }X=\emptyset\\
S_{\leq \sup_S X}&\text{ if }X\neq \emptyset.\end{cases}
\]
Consequently, $X$ is closed in $S$ if and only if $X=\cl_S(X)$.
\end{fact}

\section{Preliminaries on dimensions and strong subsets}\label{sec:dim}

Machinery related to predimensions, closure operators, and Hrushovski constructions will play an important role in the proof. This section collects the general facts we will use.  We note much of this section is most likely known to experts in the field. For the sake of completeness, we record facts and some proofs here.

\subsection{Dimensions and strong closures}

Dimension functions on finite sets will play a crucial role in our proof.

\begin{definition}
Suppose $X$ is a set.
\begin{enumerate}
\item A \emph{dimension function on $X$} is any map $d:\calP_{fin}(X)\rightarrow \mathbb{N}$.
\item Given a  dimension function $d$ on $X$ and finite $Y\subseteq X$, define $\delta_d(Y)=d(Y)-|Y|$.  
\item We say $d$ is \emph{submodular} if for all finite $Y,Z\subseteq X$, $
d(Y\cup Z)+d(Y\cap Z)\leq d(Y)+d(Z).
$
\end{enumerate}
\end{definition}

Dimension functions give rise to strong substructures   in the usual way. 

\begin{definition}\label{def:dim}
Suppose $X$ is a set and $d$ is a  dimension function on $X$.  We say a (possibly infinite) subset $W\subseteq X$ is \emph{$d$-strong in $X$}, denoted $W\leq_{st}X$, if for all finite $Y\subseteq X$ with $Y\setminus W\neq \emptyset$, $\delta(Y)>\delta(Y\cap W)$.  
\end{definition}

We are interested in eventually connecting the closure operator in a join semilattice with the following closure operator defined in terms of dimension functions and strong substructures.  

\begin{definition}
Suppose $V$ is a set and $d$ is a dimension function on $V$.  For any $X\subseteq V$, define
$$
\scl_V(X)=\bigcap_{X\subseteq W\subseteq V:W\leq_{st}V}W.
$$
\end{definition}

The following facts are well known and in the literature.

\begin{fact}\label{fact:scl}
Suppose $V$ is a set and $d$ is a dimension function on $V$. For all $X,Y\subseteq V$, the following hold.
\begin{enumerate}
\item $\scl_V(X)$ is a strong subset of $V$.\footnote{\textcolor{blue}{For the intersection argument, compare \cite[Lemmas~2.11--2.12]{Kirby2009}, which uses the non-strict inequality. The strict version is given in Appendix~\ref{app:strong-proofs}. For strict closure in the submodular setting, see \cite[Lemma~4.8 and Definition~4.10]{EHN2019}.}}
\item If $\emptyset\leq_{st}V$, then $\scl_V(\emptyset)=\emptyset$.
\item $X\subseteq Y\Rightarrow \scl_V(X)\subseteq \scl_V(Y)$
\item If $X\subseteq W\leq_{st}V$ then $\scl_W(X)=\scl_V(X)$.
\item If $X\subseteq W\subseteq V$ and
$X\leq_{st}W\leq_{st}V$, then $X\leq_{st}V$.
\end{enumerate}
\end{fact}

We also have the following characterization of strong closures when things are finite and submodular. Again this is well known. \footnote{\textcolor{blue}{See \cite[proof of Lemma~3.12]{Evans2013} for the minimization argument in a finite ambient structure. We apply that argument inside the finite strong closure; see Appendix~\ref{app:strong-proofs}.}}

\begin{fact}\label{fact:scl-minimum}
Suppose $V$ is a set and $d$ is a submodular dimension function on $V$.  Suppose $X\subseteq V$ is finite and $\scl_V(X)$ is finite.  Then
$$
\delta(\scl_V(X))=\min\{\delta(Y): X\subseteq Y\subseteq V, Y\text{ finite}\},
$$
and moreover $\scl_V(X)$ is the largest set with this property, in the sense that any finite $Y$ satisfying $X\subseteq Y\subseteq V$ and $\delta(Y)=\delta(\scl_V(X))$ must be contained in $\scl_V(X)$.
\end{fact}

The notion of strong subsets is simpler when everything is finite and $d$ is submodular, as the following fact shows.

\begin{fact}\label{fact:finite-strong}
If $X$ is a set and $d$ a submodular dimension function on $X$, then for a \emph{finite} subset $W\subseteq X$, $W\leq_{st}X$ if and only if for all finite $Y$ satisfying $W\subsetneq Y\subseteq X$, we have $\delta_d(Y)>\delta_d(W)$. \footnote{\textcolor{blue}{Compare \cite[Definition~3.8(2) and the proof of Lemma~3.10(1)]{Evans2013}. The strict finite-extension condition is called $d$-closedness there, and also in \cite[Definition~4.4]{EHN2019}.}}
\end{fact}

\subsection{Graphic dimension functions}

We next define a special class of dimension functions which arise by counting edges in an auxiliary bipartite graph.

\begin{definition}\label{def:graphic}
Suppose $X$ is a set and $d$ is a dimension function on $X$.  Given an integer $N$, we say $d$ is \emph{$N$-graphic}\footnote{{\color{blue}On a finite set, these are Boolean polymatroids with singleton ranks at most $N$; see \cite[equation~(2.2)]{BoninChunFife2022}.}}  if there exist sets $(S_x)_{x\in X}$, where each set $S_x$ has size at most $N$, such that for all finite $W\subseteq X$, $d(W)=|\bigcup_{x\in W}S_x|$.

We say $d$ is simply \emph{graphic} if it is $N$-graphic for some integer $N\geq 1$.
\end{definition}

Graphic dimensions will play a crucial role in our proof, partly because we can ensure our dimensions are locally graphic in a first order way, and because graphic dimensions have some nice corollaries.  For instance, graphic dimensions are submodular.

\begin{lemma}[Graphic dimensions are submodular]\label{lem:graphic-submodular}
Suppose $B$ is a set and suppose $d$ is a graphic dimension function on $B$.  Then
\begin{enumerate}
\item For all finite $X,Y\subseteq B$, $d(X\cup Y)\leq d(X)+d(Y)-d(X\cap Y)$.
\item For all finite $X\subseteq B$, and all $W\subseteq X$, $d(W)\leq d(X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $(S_x)_{x\in B}$ witness that $d$ is graphic.  Given a finite $X\subseteq B$ and $W\subseteq X$, clearly $\bigcup_{w\in W}S_w\subseteq \bigcup_{x\in X}S_x$ so $d(W)\leq d(X)$.  This proves (2).  For (1), fix a finite $X\subseteq B$ and $W\subseteq X$. Note 
\begin{align*}
\left|\bigcup_{z\in X\cup Y}S_z\right|&\leq \left|\bigcup_{z\in X}S_z\right|+\left|\bigcup_{z\in Y}S_z\right|-\left|\left(\bigcup_{z\in X}S_z\right)\cap \left(\bigcup_{z\in Y}S_z\right)\right|,\text{ and }\\
\left|\bigcup_{z\in X\cap Y}S_z\right|&\leq \left|\left(\bigcup_{z\in X}S_z\right)\cap \left(\bigcup_{z\in Y}S_z\right)\right|.
\end{align*}
Combining these, we have by definition that $d(X\cup Y)\leq d(X)+d(Y)-d(X\cap Y)$.

\end{proof}

We next show graphic dimension functions for which the associated $\delta$ grows at a sufficiently fast rate have other nice properties with respect to strong closures.  \footnote{{\color{blue}Compare \cite[Lemma~4.11 and Theorem~4.14(1)]{EHN2019} for the closure bound.}}

\begin{lemma}\label{lem:graphic-strong}
Suppose $N\geq 1$ is an integer, $V$ is a set, and $d$ is an $N$-graphic dimension function on $V$.  Let $g(x)=\lceil\log_2(x+1)\rceil$, and assume that for all finite $Y\subseteq V$, $\delta_d(Y)\geq g(|Y|)$.  For any finite $X\subseteq V$, the following hold.
\begin{enumerate}
\item $\scl_V(X)$ is finite. In fact $|\scl_V(X)|\leq 2^{\delta_d(X)}-1\leq L(N, |X|)$, where $L(N,y)=2^{(N-1)y}-1$. 
\item  $X\leq_{st}V$ if and only if for all $r\geq 1$ satisfying $|X|+r\leq L(N,|X|)$ and every $Z\subseteq V\setminus X$ of size $r$, we have $d(X\cup Z)>d(X)+r$.
\end{enumerate}
\end{lemma}
{\color{blue}
\begin{proof}Write $\delta=\delta_d$. By Lemma~\ref{lem:graphic-submodular}, $d$
is submodular. Since cardinality is modular, $\delta$ is also submodular.
Moreover, for every finite $Y\subseteq V$,
\[
d(Y)\leq N|Y|,\qquad \delta(Y)\leq (N-1)|Y|.
\]

For (1), put $K=2^{\delta(X)}-1$. If $B\subseteq V$ is finite and
$\delta(B)\leq\delta(X)$, the growth hypothesis gives
\[
\log_2(|B|+1)\leq g(|B|)\leq\delta(B)\leq\delta(X),
\]
so $|B|\leq K$. The family of finite $B$ with
$X\subseteq B\subseteq V$ and $\delta(B)\leq\delta(X)$ is nonempty,
since it contains $X$, and its members have bounded cardinality.
Choose a member $C$ of maximum cardinality.
We claim that $C\leq_{st}V$. Otherwise there is a finite
$Y\subseteq V$ with $Y\setminus C\neq\emptyset$ and
$\delta(Y)\leq\delta(Y\cap C)$. Submodularity then gives
\[
\delta(C\cup Y)
\leq\delta(C)+\delta(Y)-\delta(C\cap Y)
\leq\delta(C)\leq\delta(X).
\]
Thus $C\cup Y$ is a larger member of the same family, a contradiction.
Since $C$ is strong and contains $X$, the definition of strong closure
gives $\scl_V(X)\subseteq C$. Consequently
\[
|\scl_V(X)|\leq |C|\leq 2^{\delta(X)}-1
\leq 2^{(N-1)|X|}-1=L(N,|X|).
\]

For (2), if $X\leq_{st}V$ and $\emptyset\neq Z\subseteq V\setminus X$
is finite, then
\[
\delta(X\cup Z)>\delta(X),
\]
which is equivalent to $d(X\cup Z)>d(X)+|Z|$.
Conversely, if $X\not\leq_{st}V$, there is a finite $Y\subseteq V$
with $Y\setminus X\neq\emptyset$ and
$\delta(Y)\leq\delta(Y\cap X)$. By submodularity,
\[
\delta(X\cup Y)\leq\delta(X)+\delta(Y)-\delta(X\cap Y)
\leq\delta(X).
\]
The same growth estimate used in (1) gives
$|X\cup Y|\leq 2^{\delta(X)}-1\leq L(N,|X|)$.
Set $Z=Y\setminus X$ and $r=|Z|$. Then $r\geq 1$,
$|X|+r\leq L(N,|X|)$, and
$d(X\cup Z)\leq d(X)+r$, contradicting the stated condition.
\end{proof}

}

We will now prove a few results about amalgamating graphic dimension functions.  For Lemma~\ref{lem:graphic-witness-unique} below, see Bonin, Chun, and Fife  \cite[Lemma~1]{BoninChunFife2022}.

\begin{lemma}\label{lem:graphic-witness-unique}
Suppose $N$ is an integer, $A$ is a finite set, and $d$ is an $N$-graphic dimension function on $A$. If $(S_x)_{x\in A}$ and $(S'_x)_{x\in A}$ both witness that $d$ is graphic, then there is a bijection $\sigma:\bigcup_{x\in A}S_x\rightarrow \bigcup_{x\in A}S_x'$ such that $\sigma(S_x)=S_x'$ holds (setwise) for all $x\in A$.
\end{lemma}
{\color{blue}\begin{proof} This is \cite[Lemma~1]{BoninChunFife2022} in the present notation.
For $u\in\bigcup_{x\in A}S_x$, let
$T_u=\{x\in A:u\in S_x\}$. These sets are nonempty, and
\[
d(W)=|\{u:T_u\cap W\neq\emptyset\}|\qquad(W\subseteq A).
\]
The cited lemma says that $d$ determines the multiplicity of each
nonempty $T\subseteq A$ among the $T_u$. Applying the same construction
to $(S'_x)_{x\in A}$ and matching points with the same $T_u$ gives
the required bijection. If $A=\emptyset$, use the empty bijection.
\end{proof}}

As a corollary, one can witness locally $N$-graphic dimension functions by a single universal choice of witnesses.

\begin{corollary}\label{cor:onewitness}
Suppose $N\geq 1$ is an integer, $V$ is a countable set, and $d$ is a dimension function on $V$, whose restriction to every finite subset of $V$ is $N$-graphic.  Then there is a single family $(S_x)_{x\in V}$ such that for all $x\in V$, $|S_x|\leq N$, and such that for all finite $X\subseteq V$, $d(X)=|\bigcup_{x\in X}S_x|$. 
\end{corollary}
{\color{blue}\begin{proof}
If $V$ is finite, the conclusion is part of the hypothesis.
Otherwise, write $V=\bigcup_{n\geq 0}V_n$, where each $V_n$ is finite
and $V_n\subseteq V_{n+1}$. We construct witnesses
$(S_x^{(n)})_{x\in V_n}$ such that, whenever $x\in V_n$,
$S_x^{(n+1)}=S_x^{(n)}$.

Choose any witnesses on $V_0$. Suppose the witnesses on $V_n$ have
been chosen, and choose witnesses $(T_x)_{x\in V_{n+1}}$ on
$V_{n+1}$. By Lemma~\ref{lem:graphic-witness-unique}, there is a
bijection
\[
\tau:\bigcup_{x\in V_n}T_x\longrightarrow
\bigcup_{x\in V_n}S_x^{(n)}
\]
such that $\tau(T_x)=S_x^{(n)}$ for all $x\in V_n$.
Extend $\tau$ to a bijection from $\bigcup_{x\in V_{n+1}}T_x$
onto the union of its existing range with a fresh set of the required
size, disjoint from that range. Put $S_x^{(n+1)}=\tau(T_x)$.
This gives the required compatibility.

For $x\in V$, define $S_x=S_x^{(n)}$ at any stage with $x\in V_n$.
Compatibility makes this well defined and gives $|S_x|\leq N$.
Every finite $X\subseteq V$ is contained in some $V_n$, where
the witnesses give $d(X)=|\bigcup_{x\in X}S_x|$.
\end{proof}}

As another corollary, we can now show graphic dimensions can be amalgamated in the following sense. 

\begin{proposition}[Amalgamating graphic dimensions]\label{prop:amalg}
Suppose $N\geq 1$ is an integer, $V_1,V_2$ are countable sets,  $A:=V_1\cap V_2$ is finite, and  $d_1,d_2$ are $N$-graphic dimension functions on $V_1,V_2$ satisfying the following compatibility properties, where $g(x)=\lceil \log_2(x+1)\rceil$.
\begin{itemize}
\item $A\leq_{st}V_1$ with respect to $d_1$, 
\item $A\leq_{st}V_2$ with respect to $d_2$,
\item for all $A'\subseteq A$, $d_1(A')=d_2(A')$,
\item for all finite $Y\subseteq V_1$, $\delta_{d_1}(Y)\geq g(|Y|)$,
\item for all finite $Y\subseteq V_2$, $\delta_{d_2}(Y)\geq g(|Y|)$.
\end{itemize}

Then there is an $N$-graphic dimension function $d$ on $V:=V_1\cup V_2$, agreeing with $d_1$ on $V_1$, agreeing with $d_2$ on $V_2$, so that $V_1\leq_{st}V$ and $V_2\leq_{st}V$ with respect to $d$, and so that for all finite $Y\subseteq V$, $\delta_d(Y)\geq g(|Y|)$. 
\end{proposition}
{\color{blue}
\begin{proof}
Choose sets $(S_x^i)_{x\in V_i}$ witnessing that $d_i$ is
$N$-graphic. Apply Lemma~\ref{lem:graphic-witness-unique} on $A$.
Identifying the two unions over $A$ using the resulting bijection
and keeping all other points disjoint, we may assume that
$S_x^1=S_x^2$ for $x\in A$ and
\[
\left(\bigcup_{x\in V_1}S_x^1\right)
\cap
\left(\bigcup_{x\in V_2}S_x^2\right)
=
\bigcup_{x\in A}S_x^1.
\]
We can therefore set $S_x=S_x^i$ for $x\in V_i$. For
$Y\subseteq V$, put
\[
S(Y)=\bigcup_{x\in Y}S_x,
\]
and define
\[
d(Y)=|S(Y)|
\qquad\text{for every finite }Y\subseteq V.
\]
Clearly $d$ is $N$-graphic and extends both $d_i$.

Let $Y\subseteq V$ be finite, put $Y_i=Y\cap V_i$, and
suppose $Z=Y\setminus V_1$ is nonempty. Since
$Z\subseteq V_2\setminus A$ and
\[
S(Z)\cap S(Y_1)\subseteq S(A),
\]
we have
\begin{align*}
\delta_d(Y)-\delta_d(Y_1)
&=|S(Z)\setminus S(Y_1)|-|Z|\\
&\geq |S(Z)\setminus S(A)|-|Z|\\
&=\delta_{d_2}(A\cup Z)-\delta_{d_2}(A)>0.
\end{align*}
The last inequality uses $A\leq_{st}V_2$. Thus
$V_1\leq_{st}V$, and similarly $V_2\leq_{st}V$.

It remains to check the growth bound. If $Y$ is contained
in either $V_i$, this follows because $d$ extends $d_i$.
Otherwise, suppose without loss of generality that
$|Y_1|\geq |Y_2|$. Since $\delta_d$ is integer valued,
$V_1\leq_{st}V$, and $|Y|\leq 2|Y_1|$, we have
\begin{align*}
\delta_d(Y)
&\geq \delta_{d_1}(Y_1)+1\\
&\geq g(|Y_1|)+1\\
&\geq g(2|Y_1|)\\
&\geq g(|Y|).
\end{align*}
Here we used $g(2m)\leq g(m)+1$, which follows from
$2m+1\leq 2(m+1)$.
\end{proof}
}

\subsection{Connecting semilattice closure and strong closure}

 Our first lemma gives a sufficient condition for a dimension function to yield a correspondence between lattice closed sets and strong subsets.

\begin{lemma}\label{lem:equalcl}
Suppose $(S,\leq)$ is a finite join semilattice with $\cl_S(\emptyset)=\emptyset$.  Let $F:\mathbb{N}\rightarrow \mathbb{N}$ satisfy $F(0)=0$, and for all $0\leq k<|S|$, $F(k+1)-F(k)\geq 2$.  Define a dimension function on $S$ by setting, for each finite set $X\subseteq S$, $d(X)=F(|\cl_S(X)|)$, where $\cl_S$ is the semilattice closure of Definition \ref{def:closelattice}. 

Then $X\subseteq S$ is closed in $S$ in the sense of Definition \ref{def:closelattice} if and only if $X\leq_{st}S$ in the sense of Definition \ref{def:dim}.
\end{lemma}
{\color{blue}\begin{proof}[Proof of Lemma~\ref{lem:equalcl}]
Suppose first that $X\subseteq S$ is closed, and let $Y\subseteq S$
with $Y\setminus X\neq\emptyset$. Since
\[
\cl_S(Y\cap X)\subseteq\cl_S(Y)\cap X
\]
and $Y\setminus X\subseteq\cl_S(Y)\setminus X$, we have
\[
|\cl_S(Y)|-|\cl_S(Y\cap X)|\geq |Y\setminus X|.
\]
Summing the assumed lower bounds on the increments of $F$ gives
\begin{align*}
\delta_d(Y)-\delta_d(Y\cap X)
&=F(|\cl_S(Y)|)-F(|\cl_S(Y\cap X)|)-|Y\setminus X|\\
&\geq |Y\setminus X|>0.
\end{align*}
Thus $X\leq_{st}S$.

Conversely, suppose $X$ is not closed, and choose
$x\in\cl_S(X)\setminus X$. Then
$\cl_S(X\cup\{x\})=\cl_S(X)$, so
\[
\delta_d(X\cup\{x\})=\delta_d(X)-1.
\]
Since $(X\cup\{x\})\cap X=X$, this contradicts $X\leq_{st}S$.
\end{proof}}

We next prove a sufficient condition for a dimension function on a semilattice to be graphic. The argument is very similar to the proofs of related results appearing in the literautre. Most strikingly \cite{Kreps1979,Nehring1996, ChateauneufVergopoulosZhang2017}. 

{\color{blue}The recursion defining the weights is M\"obius inversion on the
finite poset $S$; see
\cite[Section~3, Proposition~2 and Corollary~1]{Rota1964}.
The resulting representation is a nonnegative sum of the functions
$s\mapsto\mathbf{1}_{s\nleq t}$, as in
\cite[Section~4, equation~(10) and the paragraph following
Lemma~4.2, of the full version]{AboKhamisNgoSuciu2016}.
On finite sets, graphic dimension functions are Boolean polymatroid
rank functions \cite[equation~(2.2)]{BoninChunFife2022}.
For related work on closure operators and ordinal representations,
see \cite{ChambersMillerYenmez2020}; for representations of finite
closure operators by polymatroid ranks, see
\cite[Proposition~2.4, Lemma~2.5, and Theorem~2.7]{Gustafson2023}.
A related explicit exponential construction on a Boolean lattice
appears in \cite[Lemma~3.7]{AkramiEtAl2026}.}

The argument is also closely related to arguments appearing in
\cite{MalliarisShelah2014,MalliarisTerry2018,KreutzerRabinovichSiebertz2019,DanielyHalbertal2013,Terry2026,ChaseFreitag2022,Guingona2026,PilipczukSiebertzTorunczyk2018,Walker2022}.

\begin{lemma}[magic lemma]\label{lem:magic}
Suppose $(S,\leq)$ is a join semilattice with least element $\ast$ and size $b+1$.  Let $q>b$ be any integer, and choose $N=3q^b$.  Define a function $F:\mathbb{N}\rightarrow \mathbb{R}$ by setting\footnote{Note $F$ is integer valued on any input $x\leq b$ by definition of $N$.}
$$
F(x)= N(1-q^{-x}),
$$
and let $g(x)=\lceil\log_2(x+1)\rceil$.  Define now a function $d$ on the finite subsets of $B:=S^{\circ}$ by setting, for $X\subseteq B$, 
$$
d(X)=F(|\cl_B(X)|),
$$
where the closure above is computed in the semilattice $(B,\leq)$.  Then $d$ is $N$-graphic, $\delta_d(X)\geq g(|X|)$ for all $X\subseteq B$, and every closed subset of $B$ is strong in $B$.
\end{lemma}
\begin{proof}
For each $t\in S$, define $k_t=|S_{\leq t}\setminus \{\ast\}|$.  We now define integers $m_t$ for each $t\in S$ satisfying, for each $t\in S$ that $0\leq m_t\leq 3q^{b-k_t}$.  We do this recursively in terms of the poset on $S$.

Since $S$ is a finite join semilattice it has a largest element $s_{*}$. Set $m_{s_*}=3$.  Clearly $0\leq m_{s_*}\leq 3=3q^{b-k_{s_*}}$ (note by definition  $k_{s_*}=b$).

Suppose now $t\in S$ satisfies $t<s_*$, and assume that for all $s\in S$ with $s>t$, we have defined $s$, and moreover, that $0\leq m_s\leq 3q^{b-k_s}$.   We then define
$$
m_t=3q^{b-k_t}-\sum_{w>t}m_w.
$$
Since $m_w\geq 0$ for all $w>t$ (by induction), we have $m_t\leq 3q^{b-k_t}$.  Since $t<s_*$, we have that for all $w>t$, $k_w\geq k_t+1$.  Combining with our induction hypotheses, we have
$$
0\leq \sum_{w>t}m_w\leq \sum_{w>t}3q^{b-k_w}\leq \sum_{w>t}3q^{b-k_t-1}<3q^{b-k_t},
$$
where the last inequality is because $q>b$ and $|B|\leq b$.  This completes our verification that $0\leq m_t\leq 3q^{b-k_t}$.  

Now choose a collection of pairwise disjoint sets $(H_t)_{t\in S}$ so that $|H_t|=m_t$ for all $t\in S$.  To ease notation, let $H=\bigcup_{t\in S}H_t$, and observe that by construction that 
$$
|H|=\sum_{t\in S}m_t=m_{\ast}+\sum_{t\in S^{\circ}}m_t.
$$
On the other hand, by above, $m_{\ast}=3q^b-\sum_{t\in S^{\circ}}m_t$.  These equations imply 
$$
|H|=3q^b=N.
$$
For each $x\in B$, define
$$
S_x=\bigcup_{t\in S, x\nleq t}H_t.
$$
Note each $S_x$ is a subset of $H$.  We check first that these sets witness that $d$ is $N$-graphic, i.e. that for all $X\subseteq B=S^{\circ}$, $d(X)=|\bigcup_{x\in X}S_x|$ (note each $S_x$ has size at most $N$ by construction, so we don't need to worry about the ``$N$" part of $N$-graphic). 

If $X=\emptyset$, then by definition, $|\bigcup_{x\in X}S_x|=0=F(0)=d(\emptyset)$. Suppose now $X$ is nonempty.  Since $S$ is a finite join semilattice, $X$ has a least upper bound, $s=\sup X$. By definition, given any $y\in H$, we have $y\in H\setminus (\bigcup_{x\in X}S_x)$ if and only if every $H_t$ containing $y$ has the property that $t\geq x$ for all $x\in X$.  By definition, this holds if and only if $y\in H_t$ for some $t\geq s$.  Consequently, 
$$
\left|\bigcup_{x\in X}S_x\right|=N-\left|H\setminus \left(\bigcup_{x\in X}S_x\right)\right|=N-\sum_{t\geq s}m_t=N-3q^{b-k_s}=F(k_s)=d(X).
$$
The fact that every closed subset of $B$ is strong in $B$ is an immediate corollary of Lemma \ref{lem:equalcl}.  
{\color{blue} Finally, since $F(0)=0$, the same increment estimate gives $F(k)\geq 3k$ for $0\leq k\leq b$. Therefore, for every $X\subseteq B$,
 
\[
d(X)=F(|\cl_B(X)|)\geq 3|\cl_B(X)|\geq 3|X|,
\]
 so $\delta_d(X)\geq 2|X|\geq g(|X|)$. Here $g(n)\leq n$ for every integer $n\geq 0$, since $2^n\geq n+1$. This also includes $X=\emptyset$ and the case $b=0$.}
\end{proof}

\begin{lemma}\label{lem:graphic-pairs}
Suppose $b\geq 1$ is an integer and $(B,\leq)$ is a join semilattice with size at most $b$.  Let $q>b$ be any integer, and choose $N=3q^b$.  Define a function $F:\mathbb{N}\rightarrow \mathbb{R}$ by setting 
$$
F(x)= N(1-q^{-x}).
$$
Suppose $d$ is an $N$-graphic dimension function on $B$ such that $d(X)=F(|\cl_B(X)|)$ for all $X\subseteq B$ of size $1$ or $2$.

Then $d(X)=F(|\cl_B(X)|)$ holds for all finite $X\subseteq B$.
\end{lemma}
{\color{blue}\begin{proof} 
Choose witnesses $(S_x)_{x\in B}$ for $d$. If $x,y\in B$ and $x\leq y$,
then $\cl_B(\{x,y\})=\cl_B(\{y\})$. The assumed formulas for
singletons and pairs give
\[
|S_x\cup S_y|=d(\{x,y\})=d(\{y\})=|S_y|.
\]
Since the witness sets are finite, $S_x\subseteq S_y$.
Now let $x,y\in B$ and put $s=x\vee y$. The inclusion just proved gives
$S_x\cup S_y\subseteq S_s$. Moreover,
\[
|S_x\cup S_y|
=F(|\cl_B(\{x,y\})|)
=F(|\cl_B(\{s\})|)
=|S_s|.
\]
Thus $S_x\cup S_y=S_{x\vee y}$. Induction on $|X|$ gives
\[
\bigcup_{x\in X}S_x=S_{\sup_B X}
\]
for every nonempty finite $X\subseteq B$. Since
$\cl_B(X)=B_{\leq\sup_B X}=\cl_B(\{\sup_B X\})$, it follows that
\[
d(X)=|S_{\sup_B X}|=d(\{\sup_B X\})=F(|\cl_B(X)|).
\]
For $X=\emptyset$, graphicity gives
$d(\emptyset)=0=F(0)=F(|\cl_B(\emptyset)|)$.
\end{proof}}

\begin{corollary}\label{cor:lattice-strong-closure}
Suppose $N\geq 1$ is an integer, $V$ is a set, and $d$ is an $N$-graphic dimension function on $V$.  Assume that for every finite $Y\subseteq V$, $\delta_d(Y)\geq g(|Y|)$, where $g(x)=\lceil \log_2(x+1)\rceil$.  

Assume $B\leq_{st}V$ is finite and nonempty,  assume $(B,\leq)$ is a join semilattice, and let $d':=d|_{\calP(B)}$.  Let $|B|=b$, let $q>b$ be any integer, set $N=3q^b$, and define $F:\mathbb{N}\rightarrow \mathbb{R}$ by setting 
$$
F(x)= N(1-q^{-x}).
$$
If $d'(X)=F(|\cl_B(X)|)$ for all $X\subseteq B$ of size $1$ or $2$, then for all $X\subseteq B$, $\scl_V(X)=\cl_B(X)$. Consequently, if $W\leq_{st}B$ with respect to $d'$, then $W\cap B$ is closed in $B$ (in the semilattice sense).
\end{corollary}
{\color{blue}
\begin{proof}
The restriction $d'$ is $N$-graphic. By Lemma~\ref{lem:graphic-pairs},
\[
d'(X)=F(|\cl_B(X)|)\qquad(X\subseteq B).
\]
For $0\leq k\leq b$, the value
$F(k)=3q^b-3q^{b-k}$ is a nonnegative integer. Also $F(0)=0$, and,
since $b\geq 1$ and $q>b$, for $0\leq k<b$ we have
\[
F(k+1)-F(k)=3(q-1)q^{b-k-1}\geq 3.
\]
Apply Lemma~\ref{lem:equalcl} to $B$ and the restriction of $F$ to
$\{0,\ldots,b\}$. It follows that the closed subsets of $B$ are
exactly its strong subsets with respect to $d'$. Therefore their
closure operators agree:
\[
\scl_B(X)=\cl_B(X)\qquad(X\subseteq B).
\]
Since $B\leq_{st}V$, Fact~\ref{fact:scl}(3) gives
$\scl_V(X)=\scl_B(X)$ for all $X\subseteq B$, proving the desired
identity. The last assertion follows again from Lemma~\ref{lem:equalcl},
since $W\leq_{st}B$ implies that $W$ is closed in $B$, and
$W\cap B=W$.
\end{proof}
}

\section{Blueprints}

Informally speaking, this section develops a general process for producing models in a fixed class as direct limits of a class of finite join semilattices decorated by elements of the model's age.   To a certain extent this section is self-contained, and could be rewritten more generally for any class of models in a countable first order language. For the sake of convenience, we will present the results here in terms of the specific class $\calK$. 

The process will define classes of finite join semilattices, the elements of which will be decorated with finite substructures of elements in $\calK$.  These will be called \emph{blueprints}.  We will then define \emph{admissible} blueprints to be the ones satisfying certain homogeneity requirements with respect to the semilattices, as well as an initial segment of the axioms of $\calK$, the length of which will be determined by the sizes of the finite substructures appearing in the labels. We will then show every element of $\calK$ arises as a direct limit of the finite admissible blueprints built from its specific age, and moreover, that (morally speaking) every direct limit of admissible blueprints produces a model $\calM$ in $\calK$. Later we will see an explicit connection between the closed sets in the semilattices appearing in the blueprints, and closed sets in the sense of the ``strong closure" from Section \ref{sec:dim}.  Ideas in this section are related to constructions in \cite{LaskowskiShelah1993,Hjorth2002,BFKL2016}, for example, although the presence of the semilattice structure is not discussed explicitly there. 

\subsection{Blueprints and admissibility}

Recall that $\calL_{\calK}$ denotes the language of the structures in $\calK$, and we have by Section \ref{sec:morley} that there are $\calL_{\calK}$ formulas $(Q_i(\xbar_i;\ybar_i))_{i=1}^{\infty}$ and $ (\theta_{i,j}(\zbar_i))_{i,j=1}^{\infty}$ such that $\calK$ is axiomatized by sentences of the form $\forall \xbar_i\exists \ybar_i Q_i(\xbar_i;\ybar_i)$ and $\forall \zbar_i\bigvee_{j=1}^{\infty}\theta_{i,j}(\zbar_i)$.

Since $\calL_{\calK}$ is countable, we may write it as an increasing union of a sequence
$$
\emptyset=\calL_{\calK}^0\subseteq \calL_{\calK}^1\subseteq \cdots 
$$
of finite relational languages such that for all $1\leq i,j\leq m$, $Q_i(\xbar_i;\ybar_i)$ and $\theta_{i,j}(\zbar_i)$ are in $\calL_{\calK}^m$. 

To ease notation we make the following convention.  

\begin{definition}
Suppose $m\geq 1$ is an integer, $\calL_{\calK}^m\subseteq \calL'\subseteq \calL_{\calK}$, and $\calA$ is an $\calL'$-structure, and $B\subseteq A$ is finite set with $|B|=m$.  Define  
$$
\calA[B]=(\calA|_{B})\upharpoonright_{\calL_{\calK}^{|B|}},
$$
where $\calA|_B$ is the $\calL'$-substructure of $\calA$ with underlying set $B$. So $\calA[B]$ is the reduct of this substructure to $\calL_{\calK}^{|B|}$.
\end{definition}

 We now define restricted ages associated to the class $\calK$.  In particular, we let
$$
\age(\calK)=\{\text{$\calA$:  $\calA=\calM[A]$ for some  $\calM\in \calK$ and finite $A\subseteq M$}\}.
$$
For convenience, we allow finite relational structures to have domain equal to the emptyset.  Note this is \emph{not} the usual definition of age.

We now define a so-called ``blueprint."  The reader should think of this as a finite semilattice whose elements are labeled by tuples of elements from some $\calA\in \age(\calK)$, such that inclusions in the semilattice imply set theoretic inclusion of the respective labels. Roughly speaking, we will use the elements in the semilattice to keep track of ``closed" subsets of the domain of $\calA$.

\begin{definition}[blueprint]
A \emph{blueprint} is a tuple $\Delta=(\calA, S, (\abar_s)_{s\in S})$, where  
\begin{itemize}
\item $\calA\in \age(\calK)$,
\item $S$ is a finite join semi-lattice with least element $\ast$,
\item $A=A_{\sup S}$,
\item for each $s\in S$, $\abar_s=(a_1,\ldots, a_{|A_s|})$ is an enumeration of a subset $A_s$ of $A$.
\item for each $s\in S$, $|A_s|\geq ht(s)$.
\item $A_{\ast}=\emptyset$ and $\abar_{\ast}$ is the empty tuple $(,)$,
\item For all $t\leq s$ in $S$, $A_t\subseteq A_s$,
\end{itemize}
If $\calM\in \calK$ and $\calA=\calM[A]$, then  we call $\Delta$ a \emph{blueprint over $\calM$}.
\end{definition}

Blueprint isomorphisms are defined to respect the relevant fragment of $\calL_{\calK}$,  the semilattice structure, and the ordering of the label tuples.

\begin{definition}[blueprint isomorphism]
Suppose $\Delta=(\calA,S, (\abar_s)_{s\in S})$ and $\Delta'=(\calA',S', (\abar'_s)_{s\in S'})$ are blueprints. An \emph{isomorphism} from $\Delta$ to $\Delta'$ is a pair $(f,\sigma)$ such that 
\begin{itemize}
\item $f:S\rightarrow S'$ is an isomorphism of semi-lattices.
\item $\sigma:\calA\rightarrow \calA'$ is an $\calL_{\calK}^{|A|}$-isomorphism.
\item For every $s\in S$, if $\abar_s=(a_1,\ldots, a_{m})$, then 
$$
(\sigma(a_1),\ldots, \sigma(a_{m}))=\abar'_{f(s)}.
$$
\end{itemize}
\end{definition}

We next set up some additional notation related to blueprints. 

\begin{definition}[More blueprint notation]
Suppose $\Delta=(\calA,S, (\abar_s)_{s\in S})$ is a blueprint.  
\begin{enumerate}
\item Recall that for $s\in S$,  $S_{\leq s}=\{t\in S: t\leq s\}$ and $S_{<s}=\{t\in S: t< s\}$
\item Given $s\in S$, define
$$
A_{<s}=\bigcup_{t\in S_{<s}}A_t.
$$

\item Given $s\in S$ define 
$$
\Delta|_s=(\calA[A_{s}], S_{\leq s}, (\abar_t)_{t\in S_{\leq s}}).
$$
\end{enumerate}
\end{definition}

We now come to the most important definition of the section, namely that of an admissible blueprint. Morally speaking, a blue print is admissible when it mostly satisfies an initial segment of the desired extension axioms (item (1)), and when its underlying lattice structure exhibits sufficient homogeneity properties (item (2)). 

\begin{definition}[admissible]
Suppose $\Delta=(\calA, S, (\abar_s)_{s\in S})$ is a blueprint.  We say $\Delta$ is \emph{admissible} if the following hold for all $s\in S$.
\begin{enumerate}
\item For each $1\leq i\leq ht(s)$, the following hold.
\begin{itemize}
\item For every $\abar\in A_{<s}^{|\xbar_i|}$ there is some $\bbar\in A_s^{|\ybar_i|}$ such that $\calA[A_s]\models Q_i(\abar;\bbar)$.
\item For every $\cbar\in A_{<s}^{|\zbar_i|}$, there is some $1\leq j\leq |A_s|$ such that $\calA[A_s]\models \theta_{i,j}(\cbar)$.
\end{itemize}
\item For all $t<s$ the following holds.  Suppose $\Delta'=(\calA',S',(\abar_w)_{w\in S'})$ is an admissible blueprint satisfying 
\begin{itemize}
\item $A'\subseteq A_{<s}$ and $\calA'=\calA[A']$.
\item $|S'|\leq \frac{\dist(t,s)}{2}$.
\end{itemize}
Then for any $t'\in S'$ and any isomorphism $(f,id_{A_t}):\Delta|_t\rightarrow \Delta'|_{t'}$, there exists $u\in S$ satisfying $t\leq u<s$ and an isomorphism
$$
(g,id_{A'}):\Delta'\rightarrow \Delta|_u
$$
such that $g(f(v))=v$ for all $v\in S_{\leq t}$.
\end{enumerate}
\end{definition}

One can see that the items in (1) above make sense because we insist that $|A_s|\geq ht(s)$ in the definition of blueprint. We next state a series of definitions and lemmas, each aimed at completing templates in certain ways. First, we can always add finitely many elements to an admissible bluprint in the following sense.

\begin{lemma}[Extending top elements]\label{lem:extend-top}
Suppose $\calM\in \calK$, $\Delta=(\calA, S, (\abar_t)_{t\in S})$ is an admissible blueprint over $\calM$,  $\ast\neq s=\sup S$, and assume $F\subseteq M$ is finite.  Let
$$
\Delta'=(\calM[A\cup F], S,(\abar'_t)_{t\in S}),
$$
where $\abar_t'=\abar_t$ for all $t\in S\setminus \{s\}$ and $\abar_s'$ is an enumeration of $A_s\cup F$. Then $\Delta'$ is an admissible blueprint over $\calM$. 
\end{lemma}
{\color{blue}\begin{proof} 
Since $A=A_s$, the underlying set of $\Delta'$ is
$A\cup F=A_s\cup F=A'_s$. The semilattice is unchanged, all
proper tuples are unchanged, and $|A'_s|\geq |A_s|\geq ht(s)$.
Thus $\Delta'$ is a blueprint over $\calM$.

For every $t<s$,
\[
  (\calM[A\cup F])[A_t]=\calM[A_t]=\calA[A_t],
\]
so $\Delta'|_t=\Delta|_t$ is admissible. At $s$, we have
$A'_{<s}=A_{<s}$ and the height is unchanged. Therefore the
parameter tuples to be considered in clause~(1) are the same as
before. The old witnesses for $Q_i$ still belong to $A'_s$.
All the formulas previously used belong to
$\calL_{\calK}^{|A_s|}\subseteq\calL_{\calK}^{|A'_s|}$, and
they are quantifier-free, so they remain true after passing from
$\calM[A_s]$ to $\calM[A'_s]$. In the second part of clause~(1),
the old index $j$ still satisfies $j\leq |A'_s|$.

Finally, for every $B\subseteq A_{<s}$, we have
$(\calM[A\cup F])[B]=\calA[B]$. Hence the blueprints and
initial isomorphisms to be considered in clause~(2) at $s$ are
unchanged. Every previous realization lies below $s$, where the
principal blueprints are unchanged. The same realizations
therefore verify clause~(2), proving that $\Delta'$ is admissible.
\end{proof}}

\begin{definition}[pre-admissible]
Suppose $\Delta=(\calA, S, (\abar_s)_{s\in S})$ is a blueprint and $s_*=\sup S$.  We say $\Delta$ is \emph{pre-admissible} if for all $t\in S$ with $t<s_*$, $\Delta|_t$ is an admissible blueprint.  
\end{definition}

\begin{lemma}\label{lem:preadm}
Suppose $\Delta:=(\calA, S, (\abar_u)_{u\in S})$ is a pre-admissible blueprint. Let $s_{\ast}=\sup S$ and $d=\dist_S(\ast,s_{\ast})$.

For any $1\leq i\leq d$, there exists a pre-admissible blueprint $\Delta'=(\calA, S', (\abar_t')_{t\in S'})$ such that 
\begin{itemize}
\item $S$ is a subposet of $S'$ and $\sup S'=s_*$.
\item for all $t\in S$, $\abar_t'=\abar_t$,
\item for all $t\in S$ with $t<s_{\ast}$, $\abar_t'=\abar_t$, $S_{\leq t}=S'_{\leq t}$.
\item $\bigcup_{t\in S_{<s_{\ast}}}A_t=\bigcup_{t\in S'_{<s_{\ast}}}A'_t$
\item For all $t\in S$, $\dist_{S'}(\ast,t)= \dist_S(\ast, t)$ and $\dist_{S'}(t,s_{\ast})=\dist_{S}(t,s_{\ast})$.
\item For all $t\in S'\setminus S$, $\dist_{S'}(t,s_*)\leq i/2$.
\item for all $t\in S'$ with $t<s_*$ and $\dist_{S'}(s_*,t)=i$, the following holds. Suppose  $\Gamma=(\calB,T,(\bbar_v)_{v\in T})$ is an admissible blueprint satisfying $B\subseteq A_{<s_{\ast}}$, $\calB=\calA[B]$,  and $|T|\leq i/2$. For any $t'\in T$ and isomorphism $(f,id_{A'_t}):\Delta'|_t\rightarrow \Gamma|_{t'}$, there exists $u\in S'$ such that $t\leq u<s_*$ and an isomorphism $(g,id_B):\Gamma \rightarrow \Delta'|_u$ such that $g(f(v))=v$ for all $v\in S'_{\leq t}$.
\end{itemize}
\end{lemma}
{\color{blue} \begin{proof}
Fix $1\leq i\leq d$, and write $D=A_{<s_*}$. We first explain
how to realize a single requirement.

Suppose $t\in S$ satisfies $\dist_S(t,s_*)=i$, and suppose
$\Gamma=(\calB,T,(\bbar_v)_{v\in T})$, $t'\in T$, and
\[
  (f,id_{A_t}):\Delta|_t\longrightarrow\Gamma|_{t'}
\]
satisfy the hypotheses in the last item of the statement.
Replace $T$ by an isomorphic copy which identifies $f(v)$ with
$v$ for every $v\in S_{\leq t}$ and is otherwise disjoint from
$S$. We may therefore assume that $t'=t$, that $f$ is the
identity, and that
\[
  I:=S_{\leq t}=T_{\leq t}=S\cap T.
\]
The tuples on $I$ agree. Also, $s_*\notin T$.

Let $S^+=S\cup T$. Retain the orders on $S$ and $T$, put every
element of $T$ below $s_*$, and make no further comparisons.
This defines a partial order: the intersection $I$ is a lower
set in both semilattices, and the two orders agree there.
In particular, elements of
$S\setminus(I\cup\{s_*\})$ and $T\setminus I$ are incomparable.
We have
\begin{equation}\label{eq:blueprint-gluing-ideals}
\begin{aligned}
  S^+_{\leq v}&=S_{\leq v}
    &&\text{for }v\in S\setminus\{s_*\},\\
  S^+_{\leq v}&=T_{\leq v}
    &&\text{for }v\in T.
\end{aligned}
\end{equation}

The poset $S^+$ is a finite join semi-lattice. For a pair of
elements of $S$, its old join is still its join: a new upper
bound can occur only when both elements lie in $I$, in which
case their join already lies in $I$. The same argument applies
to a pair of elements of $T$. If
$x\in S\setminus(I\cup\{s_*\})$ and $y\in T\setminus I$,
their only common upper bound is $s_*$, so $x\vee y=s_*$.
Pairs involving $s_*$ have join $s_*$. These cases cover all
pairs. The least and greatest elements remain $\ast$ and $s_*$.

We check the distances. Equation~\eqref{eq:blueprint-gluing-ideals}
shows that the height of every old proper point is unchanged,
and that the height of a new point is its height in $T$.
Let $x\in S$. A chain from $x$ to $s_*$ which uses a new
point must have $x\in I$, and all its points except $s_*$
belong to $T$. Its length is therefore at most
\[
  |T|\leq i/2\leq i=\dist_S(t,s_*)\leq\dist_S(x,s_*).
\]
Here the last inequality follows from $x\leq t$.
Since every old chain remains, it follows that
\[
  \dist_{S^+}(x,s_*)=\dist_S(x,s_*)\qquad(x\in S).
\]
In particular, the height of $s_*$ is unchanged. For any new
point $v$, a chain from $v$ to $s_*$ likewise stays in $T$
until its last point. Thus
\[
  \dist_{S^+}(v,s_*)\leq |T|\leq i/2.
\]

Keep the original tuple at every point of $S$, and use $\bbar_v$
at each new point $v\in T\setminus I$. These choices define
\[
  \Delta^+=(\calA,S^+,(\abar_v^+)_{v\in S^+}).
\]
To verify that this is a blueprint, observe that the tuples
agree on $I$, and that the underlying sets increase along the
orders on both $S$ and $T$. All new sets are contained in
$B\subseteq D\subseteq A_{s_*}$, so the comparisons with
$s_*$ also satisfy the required inclusions. The height
conditions hold by the preceding paragraph, and the tuple at
$s_*$ still enumerates $A$.

By \eqref{eq:blueprint-gluing-ideals} and the identity for nested
restrictions, every proper principal blueprint is either an
unchanged restriction of $\Delta$ or a restriction of $\Gamma$.
It is therefore admissible. Hence $\Delta^+$ is pre-admissible.
Moreover, since all the new sets lie in $D$, the union of the
sets below $s_*$ is still $D$.

Let $u=\sup T$, viewed as an element of $S^+$. Then
$t\leq u<s_*$, and
\[
  \Delta^+|_u=\Gamma.
\]
Here the underlying sets agree because $B=B_{\sup T}$.
Undoing the initial identification yields an isomorphism
\[
  (g,id_B):\Gamma\longrightarrow\Delta^+|_u
\]
such that $g(f(v))=v$ for every $v\in S_{\leq t}$.
This also covers $T=I$, when $u=t$ and no new points are needed.

There are only finitely many requirements to consider, up to
isomorphism over their actual underlying sets and the chosen
maps from $S_{\leq t}$. Indeed, there are finitely many choices
of $t\in S$ and $B\subseteq D$. The structure on $B$ is fixed
as $\calA[B]$. There are finitely many isomorphism types of
semilattices of size at most $\lfloor i/2\rfloor$, and finitely
many assignments of tuples enumerating subsets of $D$, since
these enumerations have no repetitions. Finally, the
distinguished point $t'$ and the map $f$ have finitely many
possibilities. Choose representatives including this data.

Apply the preceding construction successively to these
representatives. At each step every old proper principal ideal,
every old tuple, and every old distance to $s_*$ is preserved.
All new points have distance at most $i/2<i$ from $s_*$. Thus
there are no new points at distance $i$, and the set of
requirements at distance $i$ does not change. Each realization
already obtained remains a realization, since its principal
blueprint is unchanged. Isomorphic requirements are realized
by composing with the isomorphisms used to choose the
representatives. After finitely many steps we obtain
$\Delta'$ with all the stated properties, including preservation
of the tuple at $s_*$.
\end{proof}

}

 \begin{lemma}[Completing pre-admissible blueprints]\label{lem:complete-preadmissible}
Suppose $\calM\in \calK$ and $S$ is a finite join semi-lattice with least element $\ast$. Suppose $A_{\ast}=\emptyset$, $\abar_{\ast}=(,)$, and for each  for each $\ast\neq t\in S$, $A_t\subseteq M$ is nonempty and $\abar_t$ is an enumeration of $A_t$, and assume that for all $t\in S$, $\Delta_t:=(\calM[A_t], S_{\leq t}, (\abar_u)_{u\in S_{\leq t}})$ is an admissible blueprint.

Then there is an admissible blueprint $\Delta'=(\calA', S',(\abar'_t)_{t\in S'})$ such that the following hold.
\begin{enumerate}
\item $A'\subseteq M$ and $\calA'=\calM[A']$. 
\item $S$ is a sub-poset of $S'$.
\item For all $t\in S$, $S_{\leq t}'=S_{\leq t}$ and $\abar_t'=\abar_t$.
\item Letting $s_*:=\sup S'$, we have $s_*\in S'\setminus S$ and $A'_{<s_*}=\bigcup_{t\in S}A_t$.  
\end{enumerate}
\end{lemma}
{\color{black}
\begin{proof}
To ease notation, throughout we let
$$
D=\bigcup_{t\in S}A_t.
$$
First, let $s_*$ be some new symbol not in $S$, and let $S^*=S\cup \{s_*\}$. We equip $S^*$ with a poset structure by letting it agree with $S$ on $S$ and letting $s_*$ be larger than all elements of $S$. 

Let $d={\color{blue}ht}(s_*)=\dist(\ast,s_*)$, computed in $S^*$.  We will inductively build a sequence $S^{d+1},\allowbreak S^d,\allowbreak S^{d-1},\allowbreak\ldots,\allowbreak S^0$ and tuples $(\abar_t^{d+1})_{t\in S^{d+1}},(\abar_t^d)_{t\in S^d},\ldots, (\abar_t^0)_{t\in S^0}$ such that the following hold for all $0\leq i\leq d+1$.
\begin{enumerate}[(I)]
\item  $S^i$ is a finite join semi-lattice with least element $\ast$ and greatest element $s_*$.
\item For every $t\in S$, $S^i_{\leq t}=S_{\leq t}$ and $\abar_t^i=\abar_t$.
\item Letting $A^i_t$ be the underlying set of $\abar_t^i$ for each $t\in S^i$, $A^i=\bigcup_{t\in S^i}A^i_t$, and $\calA^i=\calM[A^i]$, we have the following. {\color{blue}The blueprint $\Delta^i:=(\calA^i,S^i,(\abar_t^i)_{t\in S^i})$ is pre-admissible. We write $\Delta_t^i=\Delta^i|_t$ for $t\in S^i$.} For every $t\in S^i$ with $t<s_{\ast}$, the blueprint $\Delta^i|_t:=(\calM[A^i_{t}], S^i_{\leq t},(\abar^i_{{\color{blue}t'}})_{t'\in S_{\leq t}^i})$ is admissible{\color{blue}.}
\item $A^i_{<s_*}=D$.
\item For each $i<i'\leq d$, $S^{i'}$ is a subposet of $S^i$, $\abar^i_{s_{\ast}}=\abar_{s_{\ast}}^{i'}$, and for all $u\in S^{i'}\setminus \{{\color{blue}s_*}\}$,
$$
\Delta_u^i=\Delta_u^{i'}\text{ and }\dist_{S^i}(u,{\color{blue}s_*})\leq \dist_{S^{i'}}(u,{\color{blue}s_*}).
$$
\item For all $t\in S^i$ with ${\color{blue}\dist(t,s_*)}\geq i$, the following holds. Suppose $\Gamma=(\calB,T,(\bbar_v)_{v\in T})$ is an admissible blueprint satisfying $B\subseteq D$, $\calB=\calM[B]$, and $|T|\leq \dist_{S^i}(t,s_{\ast})/2$. For any $t'\in T$ and any isomorphism $(f,id_{{\color{blue}A^i_t}}):\Delta^i|_t\rightarrow \Gamma|_{{\color{blue}t'}}$, there exists $u\in S^i$ such that $t\leq u<{\color{blue}s_*}$ and an isomorphism $(g,id_B):\Gamma \rightarrow \Delta^i|_u$ such that $g(f(v))=v$ for all $v\in S^i_{\leq t}$.
\end{enumerate}

{\color{blue}We construct the sequence by downward induction, using Lemma \ref{lem:preadm}. After constructing $\Delta^0$, we will verify that it is admissible and take $\Delta'=\Delta^0$.}

{\color{blue}
Before starting the induction, choose $\abar_{s_*}$ as follows.
The set $D$ is finite, since $S$ and each $A_t$ are finite.
Also $d\geq1$, since $\ast<s_*$.
For each $1\leq i\leq d$ and each $\abar\in D^{|\xbar_i|}$,
choose $\bbar\in M^{|\ybar_i|}$ such that
$$
\calM\models Q_i(\abar;\bbar).
$$
For each $1\leq i\leq d$ and each $\cbar\in D^{|\zbar_i|}$,
choose $j\geq1$ such that
$$
\calM\models\theta_{i,j}(\cbar).
$$
There are only finitely many such choices. Since $M$ is infinite,
choose a finite $A_{s_*}\subseteq M$ containing $D$ and all
coordinates of the chosen tuples $\bbar$, and with $|A_{s_*}|$
at least $d$ and every chosen index $j$. Let $\abar_{s_*}$ be
an enumeration of $A_{s_*}$. The chosen formulas belong to
$\calL_{\calK}^{|A_{s_*}|}$ and hold in $\calM[A_{s_*}]$,
since they are quantifier-free. Throughout the induction we
will keep this tuple at $s_*$ and its height equal to $d$.
}

\noindent{\bf Base case $d+1$:} Let $S^{d+1}=S^*$ and $\abar_t^{d+1}=\abar_t$ for all $t\in S^{d+1}$. {\color{blue}The joins of pairs from $S$ are unchanged in $S^*$,
and every pair containing $s_*$ has join $s_*$. Thus $S^{d+1}$
is a finite join semi-lattice with least element $\ast$ and
greatest element $s_*$. The sets at the old points increase along the order,
since the given principal blueprints are admissible. Their
principal ideals and heights are unchanged, and the new top
set contains $D$ and has size at least $d$. Thus
$A^{d+1}=A_{s_*}$, and $\Delta^{d+1}$ is a blueprint. Its
proper principal blueprints are the given ones, so it is
pre-admissible.} Then (I)-(IV) hold by our assumption and the definition of $D$. Item (V) holds vacuously, and item (VI) also holds vacuously because there exist no $u\in S^{d+1}$ with $\dist_{S^{d+1}}(u,s_*)\geq d+1$.
{\color{blue}Indeed, (V) has no instance at this stage, since
there is no $i'$ with $d+1<i'\leq d$. For (VI), a chain
from $u$ to $s_*$ can be extended down to $\ast$ if $u\ne\ast$.
Therefore, for every $u\in S^{d+1}$,
$$
\dist_{S^{d+1}}(u,s_*)
\leq\dist_{S^{d+1}}(\ast,s_*)=d.
$$
Thus no $u$ satisfies the distance hypothesis in (VI).}

\noindent{\bf Induction Step:} Suppose $1\leq i\leq d+1$ and assume by induction we have constructed $S^i$ and $(\abar_t^i)_{t\in S^i}$ and $(A_t^i)_{t\in S^i}$ satisfying (I)-(VI).   If (I)-({\color{blue}VI}) {\color{blue}are satisfied at stage $i-1$ by the choice $S^{i-1}=S^i$ and $\abar_t^{i-1}=\abar_t^i$ for all $t\in S^i$}, just let $S^{i-1}=S^i$ and ${\color{blue}\abar_t^{i-1}}=\abar_t^i$ for each $t\in S^{i-1}$, and go to the next step.  Otherwise, take $S^{i-1}$ and $(\abar_t^{i-1})_{t\in S^{i-1}}$ from an application of Lemma \ref{lem:preadm} {\color{blue}to $\Delta^i$ with parameter $i-1$}.

{\color{blue}
We check that this completes the induction. The first alternative
preserves the tuple and height at $s_*$ and gives (I)-(VI) at
stage $i-1$ by its hypothesis. When $i=1$, this alternative
always applies. Indeed, every $t<s_*$ has positive distance
from $s_*$, so (VI) at stage $1$ already supplies all the
requirements at proper points for stage $0$. The case $t=s_*$
in (VI) imposes no requirement, since it would require
$|T|\leq0$. Conditions (I)-(IV) are unchanged on copying the
semilattice and tuples. For (V), the new comparison with
stage $1$ consists of identities. Comparisons with stages
$i'>1$ are inherited from (V) at stage $1$.

Consequently the second alternative is used only when
$1\leq i-1\leq d$. By (III), $\Delta^i$ is pre-admissible.
The current height of $s_*$ is $d$, as holds at the base case
and is preserved by both alternatives. Hence Lemma
\ref{lem:preadm} applies to $\Delta^i$ with parameter $i-1$.
It preserves all old tuples, all old proper principal
blueprints, all old distances to $s_*$, and the union $D$ of
the sets below $s_*$. In particular, the ambient structure
and the tuple at $s_*$ are unchanged, so
$$
A^{i-1}=A^i\qquad\text{and}\qquad\calA^{i-1}=\calA^i.
$$
The finite join semi-lattice and pre-admissibility supplied
by the lemma give (I) and (III). Preservation of the
principal ideals and tuples of the original points $t\in S$
gives (II), and preservation of the union below $s_*$ gives
(IV).

For (V), the comparison with stage $i$, when $i\leq d$,
follows directly from the lemma. For $i<i'\leq d$ and
$u\in S^{i'}\setminus\{s_*\}$, combine its conclusions
with (V) at stage $i$ to obtain
$$
\Delta_u^{i-1}=\Delta_u^i=\Delta_u^{i'},
$$
and
$$
\dist_{S^{i-1}}(u,s_*)
=\dist_{S^i}(u,s_*)
\leq\dist_{S^{i'}}(u,s_*).
$$
The subposet inclusions and equalities of the top tuples
follow in the same way. This proves (V). The lemma also
preserves the distance from $\ast$ to $s_*$ and the tuple
at $s_*$, so its height remains $d$ and its tuple remains
the chosen $\abar_{s_*}$.

For (VI), let $t\in S^{i-1}$ have distance at least $i-1$
from $s_*$, and fix $\Gamma$, $t'$, and an initial
isomorphism $(f,id_{A_t^{i-1}})$ satisfying the hypotheses
of (VI) at stage $i-1$. Every point added at this step has distance at
most $(i-1)/2<i-1$, so $t\in S^i$ and its distance is
unchanged. If its distance is exactly $i-1$, the required
assertion is supplied by Lemma \ref{lem:preadm}. Otherwise
its distance is at least $i$, and we use (VI) at stage $i$.
The principal blueprint at $t$, the set $D$, and the distance
bounding $|T|$ are unchanged. Hence the same $\Gamma$ and
initial isomorphism satisfy the hypotheses at stage $i$.
The resulting $u<s_*$ still has the same principal blueprint
at stage $i-1$, so the same map $(g,id_B)$ is an isomorphism
from $\Gamma$ to $\Delta^{i-1}|_u$. Also
$S^{i-1}_{\leq t}=S^i_{\leq t}$, so $g(f(v))=v$ holds for
every $v\in S^{i-1}_{\leq t}$. Thus the same isomorphism
realizes the requirement at stage $i-1$. This proves (VI).

At the end, $\Delta^0$ is pre-admissible by (III), and (VI)
gives clause (2) of admissibility at $s_*$. The tuple at $s_*$
is still the chosen $\abar_{s_*}$, its height is still $d$,
and $A^0_{<s_*}=D$ by (IV). Moreover, since $\Delta^0$
is a blueprint and its top tuple is unchanged,
$$
A^0=A^0_{s_*}=A_{s_*}
\qquad\text{and}\qquad
\calA^0=\calM[A_{s_*}].
$$
Thus the parameter tuples, the relevant axiom indices,
and the finite structure at $s_*$ are the same as when the
witnesses and disjuncts were chosen. Those choices give
clause (1) at $s_*$ as well. It follows that
$\Delta^0$ is admissible. With $\Delta'=\Delta^0$, the
conclusions of the lemma follow from the construction,
(I), (II), (IV), and the definition of $\calA^0$.
}
\end{proof}
}

\begin{corollary}[Extending coherent blueprints]\label{cor:extend-coherent}
Suppose $\calM\in \calK$ and $S$ is a finite join semi-lattice with least element $\ast$. Suppose $A_{\ast}=\emptyset$, $\abar_{\ast}=(,)$, and for each $t\in S$, $\abar_t$ is an enumeration of a finite nonempty subset $A_t\subseteq M$. Assume that for all $t\in S$, $\Delta_t:=(\calM[A_t], S_{\leq t}, (\abar_u)_{u\in S_{\leq t}})$ is an admissible blueprint.

Then for every finite $F\subseteq M$ there is an admissible blueprint $\Delta_F=(\calA', S',(\abar'_t)_{t\in S'})$ such that the following hold.
\begin{enumerate}
\item $A'\subseteq M$ and $\calA'=\calM[A']$. 
\item $S$ is a sub-poset of $S'$.
\item For all $t\in S$, $S_{\leq t}'=S_{\leq t}$ and $\abar_t'=\abar_t$.
\item Letting $s:=\sup S'$, we have $s\in S'\setminus S$ and $A_s'\supseteq F\cup \bigcup_{t\in S}A_t$.
\end{enumerate}
\end{corollary}
{\color{blue}\begin{proof} 
Apply Lemma~\ref{lem:complete-preadmissible} to obtain an
admissible blueprint over $\calM$ with a new greatest element
$s$ and with underlying sets $\widetilde A_t$ satisfying
\[
  \widetilde A_{<s}=\bigcup_{t\in S}A_t.
\]
Apply Lemma~\ref{lem:extend-top} to this blueprint and the finite
set $F$. The semilattice and every tuple below $s$ remain
unchanged. Its new top set is
$A'_s=\widetilde A_s\cup F$, which contains
$F\cup\bigcup_{t\in S}A_t$ by monotonicity.
Both lemmas preserve every original principal ideal and tuple,
so the resulting blueprint has all the stated properties.
\end{proof}}

\begin{definition}[Infinite blueprints]
An \emph{infinite blueprint} is a tuple $\Delta=(\calA,S,(\abar_s)_{s\in S})$ such that
\begin{enumerate}
\item $\calA$ is a countable $\calL_{\calK}$-structure.
\item $S$ is a countably infinite join semi-lattice with least element $\ast$, and such that $S_{\leq t}$ is finite for all $t\in S$.
\item For all $t\in S$, $\abar_t$ enumerates a finite subset $A_t\subseteq A$.
\item $A_{\ast}=\emptyset$, and $A_s\neq \emptyset$ for all $s\in S\setminus \{\ast\}$.
\item $A=\bigcup_{s\in S}A_s$.
\item For every $s\in S$, $\Delta|_s=(\calA[A_s], S_{\leq s}, (\abar_t)_{t\in S_{\leq s}})$ is an admissible blueprint.
\end{enumerate}
\end{definition}

\begin{definition}[blueprint isomorphism]
Suppose $\Delta=(\calA,S, (\abar_s)_{s\in S})$ and $\Delta'=(\calA',S', (\abar'_s)_{s\in S'})$ are infinite blueprints. An \emph{isomorphism} from $\Delta$ to $\Delta'$ is a pair $(f,\sigma)$ such that 
\begin{itemize}
\item $f:S\rightarrow S'$ is an isomorphism of semi-lattices.
\item $\sigma:\calA\rightarrow \calA'$ is an $\calL_{\calK}$-isomorphism.
\item For every $s\in S$, if $\abar_s=(a_1,\ldots, a_{m})$, then 
$$
(\sigma(a_1),\ldots, \sigma(a_{m}))=\abar'_{f(s)}.
$$
\end{itemize}
\end{definition}

\begin{proposition}[Correspondence between $\calK$ and infinite blueprints]\label{prop:blueprint-correspondence}
The following hold.
\begin{enumerate}
\item If $\Delta=(\calA, S, (\abar_s)_{s\in S})$ is an infinite admissible blueprint, then $\calA\in \calK$.
\item For every $\calM\in \calK$, there exists an infinite admissible blueprint $\Delta=(\calM, S, (\abar_s)_{s\in S})$.
\item For any infinite blueprints $\Delta=(\calA, S, (\abar_s)_{s\in S})$ and $\Delta'=(\calA', S', (\abar'_s)_{s\in S'})$, and any isomorphism $\sigma:\calA\rightarrow \calA'$, there exists an isomorphism of semi-lattices $f:S\rightarrow S'$ such that $(f,\sigma)$ is an isomorphism from $\Delta$ to $\Delta'$.
\end{enumerate}
\end{proposition}

{\color{blue}\begin{proof}
We first record an observation used in (1) and (3).
Suppose $\Delta=(\calA,S,(\abar_s)_{s\in S})$ is an infinite
blueprint. Given $q\in S$, a finite $B\subseteq A$, and an
integer $r\geq 1$, there is some $s>q$ such that
\begin{equation}\label{eq:blueprint-cofinality}
  B\subseteq A_{<s}
  \qquad\text{and}\qquad
  \dist_S(q,s)\geq r.
\end{equation}
Indeed, since $A=\bigcup_{v\in S}A_v$, choose
$v_1,\ldots,v_k\in S$ with
$B\subseteq A_{v_1}\cup\cdots\cup A_{v_k}$, and put
\[
  w=q\vee v_1\vee\cdots\vee v_k,
\]
taking $w=q$ if $B=\emptyset$. Then $B\subseteq A_w$.
The semilattice $S$ has no greatest element, since it is infinite
and each principal ideal is finite. Given any $v\in S$, choose
$v'\not\leq v$; then $v\vee v'>v$. Repeating this gives a
strict chain
\[
  w=w_0<w_1<\cdots<w_r=s.
\]
Now $B\subseteq A_w\subseteq A_{<s}$ and
$\dist_S(q,s)\geq r$, proving
\eqref{eq:blueprint-cofinality}.

\medskip
\noindent\emph{(1).}
First, $A$ is infinite: \eqref{eq:blueprint-cofinality} provides
arbitrarily large heights, and $|A_s|\geq ht(s)$.
It is countable by definition.
Fix $i\geq 1$ and $\abar\in A^{|\xbar_i|}$. Apply
\eqref{eq:blueprint-cofinality} with $q=\ast$, with $B$ the set
of coordinates of $\abar$, and with $r=i$. We obtain $s$ with
$\abar\in A_{<s}^{|\xbar_i|}$ and $ht(s)\geq i$.
Admissibility of $\Delta|_s$ gives
$\bbar\in A_s^{|\ybar_i|}$ such that
\[
  \calA[A_s]\models Q_i(\abar;\bbar).
\]
Since $i\leq ht(s)\leq |A_s|$, the formula $Q_i$ belongs to
$\calL_{\calK}^{|A_s|}$. It is quantifier-free, so
$\calA\models Q_i(\abar;\bbar)$. Thus $\calA$ satisfies the
$i$th axiom of the first kind.

Similarly, for $\cbar\in A^{|\zbar_i|}$ choose $s$ with
$\cbar\in A_{<s}^{|\zbar_i|}$ and $ht(s)\geq i$.
Admissibility gives $1\leq j\leq |A_s|$ such that
\[
  \calA[A_s]\models\theta_{i,j}(\cbar).
\]
Both $i$ and $j$ are at most $|A_s|$, so the formula belongs
to $\calL_{\calK}^{|A_s|}$. Quantifier-freeness implies
$\calA\models\theta_{i,j}(\cbar)$.
Hence $\calA$ also satisfies every axiom of the second kind.
The axiomatization of $\calK$ now gives $\calA\in\calK$.

\medskip
\noindent\emph{(2).}
Let $\calM\in\calK$ and enumerate $M=\{m_n:n\in\omega\}$.
Start with the admissible blueprint $\Delta^0$ whose semilattice
is $S^0=\{\ast\}$, whose underlying structure is
$\calM[\emptyset]$, and whose only tuple is empty.
Apply Corollary~\ref{cor:extend-coherent} recursively, at stage
$n$ using $F=\{m_n\}$. This gives admissible blueprints
\[
  \Delta^n=(\calA^n,S^n,(\abar_t^n)_{t\in S^n})
  \qquad(n\in\omega)
\]
over $\calM$, with $s_n=\sup S^n$, such that
\begin{enumerate}[(I)]
\item $S^n$ is a subposet of $S^{n+1}$ and $s_n<s_{n+1}$.
\item For every $t\in S^n$,
$(S^{n+1})_{\leq t}=(S^n)_{\leq t}$ and
$\abar_t^{n+1}=\abar_t^n$.
\item $A_{s_{n+1}}^{n+1}$ contains
$A_{s_n}^n\cup\{m_n\}$.
\end{enumerate}
The corollary applies at each step because all principal
restrictions of an admissible blueprint are admissible, and
their nonleast points have positive height and hence nonempty
underlying sets.

The inclusions preserve joins. To see this, let
$x,y\in S^n$, $z=x\vee_{S^n}y$, and
$z'=x\vee_{S^{n+1}}y$. Since $z$ remains an upper bound,
$z'\leq z$. The principal ideal below $z$ is unchanged, so
$z'\in S^n$. It follows that $z\leq z'$, and hence $z=z'$.

Set $S=\bigcup_{n\in\omega}S^n$, and, for $t\in S^n$, set
$\abar_t=\abar_t^n$. The tuple is independent of the choice of
$n$. The union order makes $S$ a countably infinite join
semi-lattice with least element $\ast$: joins computed in a
stage remain joins in every later stage and hence in the union.
For every $t\in S^n$,
\[
  S_{\leq t}=(S^n)_{\leq t},
\]
so every principal ideal is finite. Also,
$M=\bigcup_{t\in S}A_t$, since $m_n\in A_{s_{n+1}}$ for
every $n$. For $t\in S^n$, the principal blueprint of
$(\calM,S,(\abar_s)_{s\in S})$ at $t$ is exactly
$\Delta^n|_t$, which is admissible. This proves (2).

\medskip
\noindent\emph{(3).}
Fix $\Delta,\Delta'$ and $\sigma$ as in the statement.
We first prove the extension step for a back-and-forth
construction. Suppose $p_0\in S$, $q_0\in S'$, and
\[
  (f_0,\sigma|_{A_{p_0}}):
  \Delta|_{p_0}\longrightarrow\Delta'|_{q_0}
\]
is an isomorphism. Given $p\geq p_0$, we claim that there
are $q\geq q_0$ and an isomorphism
\[
  (f,\sigma|_{A_p}):\Delta|_p\longrightarrow\Delta'|_q
\]
with $f$ extending $f_0$.

Let $B=\sigma(A_p)$, and transport $\Delta|_p$ along $\sigma$
to obtain the admissible blueprint
\[
  \Gamma=(\calA'[B],S_{\leq p},
                  (\sigma(\abar_v))_{v\in S_{\leq p}}),
\]
where $\sigma$ is applied coordinatewise to tuples.
By \eqref{eq:blueprint-cofinality}, applied to $\Delta'$, choose
$s\in S'$ such that
\[
  q_0<s,\qquad B\subseteq A'_{<s},\qquad
  \dist_{S'}(q_0,s)\geq 2|S_{\leq p}|.
\]
Because $\sigma(A_{p_0})=A'_{q_0}$, we have an isomorphism
\[
  (f_0^{-1},id_{A'_{q_0}}):
  \Delta'|_{q_0}\longrightarrow\Gamma|_{p_0}.
\]
Apply clause~(2) of admissibility at $s$, with $t=q_0$ and
$t'=p_0$. It gives $q\in S'$ with $q_0\leq q<s$ and an
isomorphism
\[
  (g,id_B):\Gamma\longrightarrow\Delta'|_q
\]
such that $g(f_0^{-1}(v))=v$ for all $v\in S'_{\leq q_0}$.
Consequently $g$ extends $f_0$. Composing with the isomorphism
from $\Delta|_p$ to $\Gamma$ induced by $\sigma$ proves the
claim.

Enumerate $S=\{x_n:n\in\omega\}$ and
$S'=\{y_n:n\in\omega\}$. Begin with the unique isomorphism
between the principal blueprints at the least elements.
Suppose a finite-stage isomorphism has domain $S_{\leq p_n}$
and range $S'_{\leq q_n}$. Apply the extension step with
$p=p_n\vee x_n$ to include $x_n$ in its domain. Write
$S'_{\leq q}$ for its new range. Now apply the same extension
step with the roles of $\Delta,\Delta'$ reversed and
$\sigma^{-1}$ in place of $\sigma$, extending the inverse map
to $S'_{\leq q\vee y_n}$. Invert the resulting map to obtain
the next stage. Both steps preserve the preceding map.

This constructs an increasing sequence of principal-blueprint
isomorphisms whose union has domain all of $S$ and range all
of $S'$. Its semilattice part $f:S\longrightarrow S'$ is an
order isomorphism, hence a semi-lattice isomorphism. Every
finite-stage map respects the tuples under the fixed map
$\sigma$, so
\[
  \sigma(\abar_s)=\abar'_{f(s)}\qquad(s\in S).
\]
Thus $(f,\sigma)$ is an isomorphism from $\Delta$ to $\Delta'$.
\end{proof}
}

% It can be shown (1) follows from Fraisse theory. In particular, for (1), given an infinite admissible blueprint, it is the Fraisse limit of its age.  This will be axiomatized by the extension axioms by Fraisse theory (plus the fact it has the right age), so by the axiomatization for $\calK$, the resulting $\calL_{\calK}$ structure is in $\calK$. If you set things up correctly you see that the joins are giving the algebraic closure and you are taking the fraisse limit over algebraically closed sets, and this is why we need the semi-lattice structure. One the other hand, given $\calM$ you basically build the blueprint structure by hand. I think (3) is then just because everything is done with enough genericity.  

\section{Formally defining the language and stating the axioms}\label{sec:strong-closures}

\begin{definition}[Defining $\calB$]
Let $\calB$ contain one isomorphism type of each admissible blueprints $\Delta=(\calA, S, (\abar_s)_{s\in S})$ with $S\neq \{\ast\}$.
\end{definition}

Using the definitions the following is not hard to prove.

\begin{lemma}
There exists a sequence of sets $(\calB_i)_{i\in \mathbb{N}}$ such that the following holds.
\begin{itemize}
\item $\bigcup_{i\in \mathbb{N}}\calB_i=\calB$,
\item For each $i\in \mathbb{N}$, $\calB_i$ is nonempty and finite, and $\calB_i\subseteq \calB_{i+1}$.
\item For each $i\in \mathbb{N}$, if $\Delta=(\calA, S, (\abar_s)_{s\in S})\in \calB_i$, then for all $s\in S\setminus \{\ast\}$, $\Delta|_s$ is isomorphic to some element of $\calB_i$.
\end{itemize}
\end{lemma}
\begin{proof}
Obvious since $\calB$ is countable and each admissible blueprint is finite.
\end{proof}
For the rest of the paper, we fix such a sequence $(\calB_n)_{n\in \mathbb{N}}$.  We are now ready to define the auxiliary integers $b_n,N_n$ for each $n$.

\begin{definition}
For each $n\in \mathbb{N}$, we define integers $b_n$ and $N_n$ as follows.
\begin{enumerate}
\item Set $b_n=\max\{|S|-1: (\calA,S,(\abar_s)_{s\in S})\in \calB_n\}$.
\item Let $q_n=2^{b_n}+1$, and then let $N_n=3q_n^{b_n}$.
\end{enumerate}
\end{definition}

We will also use some auxiliary functions.  Throughout we let
$$
g(x)=\lceil \log_2(x+1)\rceil.
$$
We also require some growth functions defined for each integer. 

\begin{definition}
For each $n\in \mathbb{N}$, define $F_n:\mathbb{N}\rightarrow \mathbb{R}$ by setting 
$$
F_n(x)=N_n(1-q_n^{-x}).
$$
\end{definition}

Note $F_n$ is integer valued for all $0\leq x\leq b_n$.  The salient fact about the above choices includes that for the function $F(k)=N_n(1-q_n^{-k})$, we have that $F(k+1)-F(k)\geq 3$ for all $0\leq k<b_n$.  We now formally state the axioms involving the $P_{\Delta}$.

Below, we use some additional notation. Given a blueprint $\Delta=(\calA, S, (\abar_s)_{s\in S})$, recall that $S$ is a join semi-lattice with least element $\ast$.  We let $S^{\circ}$ denote the join semi-lattice induced by $S$ on $S\setminus \{\ast\}$.  Given an injection $f:S'\rightarrow S$ with $f(\ast)=\ast$, and $\xbar=(x_t)_{t\in S^{\circ}}$, write $\xbar_f$ to denote the tuple $(x_{f(t)})_{t\in (S')^{\circ}}$.  Given a finite set $I$ and a tuple of variables $\xbar=(x_i)_{i\in I}$ in the $R_n$-sort, we define the following formula which says the elements in tuple are distinct and lie in the same fibre of $\rho_n$.
$$
Fib_{n,I}(\xbar)=\bigwedge_{i\neq j\in I}x_i\neq x_j \wedge \bigwedge_{i,j\in I}\rho_n(x_i)=\rho_n(x_j).
$$

\begin{definition}[Block predicates]
Suppose $n\geq 0$ is an integer. Let $\Delta=(\calA, S, (\abar_s)_{s\in S})$ be an admissible blueprint whose isomorphism type is in $\calB_n$, and let $k=|S|-1$.  Then define $P^n_{\Delta}(x_1,\ldots, x_k)$ to be a $k$-ary relation on the sort $R_n$.  For convenience, we will often index the variables by $S^{\circ}$ and write $P^n_{\Delta}((x_t)_{t\in S^{\circ}}))$.  When the $n$ is clear from context, we will just write $P_{\Delta}$.
\end{definition}

\begin{definition}[Block axioms]\label	{def:block-axioms}
Fix $n\in \omega$ and $\Delta=(\calA, S, (\abar_s)_{s\in S})$ and $\Gamma=(\calA',S', (\abar_s')_{s\in S'})$ from $\calB_n$. Define $\calE_{n,\Delta}$ to be the set which contains all sentences of the following forms, and $\Gamma$ ranges over $\calB_n$. 
\begin{enumerate}
\item $\forall \xbar\in R_n\left( P_{\Delta}(\xbar)\rightarrow Fib_{n,S^{\circ}}(\xbar)\right)$.
\item Given an injection $f:S'\rightarrow S$ with $f(\ast)=\ast$, if for some $s\in S^{\circ}$, there exists an isomorphism $(f,\sigma)$ from $\Gamma$ to $\Delta|_s$, then we have the axiom 
$$
\forall \xbar\in R_n\left(P_{\Delta}(\xbar)\rightarrow P_{\Gamma}(\xbar_f)\right).
$$
\item Given an injection $f:S'\rightarrow S$ with $f(\ast)=\ast$, if for all $s\in S^{\circ}$, there is no isomorphism of the form $(f,\sigma)$ from $\Gamma$ to $\Delta|_s$, then we have the axiom 
$$
\forall \xbar\in R_n\left(P_{\Delta}(\xbar)\rightarrow \neg P_{\Gamma}(\xbar_f)\right).
$$
\item For every nonempty $J\subseteq S^{\circ}$ and $v\in S^{\circ}$ satisfying $v\leq \sup_SJ$, we have the axiom
$$
\forall \xbar\in R_n\forall \ybar\in R_n\left(\left(P_{\Delta}(\xbar)\wedge P_{\Gamma}(\ybar)\wedge \bigwedge_{w\in J}\left(\bigvee_{t\in (S')^{\circ}}x_w=y_t\right)\right)\rightarrow \bigvee_{t\in (S')^{\circ}}x_v=y_t\right).
$$
\end{enumerate}
\end{definition}

We will include $\calE_{n,\Delta}$ in our theory for every integer $n\geq 1$ and $\Delta \in \calB_n$.

Given a model of our target theory, which we will finish describing in full rigor in the next sections, we will call a set $B$ a \emph{block} precisely when, for some enumeration $\bbar$ of $B$ there is some $\Delta$ so that $P_{\Delta}(\bbar)$ holds.  Note any such enumeration $\bbar$ by our convention takes the form $\bbar=(b_t)_{t\in S^\circ}$, and thus this will induce  a join semilattice structure on $B$.

Continuing the language description.

\begin{definition}[$D$-relations]
For all integers $k\geq 1$ and $n\geq 0$ and $1\leq j\leq kN_n$, we have a $k$-ary relation symbol $D_{n,k,j}$ on the sort $R_n$.
\end{definition}

\begin{definition}[$D$-axioms, basic]\label{def:basic-D-axioms}
For all integers $k\geq 1$ and $n\geq 0$ and $1\leq j\neq j'\leq kN_n$, include the following basic axioms.
\begin{enumerate}
\item $\forall \xbar\in R_n\left(Fib_{n,[k]}(\xbar) \leftrightarrow \bigvee_{\ell=1}^{kN_n}D_{n,k,\ell}(\xbar)\right)$
\item $\forall \xbar\in R_n \neg \left(  D_{n,k,j}(\xbar)\wedge D_{n,k,j'}(\xbar)\right)$
\item for any permutation $\sigma$ of $[k]$, $\forall \xbar\in R_n\left(D_{n,k,j}(\xbar)  \leftrightarrow D_{n,k,j}(\sigma(\xbar))\right)$
\end{enumerate}
\end{definition}

In the axioms below, we encourage the reader to recall our notation in which, given  $\xbar\in R_n$, if $Fib_{n,|\xbar|}(\xbar)$ holds, we write   $d_n(\xbar)=j$ if $D_{n,|\xbar|,j}(\xbar)$ holds. The axioms above mean this will be well defined in any model of the theory we are describing.  The axioms also tell us that $d_n$ is independent of the order of the variables, so is really encoding a dimension function on the finite subsets of the sort $R_n$ contained in fibres of the $\rho_{n,m}$ maps.  The axioms below are then meant to say that this dimension is graphic (item (1)), that the resulting $\delta$ grows sufficiently fast (item (2)), that the value of $d_n$ on a set depends only on the semilattice closure of that set (item (3)), and finally, a final axiom telling us $\delta$ grows sufficiently fast when we add points.  The reader may wish to review Lemmas \ref{lem:magic}, \ref{lem:equalcl}, and \ref{lem:graphic-strong} for an indication of why these axioms are appearing.  In particular, they will be used to detect strong closures and to relate the dimension closure to the semilattice closure in models of our theory.

\begin{definition}[$D$-axioms, interesting]\label{def:D-axioms}
For each $\textcolor{blue}{n\geq0}$, include the following basic axioms.
\textcolor{blue}{All variables in the displayed sentences have sort $R_n$. For an indexed tuple $\xbar$, write $\xbar_J$ for the subtuple indexed by $J$, in the induced order.}
\begin{enumerate}
\item \begingroup\color{blue}
For each $k\geq1$, let
\[
\calU_{n,k}=\{(S_1,\ldots,S_k):S_i\subseteq[kN_n],\ 1\leq |S_i|\leq N_n
\text{ for }i\in[k]\}.
\]
For $\mathcal S=(S_i)_{i\in[k]}\in\calU_{n,k}$ and $\emptyset\neq J\subseteq[k]$, put $j_{\mathcal S}(J)=|\bigcup_{i\in J}S_i|$. Include
\[
\forall\xbar\in R_n\left(Fib_{n,[k]}(\xbar)\rightarrow
\bigvee_{\mathcal S\in\calU_{n,k}}
\bigwedge_{\emptyset\neq J\subseteq[k]}
D_{n,|J|,j_{\mathcal S}(J)}(\xbar_J)\right).
\]
\endgroup
\item \begingroup\color{blue}
For each $k\geq1$, include
\[
\forall\xbar\in R_n\left(Fib_{n,[k]}(\xbar)\rightarrow
\bigvee_{k+g(k)\leq j\leq kN_n}D_{n,k,j}(\xbar)\right).
\]
\endgroup
\item \begingroup\color{blue}
For each $\Delta=(\calA,S,(\abar_s)_{s\in S})\in\calB_n$ and nonempty $J\subseteq S^\circ$, put
\[
c_\Delta(J)=|\{v\in S^\circ:v\leq\sup_S J\}|.
\]
For $\xbar=(x_s)_{s\in S^\circ}$, include
\[
\forall\xbar\in R_n\left(P_\Delta(\xbar)\rightarrow
D_{n,|J|,F_n(c_\Delta(J))}(\xbar_J)\right).
\]
\endgroup
\item \begingroup\color{blue}
For each $\Delta=(\calA,S,(\abar_s)_{s\in S})\in\calB_n$, put $k=|S^\circ|$ and $\xbar=(x_s)_{s\in S^\circ}$. For every $r\geq1$ and $\ybar$ of length $r$, include
\[
\begin{aligned}
\forall\xbar\in R_n\forall\ybar\in R_n\bigg(
   &\big(P_\Delta(\xbar)\wedge Fib_{n,[k+r]}(\xbar,\ybar)\big)\\
   &\longrightarrow
   \bigvee_{F_n(k)+r<j\leq(k+r)N_n}D_{n,k+r,j}(\xbar,\ybar)\bigg).
\end{aligned}
\]
\endgroup
\end{enumerate}
\end{definition}

\begin{remark}
    For many of our axioms starting from now, it will not be immediately obvious why they are first-order. We will add remarks after the simpler expression of the axioms to explain how to express them in first-order logic. Usually this boils down to the fact that the sizes of everything involved are bounded.
\end{remark}

% \begin{definition}[$D$-axioms, interesting]
% For each $k,n\geq 1$ and $1\leq j\neq j'\leq kN_n$, include the following basic axioms.
% \begin{enumerate}
% \item A sentence stating that, for any $\xbar=(x_1,\ldots, x_m)$, if $Fib_{n,m}$ holds, then $d_n$ is an $N_n$-graphic dimension function on $\{x_1,\ldots, x_m\}$. 
% \end{enumerate}
% \end{definition}

% \begin{remark}
%     For many of our axioms starting from now, it will not be immediately obvious why they are first-order. We will add remarks after the simpler expression of the axioms to explain how to express them in first-order logic. Usually this boils down to the fact that the sizes of everything involved are bounded. TODO
% \end{remark}

\subsection{Amalgamations of blueprints}

\begin{definition}
    A level-$n$ block structure consists of a set $V$, interpretations of the predicates $P_\Delta$ for $\Delta \in \mc{B}_n$, and a dimension function $d : V^{<\omega} \to \mathbb{N}$ satisfying the following conditions.
    \begin{enumerate}
        \item The predicates $P_\Delta$ satisfy the block axioms of Definition~\ref{def:block-axioms}, except that all elements of $V$ are automatically considered to be in the same set $V_u$.
        \item The restriction of $d$ to every finite subset of $V$ is $N_n$-graphic.
        \item For every finite $X\subseteq V$,
    \[
        \delta_d(X)\geq g(|X|).
    \]
         \item For every block $B$ and every $X\subseteq B$,
    \[
        d(X)=F_n(|\cl_B(X)|),
    \]
    where $\cl_B$ is the closure in the join semilattice
    structure on $B$ induced by its blueprint.

        \item Every block is strong in $V$.
    \end{enumerate}
    These correspond to the four conditions in Definition~\ref{def:D-axioms}. If $V$ is
countable (which will usually be the case) then $d$ is $N_n$-graphic by
Corollary~\ref{cor:onewitness}.
\end{definition}

\begin{definition}
    Given level-$n$ block structures $\mc{A}$ and $\mc{B}$, we say that $\mc{A}$ is a block substructure of $\mc{B}$ if it is a subset and the block structure on $\mc{A}$ is that induced by $\mc{B}$.
\end{definition}

\begin{lemma}\label{lem:block-amalgamation}
    Given two finite or countable level-$n$ block structures $\mc{B}$ and $\mc{C}$ with a common finite block substructure $\mc{A}$ which is strong in both $\mc{B}$ and $\mc{C}$, there is a block structure $\mc{D}$ amalgamating $\mc{B}$ and $\mc{C}$ over $\mc{A}$. Moreover, $\mc{A}$, $\mc{B}$, and $\mc{C}$ are strong in $\mc{D}$, the domain of $\mc{D}$ is the disjoint union of $\mc{B} - \mc{A}$, $\mc{C} - \mc{A}$, and $\mc{A}$, and $\mc{D}$ contains no new blocks.
\end{lemma}
\begin{proof}
    We may assume that $\mc{B} \cap \mc{C} = \mc{A}$. Let the domain of $\mc{D}$ be $\mc{B} \cup \mc{C}$, and let the blocks of $\mc{D}$ be exactly the blocks of $\mc{B}$ and $\mc{C}$. It remains to define the function $d$ on $\mc{D}$.

    We can choose an assignment of sets $(S_x)_{x \in \mc{B}}$ of size at most $N$ such that for all $X \subseteq \mc{B}$, $d(X) = |\bigcup_{x \in X} S_x|$. Similarly, we can choose another assignment of sets $(S_x)_{x \in \mc{C}}$ of size at most $N$ such that for all $X \subseteq \mc{C}$, $d(X) = |\bigcup_{x \in X} S_x|$. Since the dimension functions $d$ from each of $\mc{B}$ and $\mc{C}$ agree on $\mc{A}$, after renaming, we may assume that $S_x = S_x'$ for $x \in \mc{A}$. Thus there will be no confusion if we just write $S_x$ for $x \in \mc{D}$. We may assume that the rest of the symbols are disjoint, that is, for $x \in \mc{B}$ and $x' \in \mc{C}$, $S_x \cap S_{x'} \subseteq \bigcup_{y \in \mc{A}} S_y$. With this assignment, we can define $d$ on all of $\mc{D}$.

        We must check that $d$ satisfies the required properties.
    \begingroup
    \color{blue}
    By construction, $d$ is $N$-graphic and agrees with the
    original dimension functions on $\mc{B}$ and $\mc{C}$.
    In particular, since there are no new blocks, for every
    block $W$ of $\mc{D}$ and every $X \subseteq W$ we have
    \[
        d(X) = F_n(|\cl_W(X)|).
    \]

    We will show below that both $\mc{B}$ and $\mc{C}$ are
    strong in $\mc{D}$. Assuming this for the moment, every
    block of $\mc{D}$ is strong in $\mc{D}$ by transitivity
    of strength.

    We also check that $\delta_d(X) \geq g(|X|)$ for every
    finite $X \subseteq \mc{D}$. This is immediate if $X$
    is contained in either $\mc{B}$ or $\mc{C}$. Otherwise,
    write $X_B = X \cap \mc{B}$ and $X_C = X \cap \mc{C}$,
    and suppose without loss of generality that
    $|X_B| \geq |X_C|$. Since $\mc{B}$ is strong in
    $\mc{D}$, we have
    \begin{align*}
        \delta_d(X)
        &\geq \delta_d(X_B) + 1 \\
        &\geq g(|X_B|) + 1 \\
        &\geq g(2|X_B|) \\
        &\geq g(|X|),
    \end{align*}
    where the third inequality follows from the fact that
    $g(k) = \lceil \log_2(k+1) \rceil$.

    We must also check that the blocks of $\mc{D}$ satisfy
    the intersection condition. Suppose that $U$ is a block
    of $\mc{B}$ and $W$ is a block of $\mc{C}$ with
    $U \cap W \neq \emptyset$. Since $\mc{A}$ is strong
    in both $\mc{B}$ and $\mc{C}$, $U \cap \mc{A}$ and
    $W \cap \mc{A}$ are closed parts of $U$ and $W$
    respectively, and hence are blocks of $\mc{A}$. Thus
    \[
        U \cap W = (U \cap \mc{A}) \cap (W \cap \mc{A})
    \]
    is a closed part of both $U \cap \mc{A}$ and
    $W \cap \mc{A}$, and hence of both $U$ and $W$,
    with the same induced blueprint on both sides.
\endgroup

    Finally, we check that $\mc{B}$ (and, symmetrically, $\mc{C}$) is strong in $\mc{D}$. Given a finite set $X \nsubseteq \mc{B}$, we must show that $\delta_d(X) > \delta_d(X \cap \mc{B})$.    Write $X = X_B \cup X_C$ where $X_B = X \cap \mc{B}$
    and $X_C = X \cap \mc{C}$. Since $X \nsubseteq \mc{B}$,
    $X_C \setminus \mc{A}$ is non-empty.
    Since
    \[
        \left(\bigcup_{x \in X_B} S_x\right)
        \cap \left(\bigcup_{x \in X_C} S_x\right)
        \subseteq \bigcup_{x \in \mc{A}} S_x,
    \]
    we have
    \[
        d(X) \geq d(X_B) + d(\mc{A} \cup X_C) - d(\mc{A}).
    \]
    Thus
    \[
        \delta(X) \geq \delta(X_B) + \delta(\mc{A} \cup X_C)
        - \delta(\mc{A}) \geq \delta(X_B) + 1
    \]
    where the last inequality is because $\mc{A}$ is strong
    in $\mc{C}$ and so
    $\delta(\mc{A} \cup X_C) > \delta(\mc{A})$.
\end{proof}

\section{Deadlines and carrying forward blocks}

In this section we will describe the deadline functions $\lambda_n : R_n^{<\omega} \to I$ (defined by the relations $\Lambda$) and the carry-forward functions $f_{u \mapsto v} : V_u \to V_v$ (defined by the relations $F$).

\begin{definition}
    We say that a nonempty finite set $X \subseteq V_u$ is \emph{resolved} if it is contained in a block, and \emph{pending} if it is not.
\end{definition}

Whether a set is resolved or pending is definable. The functions $\lambda_n$ will map pending sets to elements of $I$, which one can think of as a level by which the set must be resolved.

\begin{definition}\label{def:deadlines}
    Add to the axiomatization of $T$ the following:
    \begin{itemize}
        \item the partial function $\lambda_n$ has as its domain the pending sets and assigns to a pending set $X \subseteq V_u$ a deadline $\lambda(X) \in I$;
        \item $t_n < \lambda_n(X)$;
        \item $\lambda_n(X) \leq \lambda_n(Y)$ if $X \subseteq Y$ and both $X$ and $Y$ are pending;
    \end{itemize}
\end{definition}

Given $v$ a child of $u$, the function $f_{u \mapsto v}$ is a partial map from $V_u$ to $V_v$ carrying forward elements from $u$ to $v$. It satisfies three rules.

\begin{definition}\label{def:carry-forward}
    Add to the axiomatization of $T$ the following:
    \begin{itemize}
        \item for each block $B \subseteq V_u$, the set $B \cap \dom f$ is empty or closed in $B$;
        \item if $B \cap \dom f$ is non-empty, say satisfying $P_{\Delta}$, then it maps isomorphically onto its image and its image satisfies $P_\Delta$;
        \item if $A \subseteq V_u$ is finite, $A^+ = \text{scl}_{V_v}(f(A \cap \dom(f)))$, and both $A$ and $A^+$ are pending,
        \[ \lambda_{n+1}(A^+) \leq \lambda_n(A).\]
    \end{itemize}
    Note that $f$ is not necessarily injective, though it is injective on each block. Elements which do not belong to a common block may be identified.
\end{definition}

Suppose we have a pending set $A \subseteq V_u$ with $\lambda(A) = i \in (t_{n-1},t_{n})$ where $u \in X_k$ and $k < n$. Then, as we carry $A$ forward along a path $u \to v \to \cdots \to w$, forming $A,A^+,A^{++},\ldots$, once we get to the $n$th level of the tree this set must either be resolved or be empty. It is in this sense that we call $\lambda(A)$ a deadline. If $A$ is a block, then $A^+ = f(A \cap \dom(f))$.

\begin{remark}
    Some thought is needed to see why the axioms in Definitions \ref{def:deadlines} and \ref{def:carry-forward} are first-order. \begingroup
\color{blue}
    First, for each $n$ and $k$, being a pending set of
    size $k$ is first-order definable. Indeed, since
    $\mc{B}_n$ contains only finitely many blueprints up
    to isomorphism, we can express that a tuple is contained
    in a block by a finite disjunction of existential
    formulas. Thus the axioms concerning the existence,
    uniqueness, and monotonicity of deadlines can be
    expressed by first-order sentences, one for each choice
    of the sizes of the sets involved.

    Similarly, the first two conditions of Definition
    \ref{def:carry-forward} are first-order since, for
    each $\Delta \in \mc{B}_n$, there are only finitely
    many possibilities for the intersection of a block
    satisfying $P_\Delta$ with the domain of the
    carry-forward map, and we can specify the required
    block predicate on the image of each such intersection.

    For the last condition, recall that for each $n$ and
    $k$ there is a uniform finite bound on the size of
    the strong closure of a set of size $k$ in a level-$n$
    block structure. Moreover, being strong is first-order
    definable for sets of each fixed finite size, since
    there is a uniform finite bound on the size of a
    witness to a set not being strong. Thus, for fixed
    sizes of $X$ and $Y$, we can express that
    $Y = \scl_{V_u}(X)$ by saying that $X \subseteq Y$,
    that $Y$ is strong, and that no proper subset of $Y$
    containing $X$ is strong.

    Consequently, for each fixed size of $A$, there is
    a uniform finite bound on the size of $A^+$, and
    the relation between $A$ and $A^+$ is first-order
    definable. We can therefore express the last condition
    of Definition~\ref{def:carry-forward} by a first-order
    sentence for each $n$ and each size of $A$.
\endgroup
\end{remark}

\section{Extension axioms}

Recall that $\mc{L}^-$ is the restricted language without the relations $C_n$. Let $\mc{L}^-_{\leq h}$ be the restriction of $\mc{L}^-$ to include only the constant symbols $t_0,t_1,\ldots,t_h$. We include the case $h = \infty$ for simplicity.

\begin{definition}
   Let $I = (I,<,t_0,t_1,\ldots)$ be a fixed model of the Ehrenfeucht theory. A \emph{configuration over $I$} is an $\mc{L}^{-}$-structure satisfying the axioms given so far in Definitions \ref{def:basic-axioms}, \ref{def:block-axioms}, \ref{def:basic-D-axioms}, \ref{def:D-axioms}, \ref{def:deadlines}, and \ref{def:carry-forward}, except that:
    \begin{itemize}
        \item we omit the surjectivity and infinite-fibre requirements on $\pi_n$ and $\rho_n$ but still require $X_0$ to be a singleton;
        \item any of the other sets $X_n$ and $V_u$ can be empty.
    \end{itemize}
    Note that we omit the extension axioms of $T^-$ which are given below in Definition \ref{def:extension-axioms}. A configuration is \emph{finite} if it contains only finitely many elements outside of $I$, and \emph{countable} if it contains only countably many elements outside of $I$.
    
    Let $\mc{A} \subseteq \mc{B}$ be configurations over $I$ with $\mc{A}$ an $\mc{L}^-$-substructure of $\mc{B}$ (fixing $I$). We say that $\mc{A}$ is \emph{closed} in $\mc{B}$ and write $\mc{A} \leqslant \mc{B}$ if
    \begin{itemize}
        \item for each $u \in X_n^{\mc{A}}$, $V_u^{\mc{A}}$ is strong in $V_u^{\mc{B}}$;
        \item if $u \in X_n^{\mc{A}}$ and $v \in X_{n+1}^{\mc{A}}$ is a child of $u$, and $x \in V_u^{\mc{A}}$ and $y \in V_v^{\mc{B}}$ have $f_{u \mapsto v}(x) = y$ in $\mc{B}$, then $y \in V_v^{\mc{A}}$ and so $f_{u \mapsto v}(x) = y$ in $\mc{A}$.
    \end{itemize}
\end{definition}

\begin{lemma}\label{lem:configuration-amalgamation}
    Let $\mc{B}$ and $\mc{C}$ be configurations over $I$ with a common subconfiguration $\mc{A} \subseteq \mc{B},\mc{C}$ over $I$. Suppose moreover that $\mc{A}$ is closed in $\mc{B}$ and $\mc{C}$, and that $\mc{A}$ and $\mc{B}$ are finite and $\mc{C}$ is either finite or countable. Then there is a configuration $\mc{D}$ over $I$ amalgamating $\mc{B}$ and $\mc{C}$ over $\mc{A}$, with $\mc{B}$ and $\mc{C}$ closed in $\mc{D}$. Moreover, we may ensure that the domain of $\mc{D}$ is the disjoint union of the domains of $\mc{B}$ and $\mc{C}$ over their common intersection $\mc{A}$.
\end{lemma}
\begin{proof}
    We may assume that $\mc{B} \cap \mc{C} = \mc{A}$. Let the domain of $\mc{D}$ be the union of the domains of $\mc{B}$ and $\mc{C}$. We inherit the tree structure (i.e., the sorts $X_n$ and functions $\pi_n$) and the associations of $V_u$ with $u$ (i.e., the functions $\rho_n$) from $\mc{B}$ and $\mc{C}$. These agree on $\mc{A}$, and since $\mc{A}$ is closed in $\mc{B}$ and $\mc{C}$, we obtain a rooted tree.

    Four tasks remain: We must define the valuation, amalgamate at each set $V_u$ with $u \in \mc{A}$ (though this is already mostly accomplished by Lemma \ref{lem:block-amalgamation}), define the carry-foward functions on these $V_u$, and finally define the deadline functions on these $V_u$.

    We will begin with the valuation. The only undefined valuations are $\nu_n(u,v)$ where $u \in \mc{B} - \mc{A}$ and $v \in \mc{C} - \mc{A}$ are both in $X_n$. We define such values inductively, defining $\nu_{n-1}$ before defining $\nu_n$. If $X_n^{\mc{A}}$ is non-empty, set
    \[ \nu_n(u,v) = \max_{w \in X_n^{\mc{A}}} \min(\nu_n(u,w), \nu_n(w,v)).\]
    To see that this satisfies the ultrametric inequality, there are four new cases. Suppose that $u,u' \in \mc{B}$ and $v \in \mc{C}$ (or symmetrically two elements in $\mc{C}$ and one in $\mc{B}$). Then, for some $w$ and $w'$ in $\mc{A}$,
    \[ \nu_n(u,v) = \min(\nu_n(u,w),\nu_n(w,v)) \quad \text{ and } \quad \nu_n(u',v) = \min(\nu_n(u',w'),\nu_n(w',v)).\]
    Then
        \begin{align*}
        \nu_n(u,v)
        &\geq \min(\nu_n(u,w'),\nu_n(w',v)) \\
        &\geq \min(\nu_n(u,u'),\nu_n(u',w'),\nu_n(w',v)) \\
        &= \min(\nu_n(u,u'),\nu_n(u',v))
    \end{align*}
    and
    \begin{align*}
        \nu_n(u,u')
        &\geq \min(\nu_n(u,w),\nu_n(w,w'),\nu_n(w',u')) \\
        &\geq \min(\nu_n(u,w),\nu_n(w,v),\nu_n(v,w'),\nu_n(w',u')) \\
        &= \min(\nu_n(u,v),\nu_n(v,u')).
    \end{align*}
    We must also check compatibility with the parents. The only case to check is where $u \in \mc{B}$ and $v \in \mc{C}$ where, for some $w \in X_n^{\mc{A}}$,
    \begin{align*}
        \nu_n(u,v) &= \min(\nu_n(u,w), \nu_n(w,v)) \\&\leq \min(\nu_{n-1}(\pi_n(u),\pi_n(w)),\nu_{n-1}(\pi_n(w),\pi_n(v))) \\&\leq \nu_{n-1}(\pi_n(u),\pi_n(v)).
    \end{align*}
    For defining the valuation we have a second case which is that $X_n^{\mc{A}}$ is empty. In this case fix $u^* \in X_n^{\mc{B}}$ and $v^* \in X_n^{\mc{C}}$ if they exist (if not, there is nothing new to define at this level). Choose $r \in I$ with
    \[ r \leq \nu_{n-1}(\pi_n(u^*),\pi_n(v^*))\]
    and set
    \[ \nu_n(u,v) = \min(\nu_n(u,u^*),r,\nu_n(v^*,v)).\]
    To check the ultrametric inequality, as before, let $u,u' \in \mc{B}$ and $v \in \mc{C}$. Then
        \begin{align*}
        \nu_n(u,v)
        &= \min(\nu_n(u,u^*),r,\nu_n(v^*,v)) \\
        &\geq \min(\nu_n(u,u'),\nu_n(u',u^*),r,\nu_n(v^*,v)) \\
        &= \min(\nu_n(u,u'),\nu_n(u',v))
    \end{align*}
    and
    \begin{align*}
        \nu_n(u,u')
        &\geq \min(\nu_n(u,u^*),\nu_n(u^*,u')) \\
        &\geq \min(\nu_n(u,u^*),r,\nu_n(v^*,v),\nu_n(u^*,u')) \\
        &= \min(\nu_n(u,v),\nu_n(v,u')).
    \end{align*}
    We also check compatibility with parents for $u \in \mc{B}$ and $v \in \mc{C}$.
        \begin{align*}
        \nu_n(u,v)
        &= \min(\nu_n(u,u^*),r,\nu_n(v^*,v)) \\
        &\leq \min\bigl(\nu_{n-1}(\pi_n(u),\pi_n(u^*)),
            \nu_{n-1}(\pi_n(u^*),\pi_n(v^*)),
            \nu_{n-1}(\pi_n(v^*),\pi_n(v))\bigr) \\
        &\leq \nu_{n-1}(\pi_n(u),\pi_n(v)).
    \end{align*}
    This completes the definition of the valuation.

    Next, we describe the amalgamation process at each set $V_u$. The only such sets that must be amalgamated at those corresponding to $u \in X_n^{\mc{A}}$. For such $u$, we have block structures $V_u^{\mc{A}}$, $V_u^{\mc{B}}$, and $V_{u}^{\mc{C}}$ satisfying
    \[
        V_u^{\mc{B}} \cap V_u^{\mc{C}} = V_u^{\mc{A}}.
    \]
    Because $\mc{A}$ is closed in $\mc{B}$ and $\mc{C}$, $V_u^{\mc{A}}$ is strong in both $V_u^{\mc{B}}$ and $V_u^{\mc{C}}$. We can apply Lemma \ref{lem:block-amalgamation} to amalgamate these block structures $V_u^{\mc{D}}$ amalgamating $V_u^{\mc{B}}$ and $V_u^{\mc{C}}$ over $V_u^{\mc{A}}$. We have
    \[  V_u^{\mc{D}} = V_u^{\mc{B}} \cup V_u^{\mc{C}} \]
    and both $V_u^{\mc{B}}$ and $V_u^{\mc{C}}$ are
    strong in $V_u^{\mc{D}}$. There are no new blocks.

    Next, we extend the carry-forward maps $f$.
    \begingroup
    \color{blue}
    Given a node $u$ with child $v$, if $v \in \mc{A}$, set
    \[
        f_{u \mapsto v}^{\mc{D}} =
        f_{u \mapsto v}^{\mc{B}} \cup
        f_{u \mapsto v}^{\mc{C}}.
    \]
    Since $\mc{A}$ is closed in both $\mc{B}$ and $\mc{C}$,
    the two maps agree on $V_u^{\mc{A}}$, including on which
    elements they are defined. If $v \in \mc{B} - \mc{A}$,
    set $f_{u \mapsto v}^{\mc{D}} = f_{u \mapsto v}^{\mc{B}}$,
    and similarly if $v \in \mc{C} - \mc{A}$.

    We must check that these maps satisfy the first two
    conditions of Definition~\ref{def:carry-forward}.
    If $v \in \mc{A}$, this follows immediately since every
    block belongs to either $\mc{B}$ or $\mc{C}$ and the
    carry-forward map on that block is unchanged. The only
    remaining case to consider, up to symmetry, is where
    $u \in \mc{A}$, $v \in \mc{B} - \mc{A}$, and $W$ is
    a block of $V_u^{\mc{C}}$. Writing
    $f = f_{u \mapsto v}^{\mc{D}}$, we have
    \[
        W \cap \dom f =
        (W \cap V_u^{\mc{A}}) \cap \dom f.
    \]
    Since $V_u^{\mc{A}}$ is strong in $V_u^{\mc{C}}$,
    $W \cap V_u^{\mc{A}}$ is empty or a closed part of $W$.
    In the latter case it is a block of $V_u^{\mc{A}}$,
    and hence also of $V_u^{\mc{B}}$. Thus $W \cap \dom f$
    is empty or a closed part of $W \cap V_u^{\mc{A}}$,
    and hence of $W$, and in the latter case is carried
    isomorphically onto a block of $V_v^{\mc{B}}$.
    \endgroup

    Finally, we extend the deadline functions $\lambda$.
    \begingroup
    \color{blue}
    First observe that a pending set in $\mc{B}$ remains
    pending in $\mc{D}$. Indeed, if a nonempty set
    $X \subseteq V_u^{\mc{B}}$ is contained in a block $W$
    of $V_u^{\mc{D}}$, then since $V_u^{\mc{B}}$ is strong
    in $V_u^{\mc{D}}$, $W \cap V_u^{\mc{B}}$ is a closed
    part of $W$ and hence is a block of $V_u^{\mc{B}}$
    containing $X$. Similarly for $\mc{C}$.

    We retain all deadlines from $\mc{B}$ and $\mc{C}$.
    It remains to assign deadlines to finite sets
    $X \subseteq V_u^{\mc{D}}$ which are contained in
    neither $V_u^{\mc{B}}$ nor $V_u^{\mc{C}}$. We call
    such sets \emph{mixed}. Note that every mixed set is
    pending since there are no new blocks, and that mixed
    sets occur only at nodes of $\mc{A}$.

    Given a child $v$ of $u$, write
    \[
        X_v^+ = \scl_{V_v^{\mc{D}}}
        \bigl(f_{u \mapsto v}(X \cap \dom f_{u \mapsto v})\bigr).
    \]
    Working backwards through the finite tree of $\mc{A}$,
    beginning at its leaves, for each $u \in X_n^{\mc{A}}$
    and each mixed set $X \subseteq V_u^{\mc{D}}$, define
    $\lambda_n(X)$ to be the maximum of the following values:
    \begin{enumerate}
        \item $t_{n+1}$,
        \item $\lambda_n(Y)$ for each pending $Y \subseteq X$
        which is not mixed,
        \item $\lambda_{n+1}(X_v^+)$ for each child $v$
        of $u$ in $\mc{A}$ for which $X_v^+$ is pending.
    \end{enumerate}
    There are only finitely many such values, since $X$
    and $\mc{A}$ are finite, and all of these values have
    already been defined.

    Clearly $t_n < \lambda_n(X)$. We check by induction
    backwards through the tree of $\mc{A}$ that the deadlines
    are monotone. Suppose that $X \subseteq Y$ are both
    pending. If $Y$ is not mixed, this follows from the
    corresponding axiom in $\mc{B}$ or $\mc{C}$. If $Y$
    is mixed and $X$ is not, this follows from (2).
    Finally, suppose that both $X$ and $Y$ are mixed.
    For each child $v$ of $u$ in $\mc{A}$ we have
    $X_v^+ \subseteq Y_v^+$, and so if $X_v^+$ is pending
    then $Y_v^+$ is also pending and, by the induction
    hypothesis,
    \[
        \lambda_{n+1}(X_v^+) \leq \lambda_{n+1}(Y_v^+).
    \]
    Thus $\lambda_n(X) \leq \lambda_n(Y)$.

    It remains to check the last condition of
    Definition~\ref{def:carry-forward}. Suppose that $v$
    is a child of $u$ and that $X$ and $X_v^+$ are both
    pending. We must show that
    \[
        \lambda_{n+1}(X_v^+) \leq \lambda_n(X).
    \]
    If $v \in \mc{A}$ and $X$ is mixed, this follows from
    (3). If $v \in \mc{A}$ and $X$ is not mixed, this
    follows from the corresponding axiom in $\mc{B}$ or
    $\mc{C}$, since the carry-forward map on $X$ is
    unchanged and strong inclusions preserve strong closures.

    Suppose now that $v \in \mc{B} - \mc{A}$, the other
    case being symmetric. Let $X_B = X \cap V_u^{\mc{B}}$.
    Since the domain of $f_{u \mapsto v}$ is contained in
    $V_u^{\mc{B}}$, we have
    \[
        X_v^+ = (X_B)_v^+.
    \]
    Since $X_v^+$ is pending, $X_B$ must be nonempty and
    pending, as the carry-forward image of a resolved set
    is contained in a block or is empty, and blocks are
    strong. Thus, by the carry-forward axiom in $\mc{B}$
    and monotonicity of the deadlines,
    \[
        \lambda_{n+1}(X_v^+)
        = \lambda_{n+1}((X_B)_v^+)
        \leq \lambda_n(X_B)
        \leq \lambda_n(X).
    \]

    Thus $\mc{D}$ is a configuration. By construction,
    both $\mc{B}$ and $\mc{C}$ are closed in $\mc{D}$.
\endgroup
\end{proof}

For a configuration $\mc{A}$, let $\mc{A}_{\leq h}$ be the reduct obtained by forgetting the constants $t_n$ for $n > h$. The height of a finite configuration is the greatest $n$ such that $X_n \neq \varnothing$.

\begin{definition}\label{def:extension-axioms}
    Let $\mc{A} \leqslant \mc{B}$ be finite configurations over $I$, and let $h$ be the \emph{height} of $\mc{B}$. We add the following axiom to $T$, using $\mc{M}$ for the ambient model:
    \begin{itemize}
        \item For every finite closed configuration $\mc{A}' \leqslant \mc{M}$ with an isomorphism $f: \mc{A}'_{\leq h} \to \mc{A}_{\leq h}$ there is a closed configuration $\mc{B}' \leqslant \mc{M}$ with 
        $\mc{A}' \leqslant \mc{B}'$ and an isomorphism $g: \mc{B}_{\leq h}' \to \mc{B}_{\leq h}$ extending $f$.
    \end{itemize}
\end{definition}

\begin{remark}
    Against, some thought is needed to see why this is first-order. \begingroup
\color{blue}
    The only difficulty is that even a finite configuration
    over $I$ contains the entirety of the sort $I$. However,
    only finitely many elements of $I$ occur as valuations
    or deadlines in a finite configuration.

    Given finite configurations
    $\mc{A} \leqslant \mc{B}$ over $I$, let $h$ be the
    height of $\mc{B}$. Let $\bar{x}$ be a tuple of
    variables corresponding to the elements of $\mc{A}$
    outside of $I$, and $\bar{y}$ a tuple of variables
    corresponding to the elements of $\mc{B} - \mc{A}$.
    Let $\bar{z}$ be a tuple of variables of sort $I$
    corresponding to all of the elements of $I$ occurring
    as valuations or deadlines in $\mc{B}$. Let
    $\theta(\bar{z})$ describe the order type of these
    elements over $t_0,\ldots,t_h$.

    We can write a first-order formula
    $\varphi_{\mc{B}}(\bar{x},\bar{y},\bar{z})$ describing
    the structure of $\mc{B}$, using the variables
    $\bar{z}$ in place of the corresponding elements of
    $I$. Indeed, we need only specify the tree structure,
    the associations of representatives with nodes,
    the valuations, the block predicates, the dimension
    functions, the deadlines, and the carry-forward maps.
    There are only finitely many possibilities to check,
    since each $\mc{B}_n$ contains only finitely many
    blueprints up to isomorphism and the predicates on
    finite sets are applied to tuples of distinct elements.

    Moreover, we can require that the configuration
    described by $\varphi_{\mc{B}}$ be closed in the
    ambient model. For each fibre we require that the
    corresponding finite set of representatives be strong,
    which is first-order definable by the uniform bound
    on the size of witnesses to non-strength. For each
    edge of the configuration and each representative
    at its parent, we specify either its image under the
    carry-forward map or that the map is undefined on
    that representative in the ambient model.

    Similarly, we obtain a formula
    $\varphi_{\mc{A}}(\bar{x},\bar{z})$ describing
    $\mc{A}$ as a closed configuration, using only those
    variables from $\bar{z}$ corresponding to valuations
    and deadlines occurring in $\mc{A}$.

    We now include the axiom
    \[
        \forall \bar{z}\,\forall \bar{x}\,
        \bigl(
            \theta(\bar{z}) \wedge
            \varphi_{\mc{A}}(\bar{x},\bar{z})
            \ \longrightarrow\
            \exists \bar{y}\,
            \varphi_{\mc{B}}(\bar{x},\bar{y},\bar{z})
        \bigr).
    \]
    Note that we universally quantify even those variables
    in $\bar{z}$ corresponding to elements of $I$ which
    occur as valuations or deadlines in $\mc{B}$ but not
    in $\mc{A}$. This ensures that we can prescribe the
    valuations and deadlines of the extension.

    To see that this gives the desired extension axiom,
    given an isomorphism
    $f : \mc{A}'_{\leq h} \to \mc{A}_{\leq h}$, interpret
    each variable in $\bar{z}$ corresponding to $s \in I$
    by $f^{-1}(s)$. Since $f$ fixes $t_0,\ldots,t_h$,
    these values satisfy $\theta(\bar{z})$. The witnesses
    $\bar{y}$ then give the desired closed extension
    $\mc{B}'$ and an isomorphism extending $f$.

    Conversely, any assignment satisfying $\theta(\bar{z})$
    gives a configuration over $I$ by replacing the
    valuations and deadlines of $\mc{B}$ by the assigned
    values, since all of the axioms on levels up to and
    including $h$ depend only on their order type over
    $t_0,\ldots,t_h$. Applying the extension axiom to this
    configuration gives the corresponding instance of the
    first-order axiom scheme.
\endgroup
\end{remark}

We remarked in Section \ref{sec:basic-axioms} that valuation-balls in $X_n$ were carried by $\pi_n$ to valuation-balls in $X_{n-1}$. Given $u \in X_n$, let $B_t(u) = \{ v \in X_n : \nu_n(u,v) \geq t \}$ be the $t$-ball around $u$. One direction of this is the fact that $\nu_n(u,v) \leq \nu_{n-1}(\pi_n(u),\pi_n(v))$. The other direction requires the extension axioms, as so we are now ready to prove this.

\begin{lemma}\label{lem:projection-of-balls}
    Given $u \in X_n$, $n \geq 1$, and $t \in I$,
    \[ \pi_n[B_t(u)] = B_t(\pi_n(u)).\]
\end{lemma}
\begin{proof}
    On direction is easy: If $v \in B_t(u)$ then
    \[ \nu_{n-1}(\pi_n(u),\pi_n(v)) \geq \nu_n(u,v) \geq t\]
    and so $\pi_n(v) \in B_t(\pi_n(u))$.

    For the other direction, suppose that $w \in B_t(\pi_n(u))$. We must find a child $v$ of $w$ such that $v \in B_t(u)$. If $w = \pi_n(u)$, then we can take $v = u$. Otherwise, we use the extension axiom. Let $\mc{A}$ be the configuration over $I$ consisting of $u$, $w$, and their ancestors. Consider the extension $\mc{B}$ by adding a child $v$ of $w$ with $\nu_n(u,v) = \nu_{n-1}(\pi(u),w)$. Since $X_n$ consists of only $u$ and $v$, there are no other valuations at this level to specify. We have $\mc{A} \leqslant \mc{B}$. The extension axiom says that we can realize $\mc{B}$ over $\mc{A}$, and we obtain a child $v$ of $w$ satisfying
    \[ \nu_n(u,v) = \nu_{n-1}(\pi(u),w) \geq t.\]
    Thus $v \in B_t(u)$ and $\pi_n(v) = w$ as desired.
\end{proof}

\section{Analysis of the uncentered countable models}

Recall that $T^-$ is the theory in the language $\mc{L}^-$ without the symbols $C_n$. In this section we give an analysis of the countable models of $T^-$. In particular, $T^-$ is sufficiently homogeneous that after fixing the sort $I$ there is only one possible countable model. Recall that the sort $I$ is the domain of an Ehrenfeucht theory which has three possible countable models.

\begin{theorem}\label{thm:uncentered}
    Over each countable model $(I,<,t_0,t_1,\ldots)$ of the Ehrenfeucht theory there is a unique countable model of $T^-$ up to isomorphism. In particular, $T^-$ has exactly three countable models. Moreover:
    \begin{itemize}
        \item Every countable configuration over $I$ is a closed subconfiguration of a countable model of $T^-$.
        \item In any countable model of $T^-$, and given $h \in \mathbb{N}$, consider the reduct where we retain only the sorts $I$, $X_n$ for $n \leq h$, and $R_n$ for $n \leq h$, and we retain the order and constants $t_0,\ldots,t_h$ and the symbols on levels up to and including $h$. All such reducts are isomorphic and any two paths from the root to level $h$ are conjugate.
    \end{itemize}
\end{theorem}
\begin{proof}
     Fix the countable model $(I,<,t_0,t_1,\ldots)$. First we must show that there is a model of $T^-$ over $I$. In fact, we will show that every countable configuration
    over $I$ is a closed subconfiguration of a countable model
    of $T^-$ over $I$. \begingroup
    \color{blue}
    We first observe that the union
    $\mc{C}=\bigcup_i\mc{C}_i$ of an increasing chain
    \[
        \mc{C}_0\leqslant\mc{C}_1\leqslant\cdots
    \]
    of countable configurations over $I$ is a countable
    configuration in which each $\mc{C}_i$ is closed.
    Every finite subset of a fibre lies in some stage,
    so Corollary~\ref{cor:onewitness} gives $N_n$-graphic
    dimensions on the fibres of $\mc{C}$, and the growth
    inequality is inherited from the stages. By
    Definition~\ref{def:dim} and Fact~\ref{fact:scl}(4),
    each $V_u^{\mc{C}_i}$ is strong in $V_u^{\mc{C}}$:
    any finite set testing strength lies in a later stage.
    The same fact shows that blocks remain strong.
    The tree, valuation, and block-predicate axioms can
    also be checked in a stage.

    If $W$ is strong in a fibre and $B$ is a block, then
    $W\cap B$ is strong in $B$ by Definition~\ref{def:dim},
    hence closed in $B$ by Lemma~\ref{lem:equalcl}.
    When nonempty it is a block by Fact~\ref{fact:semi2}
    and the block restriction axioms. Thus pendingness
    is unchanged under strong inclusions. Moreover, for
    an edge already in $\mc{C}_i$, any carry-forward
    image of an old representative appearing in a later
    stage already belongs to $\mc{C}_i$, by closedness.
    Fact~\ref{fact:scl}(3) then shows that $X^+$ is
    unchanged. Consequently the deadline and carry-forward
    axioms hold in $\mc{C}$, and each $\mc{C}_i$ is closed.

    Now let $\mc{C}_0$ be any countable configuration over
    $I$. Construct $\mc{C}_i\leqslant\mc{C}_{i+1}$ so
    that every finite extension $\mc{A}\leqslant\mc{B}$
    over $I$ with $\mc{A}\leqslant\mc{C}_i$ has a closed
    embedding into $\mc{C}_{i+1}$ fixing $\mc{A}$.
    There are only countably many such requests up to
    isomorphism over $\mc{A}$, since the part outside
    $I$ is finite, each $\mc{B}_n$ is finite, and $I$
    is countable. Enumerate them as
    $(\mc{A}_j,\mc{B}_j)_{j\in\omega}$. Starting with
    $\mc{D}_0=\mc{C}_i$, successively apply
    Lemma~\ref{lem:configuration-amalgamation} to
    amalgamate $\mc{D}_j$ and $\mc{B}_j$ over
    $\mc{A}_j$, and set
    $\mc{C}_{i+1}=\bigcup_j\mc{D}_j$.
    Transitivity and the preceding union observation
    give the required closed embeddings.

    Let $\mc{M}=\bigcup_i\mc{C}_i$. This is a countable
    configuration with $\mc{C}_0\leqslant\mc{M}$.
    Every finite closed subconfiguration of $\mc{M}$
    lies in, and is closed in, some $\mc{C}_i$.
    Thus every finite closed extension over $I$ can
    be realized in $\mc{M}$.

    This gives all the axioms of
    Definition~\ref{def:extension-axioms}. Indeed, given
    $\mc{A}\leqslant\mc{B}$ of height $h$ and an
    isomorphism $f:\mc{A}'_{\leq h}\to\mc{A}_{\leq h}$
    with $\mc{A}'\leqslant\mc{M}$, transport
    $\mc{B}$ over $\mc{A}'$, replacing each valuation
    and deadline $s$ by $f^{-1}(s)$ and keeping all
    constants $t_i$ unchanged. Since the axioms through
    level $h$ involve only $t_0,\ldots,t_h$, which $f$
    fixes, this is a configuration over $I$ extending
    $\mc{A}'$ closedly. Its realization in $\mc{M}$
    gives the required extension of $f$.

    Finally, the extension axioms imply that $\pi_n$
    and $\rho_n$ are surjective with infinite fibres.
    Given $u\in X_n$, take the configuration consisting
    of $u$ and its ancestors, with no representatives.
    We can extend it by adding arbitrarily many children
    of $u$ with a common pairwise valuation, or by adding
    arbitrarily many representatives to $V_u$ with no
    blocks and pairwise disjoint auxiliary sets of size
    two. In the latter case,
    \[
        d_n(X)=2|X|,
        \qquad
        \delta_{d_n}(X)=|X|\geq g(|X|).
    \]
    Give all nonempty sets of these representatives
    a common deadline above $t_n$, and take all
    carry-forward maps to be empty. Both are finite
    closed extensions, so they can be realized in
    $\mc{M}$. Thus $\mc{M}$ is a model of $T^-$ with
    $\mc{C}_0\leqslant\mc{M}$. Taking $\mc{C}_0$ to
    consist of just the root and $I$ proves existence.
    \endgroup

    Now suppose that $\mc{M}$ and $\mc{N}$ are two countable models of $T^-$ over a fixed $(I,<,t_0,t_1,\ldots)$. We must show that $\mc{M} \cong \mc{N}$. \begingroup
    \color{blue}
    Every finite set of elements of $\mc{M}$ is contained
    in a finite closed configuration. Take its nodes,
    the nodes corresponding to its representatives, and
    their ancestors, including the root. Beginning at
    the root and proceeding in order of increasing level,
    take the strong closure of the selected representatives
    at each node, first adding all defined images of the
    representatives already selected at its parent.
    These closures are finite and strong by
    Lemma~\ref{lem:graphic-strong}(1) and
    Fact~\ref{fact:scl}(1). The observation
    about pendingness above and Fact~\ref{fact:scl}(3)
    show that the induced structure satisfies the
    deadline and carry-forward axioms. By construction
    it is closed, and no nodes above the greatest
    original level have been added.

    Now suppose that $f:\mc{A}\to\mc{A}'$ is an
    isomorphism between finite closed configurations
    in $\mc{M}$ and $\mc{N}$ fixing $I$ pointwise.
    Given $a\in\mc{M}$, choose a finite closed
    configuration $\mc{B}\leqslant\mc{M}$ containing
    $\mc{A}$ and $a$. Then $\mc{A}\leqslant\mc{B}$,
    and the extension axioms in $\mc{N}$ extend $f$
    to an isomorphism from $\mc{B}$ onto a finite
    closed configuration in $\mc{N}$. The same argument
    works in the other direction. Starting by matching
    the roots and fixing $I$, back-and-forth gives
    $\mc{M}\cong\mc{N}$. Since the Ehrenfeucht theory
    has exactly three countable models up to isomorphism,
    so does $T^-$.

    Finally, fix $h\in\mathbb{N}$ and let $\mc{M}$ and
    $\mc{N}$ have possibly different order sorts $I$
    and $J$. There is an order isomorphism
    $\alpha:I\to J$ taking $t_i^I$ to $t_i^J$ for
    $i\leq h$. Carry out the same back-and-forth using
    finite closed configurations of height at most $h$
    and matches whose restriction to $I$ is $\alpha$.
    The finite-closure construction above preserves
    this height bound. Transport an extension over $I$
    to one over $J$ by replacing each valuation and
    deadline $s$ by $\alpha(s)$, keeping all constants
    in $J$ unchanged, and apply the extension axioms
    in $\mc{N}$. This is valid since the axioms through
    level $h$ involve only $t_0,\ldots,t_h$.
    Use $\alpha^{-1}$ for the reverse step.

    Given paths $u_0,\ldots,u_h$ and $v_0,\ldots,v_h$,
    begin by mapping $u_i$ to $v_i$ and using $\alpha$
    on the order sort, with no representatives on
    either side. These are closed configurations,
    so the resulting isomorphism of the indicated
    reducts maps one path to the other. Taking
    $\mc{M}=\mc{N}$ gives the desired conjugacy.
\endgroup
\end{proof}

\begin{corollary}\label{cor:uncentered-complete}
    $T^-$ is consistent and complete.
\end{corollary}
\begin{proof}
    The previous theorem shows that there are three countable models of $T^-$, so that $T^-$ is consistent. Given any sentence $\varphi$, there is some $h$ such that $\varphi$ involves only the first $h$ constants, the sorts $X_n$ and $R_n$ for $n \leq h$, and the symbols on these levels. The moreover clause of the previous theorem says that the reducts of all three models to this language are isomorphic. Thus any two countable models of $T^-$ agree on $\varphi$, and by downwards Lowenheim-Skolem $T^-$ is complete. 
\end{proof}

\section{Centered models}

In this section we consider models of the full theory $T$, with the relations $C_n$ included. Recall that $C_n$ is a closed $t_n$-ball in $X_n$. Letting $C_{n,m} = (\pi_{n+1}\circ\cdots\circ\pi_m)[C_m]$ for $m \geq n$ (with $C_{n,n} = C_n$), we get from Lemma \ref{lem:projection-of-balls} that $C_{n,m}$ is a $t_m$-ball in $X_n$ and $C_{n,n} \supseteq C_{n,n+1} \supseteq \cdots$.

\begin{theorem}\label{thm:centered-complete}
    The theory $T$ is consistent and complete.
\end{theorem}
\begin{proof}
    Let $\mc{M}$ be a countable model of $T^-$ and choose a path $(u_i)$ through its tree. Let $C_n = B_{t_n}(u_n)$ with $C_0 = X_0$. For $n \geq 1$,
    \[ \pi(C_n) \subseteq B_{t_n}(u_{n-1}) \subseteq B_{t_{n-1}}(u_{n-1}) = C_{n-1}.\]
    We have expanded $\mc{M}$ to a model of $T$.

    Now suppose that $\mc{M}$ and $\mc{N}$ are two countable models of $T$. Fix $h$ for which we will show that their reducts to levels $\leq h$ are isomorphic. This is true by Theorem \ref{thm:uncentered} when we do not have the symbols $C_n$ in the language, but we will show that it is true even with the symbols $C_0,\ldots,C_h$.

    Fix $u_h \in C_h^{\mc{M}} \subseteq X_h^{\mc{M}}$ and $v_h \in C_h^{\mc{N}} \subseteq X_h^{\mc{N}}$. Let $(u_n)_{n \leq h}$ and $(v_n)_{n \leq h}$ be their ancestors, with $u_n \in C_n^{\mc{M}}$ and $v_n \in C_{n}^{\mc{N}}$ for each $n$. Each point in an ultrametric ball is a center of that ball, so
    \[ C_n^{\mc{M}} = B_{t_n}(u_n)\text{ and } C_n^{\mc{N}} = B_{t_n}(v_n).\]
    By Theorem \ref{thm:uncentered} there is an isomorphism between $\mc{M}$ and $\mc{N}$, or more specifically their reducts, taking $(u_n)_{n \leq h}$ to $(v_n)_{n \leq h}$. Since this isomorphism preserves the valuation and $t_0,\ldots,t_h$, it also maps $C_n^{\mc{M}}$ to $C_n^{\mc{N}}$.
\end{proof}

In the remainder of this section, we analyse the countable models of $T$, dividing into two cases depending on whether the order sort $I$ is the prime model or one of the two non-prime models of the Ehrenfeucht theory.

\subsection{Countable models over the standard order}

In this section we will analyse the countable models of $T$ for which the sort $I$ is the standard (prime) model of the Ehrenfeucht theory, that is, the constants $t_n$ are cofinal. The important behaviour here will be that if $u \in X_n$ satisfied $u \in \bigcap_{m \geq n} C_{n,m}$ then $u$ will be the only such element. We call $Z_n = \bigcap_{m \geq n} C_{n,m}$ the center at level $n$. In a model of $T$, we say that level $n$ is \emph{represented (by $u$)} if $\bigcap_{m \geq n} C_{n,m} \subseteq X_n$ is non-empty and so picks a unique element of $X_n$. Moreover, if level $n$ is represented by $u$ then level $n-1$ is represented by $\pi_n(u)$. In these models of $T$, the $C_n$ pick out a finite or infinite branch of the tree. We split into two cases depending on whether every level is represented, or whether some level is not represented.

\subsubsection{Subcase I: Every level is represented}

Suppose that for each $n$ there is $u_n \in \bigcap_{m \geq n} C_{n,m}$ in the center of $X_n$. We have that $u_0 \to u_1 \to u_2 \to \cdots$ is an infinite path in the tree.

Given $x \in V_{u_n}$, consider carrying $x$ forward by the partial maps $f_{u_n \mapsto u_{n+1}},f_{u_{n+1} \mapsto u_{n+2}},\ldots$. We say that $x$ \emph{survives} if it remains in the image of each of these maps. We put an equivalence relation $\sim$ on the surviving elements, setting $x \sim y$ if they have a common image at some later level. Let $\mathbb{E}$ be the set of equivalence classes. This $\mathbb{E}$, if non-empty, can be given the structure of a (finite or infinite) blueprint as follows. Recall that for $u \in X_n$ with child $v \in X_{n+1}$ and $A \subseteq V_u$, we define $A^+ = \text{scl}_{V_v}(f_{u \mapsto v}(A \cap \dom(f_{u \mapsto v})))$.

\begin{lemma}\label{lem:block-stabilization}
    Let $\mc{M}$ be a model of $T^-$ with $I$ standard, and let $(u_i)$ be a path in $\mc{M}$. Given a finite set $A_n \subseteq V_{u_n}$, and letting $A_{k+1} = A_k^+$ for $k \geq n$, either
    \begin{itemize}
        \item there is $k \geq n$ such that $A_k$ is empty, or
        \item there is some $k \geq n$ such that $A_k$ is a block and the maps $A_k \to A_{k+1} \to A_{k+2} \to \cdots$ are isomorphic mappings of blocks onto blocks.
    \end{itemize}
\end{lemma}
\begin{proof}
    Suppose that no $A_k$ is empty. If every $A_k$ was pending, then
    \[ t_k < \lambda_k(A_k) \leq \lambda_n(A_n)\]
    for each $k \geq n$. This would contradict the cofinality of the $t_k$ in $I$. Thus there is $k \geq n$ such that $A_k$ is resolved, and so it is contained in a block $B_k$. Then $A_{k+1} = A_k^+ = \text{scl}_{V_{u_{k+1}}}(f_{u_k \mapsto u_{k+1}}(A_k \cap \dom(f_{u_k \mapsto u_{k+1}})))$ is a principal ideal of the block $\text{scl}_{V_{u_{k+1}}}(f_{u_k \mapsto u_{k+1}}(B_k \cap \dom(f_{u_k \mapsto u_{k+1}})))$, and hence is itself a block.

    Starting with $A_{k+1}$, each $A_\ell$ is a block. $A_{\ell} \cap \dom f$ is carried isomorphically into $A_{\ell+1}$, which is also a block, and so $|A_{k+1}| \geq |A_{k+2}| \geq \cdots$. For sufficiently large $\ell$, $|A_\ell|$ reaches its limit, and the blocks $A_\ell,A_{\ell+1},A_{\ell+2},\cdots$ are carried onto each other isomorphically.
\end{proof}

We now give $\mathbb{E}$ the structure of a finite or infinite blueprint.

\begin{definition}\label{def:path-blueprint}
    The blueprint associated to a path $(u_i)$ in $\mc{M}$ is defined as follows. First, form the set $\mathbb{E}$ as above. Given a finite tuple $\bar{x} \in \mathbb{E}$, we can choose some level $n$ sufficiently large such that each entry of $\bar{x}$ has a representative at that level. Increasing $n$, we may assume that their representatives are contained in a block which is, after this point, carried forward isomorphically by the $f$. Thus if $x_i \neq x_j$ then their representatives at this level are distinct. 

    Given $x,y \in \mathbb{E}$, choose representatives $x,y \in V_{u_n}$ that are contained in a block $\Delta = (\mc{A},S,(\bar{a}_s)_{s \in S})$ (that is, $P(\Delta)(x,y,\bar{z})$). Let $a,b \in S$ be the lattice elements corresponding to $x$ and $y$. Put $x \leq y$ if and only if $a \leq b$ in $S$, and put $x \vee y = z$ if $z$ corresponds to some $c$ with $a \vee b = c$ in $S$. Thus $\mathbb{E}$ is a join semi-lattice. \begingroup
\color{blue}
To see that this is well-defined, suppose that we had made two
different choices of representatives and blocks, in each case
choosing a block which is carried forward isomorphically from
that point on. Carry both blocks forward to a common level at
which the two representatives of $x$ agree and the two
representatives of $y$ agree. The intersection of the two
blocks is a closed part of each, and the two blocks induce the
same blueprint on their intersection. In particular, they
agree on the ordering of $x$ and $y$ and on their join.
Moreover, all of the join semi-lattice axioms can be checked
inside a single block, since any finite set of elements of
$\mathbb{E}$ has representatives in a common block.

Let $S = \mathbb{E} \cup \{\ast\}$ where $\ast$ is a new least
element. Given $s \in \mathbb{E}$, choose a representative of
$s$ in a block which is carried forward isomorphically from
that point on. We claim that the elements of this block below
or equal to the representative of $s$ represent precisely the
elements of $\mathbb{E}$ below or equal to $s$. Indeed, given
$t \leq s$, we can carry forward this block to a level at which
we also have a block witnessing that $t \leq s$. Since the
intersection of the two blocks is downward closed in both
and contains the representative of $s$, it must also contain
the representative of $t$.

Thus $S_{\leq s}$ is finite and we obtain an admissible
blueprint $\Delta_s$ on $S_{\leq s}$ by restricting the
blueprint of the block to the principal ideal generated by
the representative of $s$. By the same argument as above,
this blueprint is independent of our choices up to an
isomorphism which is the identity on $S_{\leq s}$. Moreover,
whenever $t \leq s$, we have
\[
    \Delta_s|_t \cong \Delta_t
\]
via an isomorphism which is the identity on $S_{\leq t}$.

If $\mathbb{E}$ is finite and nonempty, then $S$ has a
greatest element $s$, and $\Delta_s$ is the desired finite
admissible blueprint. Otherwise, suppose that $\mathbb{E}$ is infinite. Enumerate
$\mathbb{E}$ as $x_0,x_1,\ldots$ and let
\[
    s_n = x_0 \vee \cdots \vee x_n.
\]
Then $s_0 \leq s_1 \leq \cdots$ and
$S = \bigcup_n S_{\leq s_n}$. By successively renaming
the elements of the underlying structures of the blueprints
$\Delta_{s_n}$, we may assume that
\[
    \Delta_{s_{n+1}}|_{s_n} = \Delta_{s_n}.
\]
Write
\[
    \Delta_{s_n} =
    (\mc{A}^n,S_{\leq s_n},(\bar{a}_t)_{t \leq s_n}).
\]
Since each principal ideal is finite, the heights of the
$s_n$ are unbounded. Hence the sizes of the $A^n$ are also
unbounded, as $|A^n| \geq ht(s_n)$. Thus the languages of
the structures $\mc{A}^n$ exhaust $\mc{L}_{\mc{K}}$, and
we obtain an $\mc{L}_{\mc{K}}$-structure $\mc{A}$ on
$A = \bigcup_n A^n$ by taking the union of these structures.
Let
\[
    \Delta = (\mc{A},S,(\bar{a}_t)_{t \in S}).
\]
For every $s \in S$, choosing $n$ sufficiently large that
$s \leq s_n$, we have
\[
    \Delta|_s = \Delta_{s_n}|_s,
\]
which is an admissible blueprint. Thus $\Delta$ is an
infinite blueprint, as desired.
\endgroup
\end{definition}

\begin{lemma}\label{lem:realize-blueprint}
    Every infinite blueprint, every admissible finite blueprint, and the empty blueprint can be obtained as $\mathbb{E}$ along a path of a model of $T^-$ with $I$ standard.
\end{lemma}
\begin{proof}
    \begingroup
\color{blue}
    Fix a countable model $\mc{M}$ of $T^-$ over the standard
    order $I$, and enumerate all of the representatives in
    $\mc{M}$ as $x_0,x_1,\ldots$. We will construct a path
    $(u_n)$ through $\mc{M}$ along which we obtain the desired
    blueprint.

    Suppose first that we are given an infinite blueprint
    $\Delta = (\mc{A},S,(\bar{a}_s)_{s \in S})$. Choose a
    sequence
    \[
        \ast = s_0 \leq s_1 \leq s_2 \leq \cdots
    \]
    such that $S = \bigcup_n S_{\leq s_n}$ and, whenever
    $s_n \neq \ast$, $\Delta|_{s_n} \in \mc{B}_n$.
    We can do this by enumerating the elements of $S$,
    taking successive joins, and repeating terms of the
    sequence as necessary since the $\mc{B}_n$ are increasing
    and have union $\mc{B}$. In the case of a finite admissible
    blueprint we do the same thing, eventually taking $s_n$
    to be the greatest element of $S$. In the case of the
    empty blueprint we take $s_n = \ast$ for all $n$.

    We will construct the path $(u_n)$ together with sets
    $B_n \subseteq V_{u_n}$ such that $B_n$ is a block
    satisfying $P_{\Delta|_{s_n}}$ if $s_n \neq \ast$, and
    $B_n = \emptyset$ otherwise. We identify the elements
    of $B_n$ with the elements of $S_{\leq s_n}
    \setminus \{\ast\}$. We will ensure that the carry-forward
    map from $B_n$ to $B_{n+1}$ is the inclusion under these
    identifications.

    Begin with $u_0$ the root and $B_0 = \emptyset$.
    Suppose that we have constructed $u_0,\ldots,u_n$ and
    $B_0,\ldots,B_n$. Let $Y$ consist of the images in
    $V_{u_n}$ of those $x_i$, $i \leq n$, which belong to
    some $V_{u_j}$ for $j \leq n$ and which have been
    successfully carried forward to $V_{u_n}$. Let
    \[
        W = \scl_{V_{u_n}}(B_n \cup Y).
    \]
    Let $\mc{C}$ be the finite closed configuration consisting
    of $u_0,\ldots,u_n$, the representatives in $W$ at
    $u_n$, and no other representatives.

    Extend $\mc{C}$ to a configuration $\mc{D}$ by adding
    a child $u_{n+1}$ of $u_n$, with
    $V_{u_{n+1}}^{\mc{D}} = B_{n+1}$ a copy of the prescribed
    block, equipped with the usual dimension function, or
    the empty set if $s_{n+1} = \ast$. Define the carry-forward
    map $f_{u_n \mapsto u_{n+1}}$ on $W$ to have domain
    precisely $B_n$, mapping $B_n$ into $B_{n+1}$ by the
    inclusion described above.

    To see that this is a configuration, observe that the
    intersection of any block in $W$ with $B_n$ is empty
    or a closed part of both blocks, and is carried forward
    isomorphically onto a block in $B_{n+1}$. Moreover, for
    any $X \subseteq W$, $X^+$ is either empty or contained
    in $B_{n+1}$, and so there are no deadline inequalities
    to check on the new edge.

    Since $\mc{C} \leqslant \mc{D}$, the extension axioms
    allow us to realize $\mc{D}$ as a closed configuration
    in $\mc{M}$ over $\mc{C}$. In particular, no element
    of $W \setminus B_n$ is carried forward to
    $V_{u_{n+1}}$ in $\mc{M}$. This completes the construction.

    By construction, every element of every $B_n$ survives,
    and distinct elements of $B_n$ remain distinct at all
    later levels. Conversely, suppose that $x_i \in V_{u_j}$
    survives. Taking $n \geq \max(i,j)$, the image of $x_i$
    in $V_{u_n}$ belongs to the set $Y$ considered at stage
    $n$. Since it survives, it must belong to $B_n$.
    Thus every element of $\mathbb{E}$ is represented by
    an element of some $B_n$.

    It follows that $\mathbb{E}$, with the blueprint
    structure defined above, is isomorphic to the prescribed
    blueprint.
\endgroup
\end{proof}

\begin{lemma}\label{lem:path-isomorphism}
    Let $\mc{M}$ and $\mc{N}$ be countable models of $T^-$ over the standard model $I$, with $(u_i)$ and $(v_i)$ paths in $\mc{M}$ and $\mc{N}$ respectively. Let $\mathbb{E}_{(u_i)}$ and $\mathbb{E}_{(v_i)}$ be the blueprints obtained along these paths. Any isomorphism $\mathbb{E}_{(u_i)} \to \mathbb{E}_{(v_i)}$ induces an isomorphism $\mc{M} \to \mc{N}$ mapping $u_i$ to $v_i$.
\end{lemma}
\begin{proof}
    \begingroup
\color{blue}
    Fix an isomorphism
    \[
        p : \mathbb{E}_{(u_i)} \to \mathbb{E}_{(v_i)}.
    \]
    We construct an isomorphism between $\mc{M}$ and $\mc{N}$
    by a back-and-forth argument, fixing $I$ pointwise.

    At each stage we will have an isomorphism
    $h : \mc{A} \to \mc{A}'$ between finite closed
    configurations $\mc{A} \leqslant \mc{M}$ and
    $\mc{A}' \leqslant \mc{N}$ of some height $n$,
    satisfying the following conditions:
    \begin{enumerate}
        \item $u_i \in \mc{A}$ and $h(u_i) = v_i$
        for all $i \leq n$.
        \item $V_{u_n}^{\mc{A}}$ and $V_{v_n}^{\mc{A}'}$
        are either both empty or both blocks which are
        carried forward isomorphically at every subsequent
        level along the respective paths.
        \item For every $x \in V_{u_n}^{\mc{A}}$,
        \[
            p([x]) = [h(x)].
        \]
    \end{enumerate}
    We begin by matching the roots, with no representatives
    on either side.

    Suppose that we have such an isomorphism and wish to
    include an element $a \in \mc{M}$. Choose $k > n$
    sufficiently large that $a$ belongs to a level below
    $k$. Extend $\mc{A}$ to a finite closed configuration
    $\mc{B}$ in $\mc{M}$ containing $a$ and
    $u_{n+1},\ldots,u_k$, by closing under parents,
    carry-forward maps, and strong closures as in the proof
    of Theorem~\ref{thm:uncentered}.

    We now further extend $\mc{B}$ along the path $(u_i)$.
    At each subsequent level we add $u_{i+1}$ and take
    \[
        V_{u_{i+1}}^{\mc{B}}
        = (V_{u_i}^{\mc{B}})^+.
    \]
    By Lemma~\ref{lem:block-stabilization}, at some level $m \geq k$,
    $V_{u_m}^{\mc{B}}$ is either empty or a block which
    is carried forward isomorphically at every subsequent
    level. We may increase $m$ further whenever necessary.
    Write $B = V_{u_m}^{\mc{B}}$.

    If $B$ is nonempty, the equivalence classes of its
    elements form a principal ideal in
    $\mathbb{E}_{(u_i)}$. Their images under $p$ form a
    principal ideal in $\mathbb{E}_{(v_i)}$. Thus, increasing
    $m$ if necessary, we can find a block
    $B' \subseteq V_{v_m}$ which is carried forward
    isomorphically at every subsequent level, together
    with an isomorphism of blocks $g : B \to B'$ satisfying
    \[
        [g(x)] = p([x])
    \]
    for every $x \in B$. Indeed, we can take representatives
    of all the elements of the image of this principal ideal
    in a common block which is carried forward isomorphically,
    and then restrict to the principal ideal generated by the
    representative of its greatest element. If $B$ is empty,
    take $B'$ and $g$ to be empty.

    For $n \leq i \leq m$, let $D_i$ be the image of
    $V_{u_n}^{\mc{A}}$ in $V_{u_i}$ under the successive
    carry-forward maps, and define $D_i'$ similarly using
    $V_{v_n}^{\mc{A}'}$. The isomorphism $h$ induces an
    isomorphism $h_i : D_i \to D_i'$ by carrying forward
    corresponding elements. By condition (3), for each
    $x \in D_m$ we have
    \[
        [g(x)] = p([x]) = [h_m(x)].
    \]
    Thus, increasing $m$ further and carrying $B$, $B'$,
    and $g$ forward if necessary, we may assume that
    $g$ extends $h_m$. Here we use the fact that there
    are only finitely many elements of $D_m$ and that
    equivalent representatives eventually have the same
    image.

    Let $\mc{C}$ be the subconfiguration of $\mc{B}$
    obtained from $\mc{A}$ by adding the nodes
    $u_{n+1},\ldots,u_m$, with
    \[
        V_{u_i}^{\mc{C}} =
        \begin{cases}
            D_i & \text{if } n < i < m,\\
            B & \text{if } i=m.
        \end{cases}
    \]
    Similarly, let $\mc{C}'$ be the subconfiguration of
    $\mc{N}$ obtained from $\mc{A}'$ by adding
    $v_{n+1},\ldots,v_m$, with
    \[
        V_{v_i}^{\mc{C}'} =
        \begin{cases}
            D_i' & \text{if } n < i < m,\\
            B' & \text{if } i=m.
        \end{cases}
    \]
    Since each of the newly added fibres is either empty
    or a block, and since we have included all the required
    images under the carry-forward maps, we have
    $\mc{C} \leqslant \mc{B}$ and
    $\mc{C}' \leqslant \mc{N}$.

    We can extend $h$ to an isomorphism
    $\mc{C} \to \mc{C}'$ by mapping $u_i$ to $v_i$,
    using $h_i$ on $D_i$ for $n < i < m$, and using
    $g$ on $B$. Indeed, the carry-forward maps are preserved
    by construction, the dimension functions on blocks are
    determined by their semi-lattice structures, and there
    are no pending sets in the newly added fibres. Moreover,
    at each newly added level there is only one node, so
    there are no further valuations to check.

    Applying the extension axioms to
    $\mc{C} \leqslant \mc{B}$, we obtain a finite closed
    configuration $\mc{B}' \leqslant \mc{N}$ and an
    isomorphism $\mc{B} \to \mc{B}'$ extending the
    isomorphism between $\mc{C}$ and $\mc{C}'$. By our
    choice of $B$, $B'$, and $g$, this isomorphism satisfies
    conditions (1)--(3) with $m$ in place of $n$.

    The same argument, using $p^{-1}$, allows us to
    include any element of $\mc{N}$. Alternating the two
    directions, we obtain an isomorphism
    $H : \mc{M} \to \mc{N}$ mapping each $u_i$ to $v_i$.

    Finally, suppose that $x$ is a surviving representative
    along $(u_i)$. At some stage $x$ belongs to the domain
    of our finite isomorphism. Since the configuration at
    that stage is closed, it contains the image $y$ of $x$
    at its greatest level. By condition (3),
    \[
        [H(x)] = [H(y)] = p([y]) = p([x]).
    \]
    Thus $H$ induces the prescribed isomorphism $p$, as
    desired.
\endgroup
\end{proof}

\begin{proposition}\label{prop:standard-represented}
    A countable model of $T$ with $I$ the standard order and all levels represented is determined up to isomorphism by the induced structure on $\mathbb{E}$. In particular, up to isomorphism these models consist of the countably many models where $\mathbb{E}$ is finite or empty and those where $\mathbb{E}$ is the blueprint of a structure in $\mc{K}$.
\end{proposition}
\begin{proof}
    \begingroup
\color{blue}
    Let $\mc{M}$ and $\mc{N}$ be countable models of $T$
    over the standard order $I$ with every level represented.
    Let $(u_n)$ and $(v_n)$ be the paths given by the unique
    elements of the centers at each level in $\mc{M}$ and
    $\mc{N}$ respectively.

    Any isomorphism between $\mc{M}$ and $\mc{N}$ must
    preserve the sets $C_{n,m}$ and hence the centers $Z_n$.
    Thus it must map $u_n$ to $v_n$ for every $n$. Since it
    preserves the carry-forward maps, it preserves survival
    and the equivalence relation on surviving representatives.
    Moreover, since it preserves the block predicates, it
    induces an isomorphism between the blueprints
    $\mathbb{E}_{(u_n)}$ and $\mathbb{E}_{(v_n)}$.

    Conversely, suppose that the two blueprints are
    isomorphic. By Lemma~\ref{lem:path-isomorphism}, there
    is an isomorphism between the $\mc{L}^-$-reducts of
    $\mc{M}$ and $\mc{N}$ mapping $u_n$ to $v_n$ for every
    $n$. Since
    \[
        C_n^{\mc{M}} = B_{t_n}(u_n)
        \qquad\text{and}\qquad
        C_n^{\mc{N}} = B_{t_n}(v_n),
    \]
    this isomorphism also preserves the predicates $C_n$,
    and so is an isomorphism of $\mc{L}$-structures.

    Moreover, every infinite blueprint, every admissible
    finite blueprint, and the empty blueprint arise in this
    way. Indeed, by Lemma~\ref{lem:realize-blueprint}, we
    can obtain the desired blueprint along a path $(u_n)$
    in a countable model $\mc{M}$ of $T^-$ over the standard
    order $I$. Expand $\mc{M}$ to a model of $T$ by setting
    \[
        C_n = B_{t_n}(u_n).
    \]
    As in the proof of Theorem~\ref{thm:centered-complete},
    this gives a model of $T$. For every $m \geq n$, the
    element $u_m$ belongs to $C_m$ and projects to $u_n$,
    so $u_n \in C_{n,m}$. Thus $u_n \in Z_n$ for every $n$,
    and hence every level is represented and $(u_n)$ is
    precisely the path determined by the centers.

    There are only countably many admissible finite
    blueprints up to isomorphism, since
    $\mc{B} = \bigcup_n \mc{B}_n$ and each $\mc{B}_n$
    contains only finitely many isomorphism types.

    Finally, by Proposition~\ref{prop:blueprint-correspondence},
    the underlying $\mc{L}_{\mc{K}}$-structure of every
    infinite blueprint belongs to $\mc{K}$, every structure
    in $\mc{K}$ is the underlying structure of an infinite
    blueprint, and two infinite blueprints are isomorphic
    if and only if their underlying structures are
    isomorphic. This gives the desired classification.
\endgroup
\end{proof}

\subsubsection{Subcase II: Some level is not represented}

We begin with some general remarks which hold in both the case where $I$ is standard and the case where it is non-standard. Let $J \subseteq I$ be the standard part defined by $J = \{ i \in I : i < t_n \text{ for some $n$}\}$. Given $u \in X_{\textcolor{blue}{n}} - Z_n$, choose $m$ such that $u \notin C_{n,m}$. For any $v,v' \in C_{n,m}$, let $r(u) = \nu_n(u,v) = \nu_n(u,v') < t_m$. Moreover, for $m' \geq m$ and $v'' \in C_{n,m'}$, $\nu_n(u,v'') = r(u)$. Choosing the original $m$ large enough we can get
\[ u \in C_{n,k} \Longleftrightarrow r(u) \geq t_k\]
for $k \geq n$. So the value $r(u) \in J \subseteq I$ determines the membership of $u$ in each $C_{n,m}$. Moreover, $r(u)$ is independent of the choice of $m$ as long as $m$ is chosen sufficiently large.

Suppose that we are given $\mc{M}$ and $\mc{N}$ models of $T$ over the same order $I$. To show that $\mc{M}$ and $\mc{N}$ are isomorphic it suffices to show that they are isomorphic as $\mc{L}^-$ structures via an isomorphism preserving the centers $Z_n$ and also preserving $r$ on $X_n - Z_n$. We use a back-and-forth argument identifying larger and larger finite configurations closed in $\mc{M}$ and $\mc{N}$. In what follows, we write $X_n$, $C_{n,m}$, $Z_n$, $r$, etc., for the objects associated with $\mc{M}$ and $X_n'$, $C_{n,m}'$, $Z_n'$, $r'$, etc., for those associated with $\mc{N}$.

At a step of the back-and-forth argument, we will have an isomorphism of finite closed configurations $\mc{A} \leqslant \mc{M}$ and $\mc{A}' \leqslant \mc{N}$ fixing $I$ pointwise, such that for every corresponding pair $u \in X_n$ and $u' \in X_n'$
\[ u \in Z_n \Longleftrightarrow u' \in Z_n' \text{ and, if $u \notin Z_n$, } r(u) = r'(u').\]
We will call such an identification a correspondence. The following two lemmas show that we can extend by adding a new element $x \in V_u$ where $u$ is already in the configuration $\mc{A}$, and a new element $v \in X_n - Z_n$ whose parent is already in the configuration $\mc{A}$ (and of course we can also add elements in $\mc{A}'$ in the same way).

\begin{lemma}\label{lem:extend-fiber}
    Suppose that we have a correspondence between finite closed configurations $\mc{A}$ and $\mc{A}'$ of $\mc{M}$ and $\mc{N}$ respectively, both models of $T$ over the same order $I$. Suppose that $u \in X_n$ and $u \in \mc{A}$, and that $x \in V_u$ is a new element with $x \notin \mc{A}$. Then there is a finite configuration $\mc{B} \ni x$ with $\mc{A} \leqslant \mc{B} \leqslant \mc{M}$, and a finite configuration $\mc{B}'$ and an element $x' \in \mc{B}'$ with $\mc{A}' \leqslant \mc{B}' \leqslant \mc{N}$, and a correspondence between $\mc{B}$ and $\mc{B}'$ extending that between $\mc{A}$ and $\mc{A}'$.
\end{lemma}
\begin{proof}
    \begingroup
\color{blue}
    Let $h : \mc{A} \to \mc{A}'$ be the isomorphism given by
    the correspondence. We extend $\mc{A}$ to a finite closed
    configuration $\mc{B}$ containing $x$ without adding any
    new nodes to the tree.

    First, set
    \[
        V_u^{\mc{B}} =
        \scl_{V_u}(V_u^{\mc{A}} \cup \{x\}).
    \]
    Then, working successively up the levels of the tree,
    for each node $w \in \mc{A}$ which is a proper descendant
    of $u$, with parent $v$, set
    \[
        V_w^{\mc{B}} =
        \scl_{V_w}\bigl(V_w^{\mc{A}} \cup
        f_{v \mapsto w}(V_v^{\mc{B}} \cap
        \dom f_{v \mapsto w})\bigr).
    \]
    For all other nodes $w$ leave
    $V_w^{\mc{B}} = V_w^{\mc{A}}$.

    Since strong closures of finite sets are finite and
    $\mc{A}$ contains only finitely many nodes, $\mc{B}$
    is finite. By construction, each $V_w^{\mc{B}}$ is
    strong in $V_w$, and we have included all the required
    images under the carry-forward maps. Thus
    \[
        \mc{A} \leqslant \mc{B} \leqslant \mc{M}.
    \]

    By the extension axioms applied to
    $\mc{A} \leqslant \mc{B}$, there is a finite closed
    configuration $\mc{B}' \leqslant \mc{N}$ with
    $\mc{A}' \leqslant \mc{B}'$ and an isomorphism
    $g : \mc{B} \to \mc{B}'$ extending $h$. Let $x'=g(x)$.

    Since we have added no new nodes to the tree, every
    node of $\mc{B}$ already belongs to $\mc{A}$. Thus
    $g$ preserves membership in the centers and the values
    of $r$ wherever defined, and so gives the desired
    correspondence.
\endgroup
\end{proof}

\begin{lemma}\label{lem:extend-noncentral-node}
    Suppose that we have a correspondence between finite closed configurations $\mc{A}$ and $\mc{A}'$ of $\mc{M}$ and $\mc{N}$ respectively, both models of $T$ over the same order $I$. Suppose that $u \in X_n - Z_n$ is a new element with $u \notin \mc{A}$ but $\pi_n(u) \in \mc{A}$. Then there is a finite configuration $\mc{B} \ni u$ with $\mc{A} \leqslant \mc{B} \leqslant \mc{M}$, and a finite configuration $\mc{B}'$ and an element $u' \in \mc{B}'$ with $u' \in X_n' - Z_n'$ and $\mc{A}' \leqslant \mc{B}' \leqslant \mc{N}$, and a correspondence between $\mc{B}$ and $\mc{B}'$ extending that between $\mc{A}$ and $\mc{A}'$.
\end{lemma}
\begin{proof}
    Let $h : \mc{A} \to \mc{A}'$ be the isomorphism given by the correspondence. For $z \in \mc{A}$, write $z' = h(z)$. Let $v = \pi_n(u)$. First, extend $\mc{A}$ to a finite closed configuration $\mc{B} \leqslant \mc{M}$ by adding $u$ and setting
    \[ V_u^{\mc{B}} = \scs_{V_u}\bigl(f(V_v^{\mc{A}} \cap \dom f)\bigr),
        \qquad f=f_{v \mapsto u}.\]
    The extension axioms give a copy $\mc{B}'$ of $\mc{B}$ over $\mc{A}'$ with $u$ corresponding to $u'$, a child of $v'$. But we must in addition ensure that $u' \notin Z_n'$ and that $r'(u') = r(u)$.

    We consider two cases depending on whether $Z_n$ is or is not empty in $\mc{A}$. First suppose that it is non-empty, and fix $w \in Z_n \cap \mc{A}$. This is the easy case. Applying the extension axioms, we get a copy $\mc{B}'$ of $\mc{B}$ over $\mc{A}'$ with $u$ corresponding to $u'$, a child of $v'$, and since $w' \in Z_n'$,
    \[ \nu_n(u',w') = \nu_n(u,w) = r(u) \in J.\]
    Thus $u' \notin Z_n'$ and $r'(u') = \nu_n(u',w') = r(u)$.

    Now suppose that $Z_n$ has no elements in $\mc{A}$. Choose $m \geq n$ sufficiently large that $t_m > r(u)$, $t_m > r(z)$ for all $z \in X_n^{\mc{A}}$, and $t_m > r(v)$ if $v = \pi_n(u) \notin Z_{n-1}$. There are only finitely many such conditions, and $r$ takes only values in $J \subseteq I$, and so some such $m$ exists. Choose $w' \in C_{n,m}'$ (noting that $w'$ is not in $\mc{A}'$, as either $w' \in Z_n'$ or $r'(w') \geq t_m$). To ensure that $r'(u') = r(u)$, we will instead obtain
    \[ \nu_n(u',w') = r(u).\]

    We will begin by extending $\mc{A}'$ to a finite closed configuration $\mc{D}'$ containing $w'$. To form $\mc{D}'$, we add $w'$ and its ancestors to $\mc{A}'$, and then on $V_{w'}$ and the $V$'s corresponding to the newly added ancestors of $w'$ we close under the carry-forward maps $f$ and strong closures. No new elements are added to the $V$'s corresponding to elements already in $\mc{A}'$. This yields $\mc{A}' \leqslant \mc{D}' \leqslant \mc{N}$.

    We now extend $\mc{D}'$ to an abstract configuration $\mc{E}'$ which we can realise in $\mc{N}$ by the extension axioms. We form $\mc{E}'$ by adding to $\mc{D}'$ a new child $u'$ of $v'$ and copying to $V_{u'}$ the fibre $V_u^{\mc{B}}$ (including the corresponding structure and maps). We must set the valuation of $u'$ with the elements of $X_n' \cap \mc{A}'$ and with $w'$. We copy the former from $\mc{B}$ and use $r(u)$ for the latter, setting for $z' \in X_n' \cap \mc{A}'$
    \[ \nu_n(u',z') = \nu_n(u,z) \text{ and } \nu_n(u',w') = r(u).\]

    Choose $w \in C_{n,m}$, noting that $w$ does not belong to $\mc{A}$. For each $z \in X_n \cap \mc{A}$, we have
    \[ \nu_n(w',z') = r'(z') = r(z) = \nu_n(w,z).\]
    Since $\nu_n(u,w) = r(u)$, the valuations on $u$, $w$, and $X_n \cap \mc{A}$ are the same as on $u'$, $w'$, and $X_n' \cap \mc{A}'$. Thus the valuation on $\mc{E}'$ satisfies the valuation axioms including the ultrametric inequalities. We must also check the valuation axiom involving parents, namely that
    \[ \nu_n(u',w') = r(u) \leq \nu_{n-1}(v',\pi_n(w')),\]
    where the first equality is by definition. We have two cases. If $v' \in Z_{n-1}'$, then both $v'$ and $\pi_n(w')$ are in $C'_{n-1,m}$, and so
    \[ \nu_{n-1}(v',\pi_n(w')) \geq t_m > r(u).\]
    If $v' \notin Z_{n-1}'$, then by our choice of $m$ we have $t_m > r(v)$. Since $\pi_n(w')$ is in $C'_{n-1,m}$ and $\pi_n(w)$ is in $C_{n-1,m}$,
    \[ \nu_{n-1}(v',\pi_n(w')) = r'(v') = r(v) = \nu_{n-1}(v,\pi_n(w)) \geq \nu_n(u,w) = r(u).\]
    Thus we have verified that $\mc{E}'$ is a finite configuration with $\mc{D}' \leqslant \mc{E}'$.

    By the extension axiom, we can find a closed copy of $\mc{E}'$ in $\mc{N}$ over $\mc{D}'$. There is an embedding of $\mc{B}$ into this, and we restrict to the image $\mc{B}'$ of $\mc{B}$, which is still closed. We have $\nu_n(u',w') = r(u) < t_m$ so that $u' \notin C_{n,m}'$ and $r'(u') = r(u)$. Thus we have obtained the desired correspondence between $\mc{B}$ and $\mc{B}'$.
\end{proof}

All of this was true for any order $I$. Restricting to the case where $I$ is standard, we will prove the following proposition.

\begin{proposition}\label{prop:standard-unrepresented}
    Any two countable models of $T$ with $I$ the standard order and level $k$ the first level not represented are isomorphic.
\end{proposition}
\begin{proof}
    Let $\mc{M}$ and $\mc{N}$ be two such models. We can identify the two orders $I^{\mc{M}}$ and $I^{\mc{N}}$ by an isomorphism and write $I$ for this order. We keep the same notation as above. For each $n < k$, we match the unique element of $Z_n$ with the unique element of $Z_n'$; this includes matching the root nodes of the tree. This gives a correspondence between finite closed configurations in $\mc{M}$ and $\mc{N}$. Then, using Lemmas \ref{lem:extend-fiber} and \ref{lem:extend-noncentral-node}, we can repeatedly extend to add all of the elements of the sorts $X_n$ and $X_n'$ (first adding their ancestors) and of the $V_u$ and $V_{u'}'$ (first adding $u$ or $u'$). Since our correspondence already includes all the elements of the centers, these two Lemmas suffice to add all of the elements to this correspondence. We obtain an $\mc{L}^-$ isomorphism between $\mc{M}$ and $\mc{N}$ which preserves the centers and $r$, and hence by the previous discussion preserves $C_n = C_{n,n}$ for every $n$. Thus we have an $\mc{L}$-isomorphism. 
\end{proof}

\subsection{Countable models over non-standard orders}

In this section we will analyse the remaining countable models of $T$, which are those for which the sort $I$ is not prime model of the Ehrenfeucht theory (the constants $t_n$ are not cofinal). In such a model, recall that we write $J = \{ i \in I : i < t_n \text{ for some $n$}\}$ for the standard part of $I$. The new behaviour is as follows. Fix $t \in I - J$ a non-standard element. Suppose that $u \in Z_n = \bigcap_{m \geq n} C_{n,m}$, and let $v$ be such that $\nu_n(u,v) \geq t$. Then we also have $v \in \bigcap_{m \geq n} C_{n,m}$. In fact, for $u \in Z_n$ and $v \in X_n$, we have
\[ v \in Z_n \Longleftrightarrow \nu_n(u,v) \in (I - J) \cup \{\infty\}.\]
The extension axioms will imply that (for $n > 0$) once a center $Z_n$ is non-empty, it will contain many elements, and in fact so many (and so homogeneous) that nothing special is picked out. Recall that we say that level $n$ is represented if $Z_n \neq \varnothing$. In addition to Lemmas \ref{lem:extend-fiber} and \ref{lem:extend-noncentral-node}, recalling that they hold both when $I$ is standard and non-standard, we will also use the following extension lemma. The context is as before, where $\mc{M}$ and $\mc{N}$ are models of $T$, but now we assume that $I$ is non-standard.

\begin{lemma}\label{lem:extend-central-node}
    Suppose that we have a correspondence between finite closed configurations $\mc{A}$ and $\mc{A}'$ of $\mc{M}$ and $\mc{N}$ respectively, both models of $T$ over the same non-standard order $I$. Suppose that the same levels are represented in both models. Suppose that $u \in Z_n$ is a new element with $u \notin \mc{A}$ but $\pi_n(u) \in \mc{A}$. Then there is a finite configuration $\mc{B} \ni u$ with $\mc{A} \leqslant \mc{B} \leqslant \mc{M}$, and a finite configuration $\mc{B}'$ and an element $u' \in \mc{B}'$ with $u' \in Z_n'$ and $\mc{A}' \leqslant \mc{B}' \leqslant \mc{N}$, and a correspondence between $\mc{B}$ and $\mc{B}'$ extending that between $\mc{A}$ and $\mc{A}'$.
\end{lemma}
\begin{proof}
        Let $h : \mc{A} \to \mc{A}'$ be the isomorphism given by the correspondence. For $z \in \mc{A}$, write $z' = h(z)$. Let $v = \pi_n(u)$. First, extend $\mc{A}$ to a finite closed configuration $\mc{B} \leqslant \mc{M}$ by adding $u$ and setting
    \[ V_u^{\mc{B}} = \scs_{V_u}\bigl(f(V_v^{\mc{A}} \cap \dom f)\bigr),
        \qquad f=f_{v \mapsto u}.\]
    As before, the easier case is when there is already $w \in Z_n \cap \mc{A}$ as we can apply the extension axioms directly to obtain a correspondence between $\mc{B}$ and a finite closed configuration $\mc{B}'$ with $\mc{A}' \leqslant \mc{B}' \leqslant \mc{N}$. Since $u$ and $w$ are distinct elements of $Z_n$,
    \[ \nu_n(u',w') = \nu_n(u,w) \in I - J.\]
    Since $w' \in Z_n'$, $u' \in Z_n'$ and we are done.

    Now suppose that there are no elements of $Z_n$ in $\mc{A}$. Since $u \in Z_n$, and the same levels are represented in both models, $Z_n'$ is non-empty in $\mc{N}$ and we can choose $w' \in Z_n'$. Note that $w' \notin \mc{A}'$. Since $u \in Z_n$, $v = \pi_n(u) \in Z_{n-1}$, and so $v' \in Z_{n-1}'$. Similarly $\pi_n(w') \in Z_{n-1}'$. We can choose $t \in I - J$ such that
    \[ t \leq \nu_{n-1}(v',\pi_n(w')).\]
    If $v' = \pi_n(w')$, then the right-hand side is $\infty$ and we can choose any $t \in I - J$. Otherwise, we can choose $t = \nu_{n-1}(v',\pi_n(w'))$.

    To obtain $u' \in Z_n'$ we will ensure that $\nu_n(u',w') = t$. As in Lemma \ref{lem:extend-noncentral-node}, we first extend $\mc{A}'$ to a finite closed configuration $\mc{D}'$ containing $w'$ and its ancestors, and over this we use the extension axioms to find a new configuration $\mc{E}'$ containing $\mc{B}'$ of $\mc{B}$ over $\mc{A}'$ with $u$ corresponding to an element $u'$ with $\nu_n(u',w') = t$ and, for $z' \in X_n' \cap \mc{A}'$ (whence $z' \notin Z_n'$),
    \[ \nu_n(u',z') = \nu_n(u,z) = r(z) = r'(z') = \nu_n(w',z') < t.\]
    The valuation axioms are satisfied, including by choice of $t$ the fact that $\nu_n(u',w') = t \leq \nu_{n-1}(v',\pi_n(w'))$. We take $\mc{B}'$ to be the image of $\mc{B}$ in this configuration. Since $\nu_n(u',w') = t \in I - J$ and $w' \in Z_n'$, $u' \in Z_n'$.
\end{proof}

\begin{proposition}\label{prop:nonstandard-orders}
    Let $\mc{M}$ and $\mc{N}$ be countable models of $T$. Suppose that $I^{\mc{M}}$ and $I^{\mc{N}}$ are isomorphic non-standard orders, and that each level $n$ is represented in $\mc{M}$ if and only if it is represented in $\mc{N}$. Then $\mc{M} \cong \mc{N}$.
\end{proposition}
\begin{proof}
    Let $\mc{M}$ and $\mc{N}$ be two such models. We can identify the two orders $I^{\mc{M}}$ and $I^{\mc{N}}$ by an isomorphism and write $I$ for this order. We keep the same notation as above, noting that for $u \in X_n - Z_n$, $r(u) \in J \subsetneq I$. Begin by matching the roots of $\mc{M}$ and $\mc{N}$; this yields a correspondence between finite closed configurations. Then, using Lemmas \ref{lem:extend-fiber}, \ref{lem:extend-noncentral-node}, and \ref{lem:extend-central-node} we can repeatedly extend to add all of the elements of the sorts $X_n$ and $X_n'$ (first adding their ancestors) and then adding elements of the $V_u$ and $V_{u'}'$. These three lemmas suffice to add all of the elements to this correspondence. We obtain an $\mc{L}^-$ isomorphism between $\mc{M}$ and $\mc{N}$ which preserves the centers and $r$, and hence by the previous discussion preserves $C_n = C_{n,n}$ for every $n$. Thus we have an $\mc{L}$-isomorphism. 
\end{proof}

\section{Putting it all together}\label{sec:final}

We have shown that the countable models of $T$ fall into one of the following four categories:
\begin{enumerate}
    \item the order is non-standard;
    \item the order is standard, but some level is not represented;
    \item the order is standard, every level is represented, but following the corresponding path the quotient blueprint is either finite or empty;
    \item  the order is standard, every level is represented, and following the corresponding path we obtain a model in the class $\mc{K}$.
\end{enumerate}
We showed that (1), (2), and (3) consist of only countably many isomorphism types in Propositions \ref{prop:nonstandard-orders}, \ref{prop:standard-unrepresented}, and \ref{prop:standard-represented} respectively. In the remaining case, we obtain a model in $\mc{K}$ as in Proposition \ref{prop:standard-represented}.

Since there are countably many isomorphism classes in cases (1), (2), and (3), the set of such models of $T$ is Borel. Finally, we check that the correspondence between models of $T$ in case (4) and structures in $\mc{K}$ is Borel. Given a structure in $\mc{K}$, we can produce the corresponding model of $T$ following the construction in Lemma \ref{lem:realize-blueprint}. This construction is Borel. Conversely, give a model of $T$ which is in case (4), we can produce the corresponding structure in $\mc{K}$. First, we find the infinite path; this can be found by asking about the realizations of non-principal types. Along this path, we compute an infinite blueprint as in Definition \ref{def:path-blueprint}. Finally from this infinite blueprint we can reconstruct a structure in $\mc{K}$ following Proposition \ref{prop:blueprint-correspondence}. All of this is Borel. These two constructions are inverses of each other (up to isomorphism).

\appendix
\begingroup
\color{blue}
\section{Proofs for dimensions and strong subsets}\label{app:strong-proofs}

\begin{proof}[Proof of Fact~\ref{fact:scl}]
We use the intersection argument of
\cite[Lemmas~2.11--2.12]{Kirby2009}, with strict inequalities
whenever a finite set is reduced.

For (1), let $(W_i)_{i\in I}$ be strong subsets of $V$, and let
$C=\bigcap_{i\in I}W_i$. If $I=\emptyset$, then $C=V$, which is
strong. Otherwise, fix a finite $Y\subseteq V$ with
$Y\setminus C\neq\emptyset$. Since $Y$ is finite, there are
$i_1,\ldots,i_r\in I$ such that
\[
Y\cap C=Y\cap W_{i_1}\cap\cdots\cap W_{i_r}.
\]
Set $Y_0=Y$ and $Y_j=Y_{j-1}\cap W_{i_j}$ for $1\leq j\leq r$.
The strongness of $W_{i_j}$ gives
$\delta(Y_{j-1})\geq\delta(Y_j)$, with strict inequality whenever
$Y_{j-1}\neq Y_j$. At least one such inequality is strict, so
$\delta(Y)>\delta(Y\cap C)$. Thus $C\leq_{st}V$.
The family defining $\scl_V(X)$ contains $V$, so this proves (1).

For (2), if $\emptyset\leq_{st}V$, then $\emptyset$ belongs to the
family defining $\scl_V(\emptyset)$. Monotonicity follows because
every strong set containing $Y$ also contains $X$ when $X\subseteq Y$.

For (3), first observe that strength restricts to intermediate
ambient sets. It is also transitive: if $A\leq_{st}B\leq_{st}V$,
then for every finite $Y\subseteq V$,
\[
\delta(Y)\geq\delta(Y\cap B)\geq\delta(Y\cap A),
\]
with at least one strict inequality when $Y\setminus A\neq\emptyset$.
Now put $C=\scl_V(X)$ and $D=\scl_W(X)$. Since $W$ is strong and
contains $X$, we have $C\subseteq W$. Restriction gives
$C\leq_{st}W$, and transitivity gives $D\leq_{st}V$.
The defining minimality of the two closures gives
$D\subseteq C\subseteq D$.
\end{proof}

The extra hypothesis in Fact~\ref{fact:scl}(2) is necessary. For
$V=\{v\}$ and $d(Y)=|Y|$ on the subsets of $V$, we have
$\delta(Y)=0$ for every $Y\subseteq V$. Thus $\emptyset$ is not
strong and $\scl_V(\emptyset)=V$, even though $d$ is submodular
and $d(\emptyset)=0$.

\begin{proof}[Proof of Fact~\ref{fact:scl-minimum}]
Put $C=\scl_V(X)$. We use the minimization argument in
\cite[proof of Lemma~3.12]{Evans2013} inside the finite set $C$.
Choose $A$ with $X\subseteq A\subseteq C$ minimizing $\delta(A)$,
and maximal under inclusion among such minimizers.
Then $\delta(Z)>\delta(A)$ whenever $A\subsetneq Z\subseteq C$.
Since $d$ is submodular and cardinality is modular, $\delta$ is
submodular. Thus, for any $B\subseteq C$ with
$B\setminus A\neq\emptyset$,
\[
\delta(B)-\delta(B\cap A)
\geq \delta(A\cup B)-\delta(A)>0.
\]
Consequently $A\leq_{st}C$. By the transitivity proved above,
$A\leq_{st}V$. Since $X\subseteq A$, the minimality of $C$ gives
$C\subseteq A$, so $A=C$. In particular,
\[
\delta(C)=\min\{\delta(A):X\subseteq A\subseteq C\}.
\]
Now let $Y$ be any finite set with $X\subseteq Y\subseteq V$.
If $Y\subseteq C$, then $\delta(Y)\geq\delta(C)$.
Otherwise, since $C\leq_{st}V$,
\[
\delta(Y)>\delta(Y\cap C)\geq\delta(C).
\]
This proves the minimum formula and shows that every finite
superset of $X$ attaining the minimum is contained in $C$.
\end{proof}

\begin{proof}[Proof of Fact~\ref{fact:finite-strong}]
The forward implication follows by applying
Definition~\ref{def:dim} to a finite $Y$ properly containing $W$.
For the converse, use the submodularity calculation from
\cite[proof of Lemma~3.10(1)]{Evans2013}.
Suppose the stated strict inequality holds for all finite proper
supersets of $W$, and let $Y\subseteq X$ be finite with
$Y\setminus W\neq\emptyset$. Then $Y\cup W$ is a finite proper
superset of $W$. Submodularity of $\delta$ gives
\[
\delta(Y)+\delta(W)
\geq\delta(Y\cup W)+\delta(Y\cap W)
>\delta(W)+\delta(Y\cap W).
\]
Subtracting $\delta(W)$ proves
$\delta(Y)>\delta(Y\cap W)$, as required.
\end{proof}

\endgroup

\section{Model-theoretic tameness}

Recall from the introduction that Vaught's conjecture is known to hold for $\omega$-stable theories \cite{SHM1984} and superstable theories of finite rank \cite{Buechler2008}. Thus a natural question is how close our construction could get to various tame classes in model theory. The use of the Ehrenfeucht model in the construction automatically adds the strict order property to the resulting theory $T$, which rules out stability (and simplicity). We observe here that the situation is much worse than that and, in fact, the construction automatically adds most notions of combinatorial complexity in model theory, regardless of the initial infinitary sentence. We will measure this using Bailetti's \cite{Bailetti2025} higher order stratification of \emph{positive maximality}, which is a variation of Shelah's notion of straight maximality \cite{Sh702}. The following definition is not exactly the same as that given by Bailetti, but it is equivalent by Proposition 6.3 and Definition 6.6 of \cite{Bailetti2025}. 

Let $T$ be a complete theory with a sufficiently saturated monster model $\mathbb{M}$. 

\begin{definition}
For $k\geq 2$, a formula $\varphi(\xbar;\ybar)$ has $\mathrm{PM}^{(k)}$
in $T$ if for every $E\subseteq [\omega]^k$
there are tuples $(\bbar_i)_{i\in \omega}$ in $\mathbb{M}$ such
that for all $U\subseteq \omega$,
\[
  \mathbb{M}\models\exists\xbar\bigwedge_{i\in U}\varphi(\xbar;\bbar_i)
  \quad\Leftrightarrow\quad [U]^k\subseteq E .
\]
We say that $T$ is $\mathrm{PM}^{(k)}$ if some formula has $\mathrm{PM}^{(k)}$. Moreover, $T$  is $\mathrm{PM}^{(\infty)}$ if it
is $\mathrm{PM}^{(k)}$ for all $k\geq 2$.
\end{definition}

For example, $\mathrm{PM}^{(2)}$  implies many of the ``binary'' dividing lines commonly studied, such as the independence property, TP$_2$, and other tree-property variants such like ATP \cite{AhnKim2024}, BTP \cite{KruckmanRamsey2024}, and CTP \cite{Mutchnik2026,Hanson2023}. For $k\geq 2$, $\mathrm{PM}^{(k+1)}$ implies higher-order dividing lines such as FOP$_k$ \cite{ACT2025} and the $k$-independence property \cite{CPT2019}.

Now let $\calK$ be the class of models of a sentence $\varphi^*$ as in Lemma~\ref{lem:morleyization}, and let $T_{\calK}$ be the associated complete first-order theory introduced in Section~\ref{sec:basic-axioms}.

\begin{proposition}\label{prop:positive-maximality}
$T_{\calK}$ is $\mathrm{PM}^{(\infty)}$.
\end{proposition}

\begin{proof}
{\color{blue}
Fix $k\geq 2$. By compactness and saturation, it suffices to find
a formula witnessing the definition of $\mathrm{PM}^{(k)}$ with
$\omega$ replaced by an arbitrary finite set $V$.

Fix $n\geq 1$ and let $s=t_{n+2}$ and $t=t_{n+3}$. Consider
the formula
\[
 \varphi_k(v\zbar;\ybar)=
 \bigwedge_{j=1}^k F_n(y_j,v,z_j)\ \wedge\
 \exists r\,(s<r\wedge\Lambda_{n+1,k}(\zbar,r)).
\]
Let $V$ be a finite set and $E\subseteq[V]^k$.
Take distinct $p_{i,j}$, for $i\in V$ and $1\leq j\leq k$,
in one fibre $V_u$ at level $n$. Here and in the child fibre below,
take no blocks and take pairwise disjoint $S_x$ of size two.
Thus $\delta(X)=|X|\geq g(|X|)$ and every subset is strong.
For $e=\{i_1<\cdots<i_k\}\in[V]^k\setminus E$, using any ordering of $V$,
give $X_e=\{p_{i_j,j}:1\leq j\leq k\}$ and all its nonempty subsets deadline
$s$. Give all remaining nonempty sets deadline $t$. Add the ancestors
of $u$ with empty fibres and realize the configuration as a closed
subconfiguration by Definition~\ref{def:extension-axioms}.

Take $\bbar_i=(p_{i,j})_{j=1}^k$. A witness for a nonedge $e$ would give
$s<\lambda(\zbar)\leq\lambda(X_e^+)\leq\lambda(X_e)=s$ by
Definitions~\ref{def:deadlines} and~\ref{def:carry-forward}.
If $[U]^k\subseteq E$, add a child $v$ with fibre
$\{z_1,\ldots,z_k\}$ of deadline $t$, giving every proper nonempty
subset deadline $s$. Map precisely the $p_{i,j}$ with $i\in U$ to $z_j$.
Every set of deadline $s$ misses an image coordinate, so the extension
axioms give a witness.}
\end{proof}

Bailetti also formulates a uniform version, $\mathrm{UPM}^{(\infty)}$, which holds if the same formula witnesses  $\mathrm{PM}^{(k)}$ for every $k\geq 2$. ChatGPT has shown that, in fact, no theory of the form $T_{\calK}$ has $\mathrm{UPM}^{(\infty)}$. However, this proof is rather long and technical, and so we have omitted it from the draft. Incidentally, a human-verified version of this would answer Bailetti's question of whether there is a theory with $\mathrm{PM}^{(\infty)}$ but not $\mathrm{UPM}^{(\infty)}$ \cite[Question 6.8]{Bailetti2025}.

\bibliography{References}
\bibliographystyle{alpha}

\end{document}